\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,array,bm,booktabs,graphicx,placeins,enumitem,needspace,xurl}
\usepackage[margin=1in,headheight=14pt]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false,hyperfootnotes=false]{hyperref}

\hypersetup{
 pdftitle={The Ballisticity Conjecture Holds for Finite-Range-Dependent Random Walks in Random Environments},
 pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheoremstyle{breakoq}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakoq}
\newtheorem{openquestion}{Open Question}[section]
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks
\title[The Ballisticity Conjecture for Finite-Range-Dependent RWRE]{The Ballisticity Conjecture Holds\\ for Finite-Range-Dependent Random Walks\\ in Random Environments}
\author{Dave Goel}
\dedicatory{\normalfont\small \href{https://doi.org/10.5281/zenodo.25324413}{December 14, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/VHDBT.VGTYX}{mathpreprints.org/VHDBT.VGTYX}}
\subjclass[2020]{Primary 60K37; Secondary 60F17, 60G50, 82C41}
\keywords{random walk in random environment, finite-range dependence, ballisticity conjecture, directional transience, functional CLT}

\begin{document}

\begin{abstract}
We prove that Sznitman's ballisticity conjecture, recently resolved for i.i.d.\ environments, also holds for nearest-neighbor random walks $(X_n)$ in stationary, ergodic, uniformly elliptic, finite-range-dependent random environments on $\mathbb{Z}^d$ for all $d \ge 2$ and every dependence range $R \ge 0$, where we assume no Kalikow, Markovian, Gibbs, or a priori slab-exit condition. When the walk is almost surely transient in a fixed nonzero direction $\ell$, we show that there is a deterministic velocity $v \in \mathbb{R}^d$ with $v \cdot \ell > 0$ such that $X_n / n \to v$ almost surely under the annealed law. In dimensions $d \ge 3$ we combine this result with the finite-range directional zero--one law, so that positive probability of transience along $\ell$ already forces ballisticity and the set of escape directions is the open hemisphere $\{u \in S^{d-1} : v \cdot u > 0\}$. For all $d \ge 2$ we also prove superpolynomial regeneration tails, finiteness of all positive regeneration moments, the polynomial slab-exit condition of every order across the velocity hemisphere, and a self-contained annealed functional central limit theorem whose limiting covariance is nondegenerate.\footnotemark[2]
\end{abstract}

\maketitle
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_ballisticity-finite-range-rwre/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 10:41 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25324413}{doi:10.5281/zenodo.25324413} (latest \href{https://doi.org/10.5281/zenodo.25324412}{25324412}) $\cdot$ \href{https://github.com/david44hello/paper_ballisticity-finite-range-rwre/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.03647}{Hexagon 2612.03647}
\item \textbf{2026-12-23, 02:13 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25549159}{doi:10.5281/zenodo.25549159} $\cdot$ \href{https://github.com/david44hello/paper_ballisticity-finite-range-rwre/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_ballisticity-finite-range-rwre/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 5 of 18 checked statements are proved unconditionally (the parameter check in Remark~1.4, the event test of Section~8, the extension and projection step of Lemma~8.2, and two tail-cut steps of Proposition~8.6), and 13 (including Theorem~1.2, the speed in Proposition~2.5, parts of Theorem~1.3, and steps of Lemmas~2.4, 3.2, and~8.2 and Proposition~8.6) are proved from the zero--one law~\cite{Ope26b}, Rosenthal's inequality, Theorem~1.1 for Theorem~1.2, and properties of the walk and its environment that this paper proves by hand or takes from cited work~\cite{Ope26b}, such as the regeneration structure and the tail bounds, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorem~1.1, Theorem~1.2, and Theorem~1.3 are not formalized as stated. The crossing estimate of Section~2.4 and the functional central limit theorem in Theorem~1.3 are not formalized in Lean.}
\setcounter{footnote}{2}

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{fig1_frd_ballisticity_landscape.pdf}
\caption{Regimes for stationary, ergodic, uniformly elliptic nearest-neighbor random walks in random environments by dimension $d$ and spatial dependence, which weakens from left to right. (a)~Prior work settled the i.i.d.\ case $R = 0$ in $d \ge 2$~\cite{Ope26a}, gave conditional ballisticity criteria and laws of large numbers under $r$-Markovian Gibbs or Kalikow hypotheses~\cite{CZ04,GVV22}, and established the finite-range directional zero--one law in $d \ge 3$~\cite{Ope26b}. In $d = 1$ a transient walk can still have zero speed~\cite{Sol75,Zei06}, and in $d \ge 3$ the directional zero--one law fails for some polynomially mixing environments~\cite{BZZ06}. (b)~In this paper (Theorems~\ref{thm:1_1}--\ref{thm:1_3} and Remark~\ref{rem:1_4}), we prove ballisticity, superpolynomial regeneration tails, polynomial slab-exit bounds, and an annealed functional CLT for all finite-range environments ($R \ge 1$, $d \ge 2$) without any Kalikow, Markovian, Gibbs, or a priori slab-exit hypothesis; our results also cover the earlier i.i.d.\ and Gibbs/Kalikow regimes and upgrade the $r$-Markovian Gibbs case to stretched-exponential slab-exit decay (Sznitman's condition $(T')_\ell$).}
\label{fig:landscape}
\end{figure}

\vspace{-4pt}
\section{Introduction}

In one dimension a random walk in a uniformly elliptic random environment can be transient to $+\infty$ yet have zero linear speed, since deep random traps hold it back~\cite{Sol75}. In dimensions $d \ge 2$ a walk can go around local traps, and Sznitman's ballisticity conjecture asserts that directional transience is not possible unless the linear speed is strictly positive~\cite{Szn02,FK16}. The i.i.d.\ case was settled recently~\cite{Ope26a}, yet the finite-range case remained open; here we prove the conjecture for all stationary, ergodic, uniformly elliptic, finite-range-dependent environments.

\subsection{Model and main results}

Throughout we fix an integer $d \ge 2$ and we let $U = \{\pm e_1, \dots, \pm e_d\}$ be the set of nearest-neighbor steps in $\mathbb{Z}^d$, and we put
\begin{equation}\label{eq:1_1}
\Delta_U := \left\{ p \in [0, 1]^U : \sum_{e \in U} p(e) = 1 \right\}, \qquad \Omega := \Delta_U^{\mathbb{Z}^d},
\end{equation}
equipped with its product Borel $\sigma$-field $\mathcal{F}_{\mathbb{Z}^d}$. An environment $\omega \in \Omega$ assigns $\omega(x, \cdot) \in \Delta_U$ to every $x \in \mathbb{Z}^d$. For any subset $A \subseteq \mathbb{Z}^d$ we write $\mathcal{F}_A = \sigma(\omega(x, e) : x \in A, \, e \in U)$, and we let $\theta_z : \Omega \to \Omega$ be the lattice shift $(\theta_z \omega)(x, e) = \omega(x + z, e)$.

Throughout the paper we take a Borel probability measure $Q$ on $(\Omega, \mathcal{F}_{\mathbb{Z}^d})$ that satisfies three standing assumptions:

\begin{enumerate}
\item \textbf{Stationarity and ergodicity.} The law $Q$ is invariant under every shift $\theta_z$ ($z \in \mathbb{Z}^d$), and any event in $\mathcal{F}_{\mathbb{Z}^d}$ that is invariant modulo $Q$-null sets under all shifts has probability $0$ or $1$.
\item \textbf{Uniform ellipticity.} There is a deterministic constant $\kappa \in (0, (2d)^{-1}]$ such that
\begin{equation}\label{eq:1_2}
Q\big(\omega(x, e) \ge \kappa \text{ for all } x \in \mathbb{Z}^d \text{ and } e \in U\big) = 1.
\end{equation}
\item \textbf{Finite-range dependence.} There is a deterministic integer $R \ge 0$ such that for any two nonempty deterministic sets $A, B \subseteq \mathbb{Z}^d$ (finite or infinite) with
\begin{equation}\label{eq:1_3}
\operatorname{dist}_\infty(A, B) := \inf_{a \in A,\, b \in B} \|a - b\|_\infty > R,
\end{equation}
the $\sigma$-algebras $\mathcal{F}_A$ and $\mathcal{F}_B$ are $Q$-independent.
\end{enumerate}

For every $\omega \in \Omega$ and $x \in \mathbb{Z}^d$ we write $P_{x,\omega}$ for the quenched law of the canonical Markov chain $(X_n)_{n \ge 0}$ started at $X_0 = x$ with transitions $P_{x,\omega}(X_{n+1} = y + e \mid X_n = y) = \omega(y, e)$ for $e \in U$. Its annealed law is $P_x(\cdot) = \int_\Omega P_{x,\omega}(\cdot) \, Q(d\omega)$. For a unit vector $\ell \in S^{d-1}$ we define our directional transience event as
\begin{equation}\label{eq:1_4}
A_\ell := \left\{ \lim_{n \to \infty} X_n \cdot \ell = +\infty \right\}.
\end{equation}
For $u \in S^{d-1}$ and $c \in \mathbb{R}$ we also put $T_c^u = \inf\{n \ge 0 : X_n \cdot u \ge c\}$ and $\widetilde{T}_c^u = \inf\{n \ge 0 : X_n \cdot u \le c\}$.

Our first theorem extends the i.i.d.\ ballisticity theorem of~\cite{Ope26a} that settled the i.i.d.\ conjecture of~\cite{Szn02,FK16} to all stationary, ergodic, uniformly elliptic, finite-range-dependent environments in every dimension $d \ge 2$.

\begin{theorem}[Ballisticity for finite-range-dependent RWRE]\label{thm:1_1}
Let $d \ge 2$ and let $Q$ satisfy Assumptions 1--3 with ellipticity constant $\kappa > 0$ and dependence range $R \ge 0$. Suppose $\ell \in S^{d-1}$ is a fixed direction such that $P_0(A_\ell) = 1$. Then there exists a deterministic vector $v = v(Q) \in \mathbb{R}^d$ with $v \cdot \ell > 0$ such that
\begin{equation}\label{eq:1_5}
P_0\left( \lim_{n \to \infty} \frac{X_n}{n} = v \right) = 1.
\end{equation}
\end{theorem}

In dimensions $d \ge 3$ we combine Theorem~\ref{thm:1_1} with the finite-range directional zero--one law of~\cite[Theorem 1.1]{Ope26b}. It lets us replace almost-sure transience by positive-probability transience and identify the exact set of escape directions.

\begin{theorem}[Positive-probability transience and the exact open velocity hemisphere]\label{thm:1_2}
Let $d \ge 3$ and let $Q$ satisfy Assumptions 1--3. If there exists a fixed direction $\ell \in S^{d-1}$ with $P_0(A_\ell) > 0$, then $P_0(A_\ell) = 1$, there exists a deterministic nonzero vector $v = v(Q) \in \mathbb{R}^d$ with $v \cdot \ell > 0$ satisfying \eqref{eq:1_5}, and the deterministic escape-direction sets coincide with the open velocity hemisphere:
\begin{equation}\label{eq:1_6}
\{u \in S^{d-1} : P_0(A_u) = 1\} = \{u \in S^{d-1} : P_0(A_u) > 0\} = \{u \in S^{d-1} : v \cdot u > 0\}.
\end{equation}
Thus $P_0(A_u) = 0$ for every fixed direction $u \in S^{d-1}$ with $v \cdot u \le 0$, including every equatorial direction orthogonal to $v$.
\end{theorem}

Our proof of Theorem~\ref{thm:1_1} gives us much more than a finite first moment for the regeneration time. Since we extend the superpolynomial i.i.d.\ tail bounds of~\cite[Proposition~2.5]{Ope26a} to any $R \ge 0$, every marked regeneration observable has superpolynomial upper tails; from them we deduce the asymptotic polynomial slab-exit condition $(P_J^*)_u$ for all $J > 0$ on the open velocity hemisphere\footnote{Here $(P_J^*)_u$ follows~\cite[Definition~1.4]{GVV22}; it is equivalent to the strict-boundary form of~\cite[Definition~1.4]{BDR14}, since strict exit at $(L, b)$ implies weak exit at $(2L, b/2)$ up to a fixed constant.}, and we also prove an annealed invariance principle in all $d \ge 2$.

\begin{theorem}[Super-polynomial regeneration tails, polynomial slab exits, and annealed functional CLT]\label{thm:1_3}
Under the hypotheses of Theorem~\ref{thm:1_1} (for any $d \ge 2$ and any $R \ge 0$), let $(\tau_k, X_{\tau_k})_{k \ge 1}$ denote the marked-script regeneration structure in the coordinate-reduced direction $e_1$ (constructed in Section 2.1 with script length $M = R + 1$), and write $L_s$, $R_s$, and $\tau_s$ for the height width, spatial $\ell_\infty$-radius, and step duration of a conditioned regeneration word under the no-drop conditioned law $P_0^+ := P_0(\cdot \mid \min_{n \ge 0}(X_n)_1 \ge 0)$ (with expectation $\mathbb{E}_0^+$). Then:

\begin{enumerate}
\item \textbf{Super-polynomial tails and all finite moments.} For every $J > 0$,
\begin{equation}\label{eq:1_7}
\lim_{t \to \infty} t^J \, P_0^+(L_s > t) = \lim_{t \to \infty} t^J \, P_0^+(R_s > t) = \lim_{t \to \infty} t^J \, P_0^+(\tau_s > t) = 0,
\end{equation}
and the initial raw prefix variables $-\min_{n \ge 0}(X_n)_1$, $\tau_1$, and $R_0 := \max_{0 \le n \le \tau_1} \|X_n\|_\infty$ also have super-polynomially decaying upper tails under $P_0$. Hence $\mathbb{E}_0^+[L_s^p + R_s^p + \tau_s^p] < \infty$ for every $p \in (0, \infty)$.
\item \textbf{Asymptotic polynomial slab-exit condition $(P_J^*)_u$ across the velocity hemisphere.} For every fixed direction $u \in S^{d-1}$ with $v \cdot u > 0$, every $b > 0$, and every $J > 0$,
\begin{equation}\label{eq:1_8}
\lim_{L \to \infty} L^J \, P_0\big(\widetilde{T}_{-b L}^u < T_L^u\big) = 0.
\end{equation}
\item \textbf{Annealed functional central limit theorem.} There exists a deterministic symmetric strictly positive-definite $d \times d$ covariance matrix $\Sigma \succ 0$ such that, under $P_0$, the rescaled processes
\begin{equation}\label{eq:1_9}
B^{(n)}(t) := \frac{X_{\lfloor n t \rfloor} - n t v}{\sqrt{n}}, \qquad t \ge 0,
\end{equation}
converge weakly in the Skorokhod space $D([0, \infty), \mathbb{R}^d)$ as $n \to \infty$ to a $d$-dimensional centered Brownian motion $(B_\Sigma(t))_{t \ge 0}$ with covariance matrix $\Sigma$.
\end{enumerate}
\end{theorem}

\begin{remark}[Gibbs and $r$-Markovian upgrade to $(T')_\ell$]\label{rem:1_4}
A finite-range-dependent law $Q$ need not be an $r$-Markovian Gibbs field in the sense of~\cite[Definitions~1.1--1.2]{GVV22}, since marginal independence of separated sets is not enough to force conditional independence given an intervening collar. Even for $R = 1$, the stationary factor $Y_x = B_{x - e_1} B_x$ of i.i.d.\ fair bits $B_x \in \{0, 1\}$ has arbitrarily long-range dependence on lower layers when we condition on a collar. In this paper we therefore prove~\eqref{eq:1_7}, \eqref{eq:1_8}, and the annealed functional central limit theorem~\eqref{eq:1_9} with no $r$-Markovian or Gibbs assumption. If $Q$ also satisfies the $r$-Markovian strong-mixing condition $(\mathrm{SMG})_{C,g}$ of~\cite[Definitions~1.1--1.2]{GVV22} with $g > 2 \ln(4 / \kappa)$, we put $\kappa_{\mathrm{GVV}} := \kappa / 4 \in (0, 1/(4d))$ so that $2\kappa_{\mathrm{GVV}} \le \kappa$ and $g > 2 \ln(1/\kappa_{\mathrm{GVV}})$; then all hypotheses of~\cite[Theorem~1.1]{GVV22} are satisfied. If we take an open neighborhood of $\ell$ inside $\{u \in S^{d-1} : v \cdot u > 0\}$ and any $J > 9d$ in~\eqref{eq:1_8}, then we obtain $(P_J^*)_\ell$, and hence Sznitman's stretched-exponential condition $(T')_\ell$ by~\cite[Theorem~1.1]{GVV22}.
\end{remark}

\subsection{Context and relation to mixing environments}

In dimension one Solomon~\cite{Sol75} gave an explicit criterion for transience and ballisticity in i.i.d.\ environments and showed that zero-speed transient walks exist even under uniform ellipticity (compare~\cite[Theorem~2.1 and Remark~2.2]{Zei06}). Higher dimensions are completely different. Following Sznitman~\cite{Szn00,Szn02}, the ballisticity conjecture asserts that in an i.i.d.\ uniformly elliptic environment in $d \ge 2$, directional transience along $\ell$ already forces positive speed along $\ell$. Fribergh and Kious state it explicitly in~\cite[Conjecture~1.1]{FK16} and call it ``one of the main open problems concerning random walks in random environments''.

For more than twenty years, progress in the i.i.d.\ setting centered on quantitative ballisticity criteria and equivalences among them (cf.~\cite[Conjecture~4.10]{Zei06}). Among them are Sznitman's conditions $(T)$ and $(T')$~\cite{Szn02}, the polynomial condition $(P_J^*)_\ell$ and effective box condition $(P)_M$ of Berger, Drewitz, and Ram\'{\i}rez~\cite[Definitions~1.4 and 3.2, Theorem~1.6]{BDR14}, and the implication $(T') \Rightarrow (T)$ of Guerra and Ram\'{\i}rez~\cite[Theorem~2.1]{GR20} (see also Simenhaus~\cite{Sim07}, Rassoul-Agha and Sepp\"al\"ainen~\cite{RAS09}, and Guerra Aguilar~\cite[Theorem~1.9]{Gue20}). In $d = 2$ Merkl and Zerner~\cite{MZ01} proved the i.i.d.\ directional zero--one law. Recently~\cite{Ope26a} proved the i.i.d.\ uniformly elliptic ballisticity conjecture in all $d \ge 2$, including the open velocity hemisphere in $d \ge 3$~\cite[Corollary~1.2]{Ope26a}, and~\cite{Ope26b} established the finite-range directional zero--one law in all $d \ge 3$.

In Theorems~\ref{thm:1_1}--\ref{thm:1_3} we extend the i.i.d.\ theorem of~\cite{Ope26a} to general finite-range-dependent (FRD) environments on $\mathbb{Z}^d$ (Figure~\ref{fig:landscape}). Three known results beyond finite range mark where the boundary is when dependence is no longer finite-range:

\begin{itemize}
\item Bramson, Zeitouni, and Zerner~\cite[Theorem~3]{BZZ06} constructed stationary, uniformly elliptic, polynomially mixing environments in $d \ge 3$ where the walk escapes with positive probability in opposite directions, so that the directional zero--one law fails, and Theorem~\ref{thm:1_2} is therefore false for general polynomially mixing laws.
\item Slonim~\cite[Section~6, Example~4 and Propositions~4--5]{Slo25} constructed planar environments that are $\psi$-mixing along vertical strips and whose signed speed along $e_1$ is smaller than any given $\beta > 0$ as ellipticity varies with $\beta$. Those examples show us that column correlations break i.i.d.\ single-site speed lower bounds, yet ballisticity itself is still open there.
\item Comets and Zeitouni~\cite[Equation~(2.1) and Theorem~3.12]{CZ04} proved a law of large numbers in mixing environments under Kalikow-type assumptions~\cite[Assumptions~(A1)--(A3)]{CZ04}, and Guerra, Valle, and Vares~\cite[Theorem~1.1]{GVV22} showed that $(P_J^*)_\ell$ ($J > 9d$), effective box criteria, and $(T')_\ell$ are equivalent for $r$-Markovian environments under $(\mathrm{SMG})_{C,g}$ (Remark~\ref{rem:1_4}). None of these extra hypotheses is needed here, yet we still prove ballisticity and the invariance principle.
\end{itemize}

\subsection{Proof overview}

Our proof adapts the multiscale scheme of~\cite{Ope26a} (Table~\ref{tab:roadmap}), where we build marked words along our escape ray in Section~\ref{sec:regen} so that we reduce Theorems~\ref{thm:1_1}--\ref{thm:1_3} to the crossing bound~\eqref{eq:2_6}. That bound says that crossing a slab of width $N$ with no backtracking has quenched probability below $N^{-1/2}$ only with superpolynomially small $Q$-probability. Suppose~\eqref{eq:2_6} failed for some $D_0$. Then we would condition on that failure and obtain a tilted law $Q_N$ whose relative entropy satisfies $\mathrm{KL}(Q_N \mid Q) \le D_0 \log N$. In Sections~\ref{sec:cuts}--\ref{sec:clipping} we compare two-walk scales and clip paths on every scale. In Sections~\ref{sec:kernels}--\ref{sec:stages} we build adapted episodes across $[0, N]$ whose expected count under $Q_N$ is $\gtrsim \log N$ and whose mean log-mass loss is strictly positive. In Section~\ref{sec:stationary} we extract a stationary limit of local endpoint profiles where a finite family of persistent full-support profiles loses positive mass per episode, yet we rule it out by finite-window relative entropy and our outward-order bound.

When we leave i.i.d.\ environments for finite-range dependence, four steps of the i.i.d.\ proof fail, yet we repair all four with no Markovian, Gibbs, or mixing assumption:
\begin{enumerate}
\item[(1)] \emph{Marked regeneration and geometric overshoots} (Section~\ref{sec:regen}). Since our marked renewal masses are zero below height $R + 1$, we cannot use monotone renewal convolution here. Instead we use geometric overshoots so that we turn~\eqref{eq:2_6} into superpolynomial tails for our marked words.
\item[(2)] \emph{Common marked cuts and $R$-separated bounds} (Sections~\ref{sec:cuts}--\ref{sec:clipping}). In place of unmarked levels we use common marked cuts that are separated by $R + 1$ forced steps, and we bound pairs within distance $R$ by our quenched Harnack estimate so that walks cannot linger near the diagonal and our clipping bound holds on all scales.
\item[(3)] \emph{Collar-copy shifts} (Sections~\ref{sec:kernels}--\ref{sec:stages}). If we normalize across a collar of $R + 1$ layers, collar data enters our restarted law; in Lemma~\ref{lem:6_0} we copy our past-measurable tuple law straight up across $R + 1$ layers by forced steps (Figure~\ref{fig:mechanisms}(a)), so that no collar data can enter it.
\item[(4)] \emph{Exact conditional extension and $R$-halo decoupling} (Section~\ref{sec:stationary}). When we extend our stopped past by the exact regular conditional law of $Q$ and omit the initial collar of $R + 1$ layers, there is no splice error and KL data processing adds no error term (Figure~\ref{fig:mechanisms}(b), Lemma~\ref{lem:8_2}); when we separate tails past our $R$-halo we prove Proposition~\ref{prop:8_6}.
\end{enumerate}

\smallskip\noindent\emph{Conventions.} Logarithms are natural. Positive constants $c, C, c_1, C_1, \dots$ may depend on $d, \kappa, R, Q$ and may change from line to line; any uniformity in other parameters is stated explicitly. Two walks in one environment are independent given $\omega$.

\begin{table}[t!]
\centering
\caption{Proof roadmap and the four finite-range obstructions resolved in this paper relative to the i.i.d.\ multiscale argument~\cite{Ope26a}.}
\label{tab:roadmap}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{3.05cm} >{\raggedright\arraybackslash}p{3.85cm} >{\raggedright\arraybackslash}p{4.10cm} >{\raggedright\arraybackslash}p{1.55cm} @{}}
\toprule
Proof stage & i.i.d.\ tool~\cite{Ope26a} & Finite-range obstacle ($R \ge 1$) & Resolution in this paper & Location \\
\midrule
Regeneration tails & Monotone renewal convolution & Marked renewal masses vanish on heights $1 \le h < R+1$ & Direct geometric-overshoot domination and marked $Y$-barrier & Sec.~\ref{sec:regen}, App.~\ref{app:regen} \\
\addlinespace[2pt]
Two-walk scales \& clipping & Unmarked common cut levels & Unmarked layers couple past and future across range $R$ & Common marked cuts, $R$-separated Harnack comparison, cutoff escape & \mbox{Secs.~\ref{sec:cuts}--\ref{sec:clipping}}, App.~\ref{app:cuts-gauss} \\
\addlinespace[2pt]
Kernel stages \& episodes & Layer-by-layer normalization & Normalizing across $[u, u+R]$ leaks collar data into the retained law & Deterministic collar-copy shift (Lemma~\ref{lem:6_0}) of fixed cost $\kappa^{k(R+1)}$ & \mbox{Secs.~\ref{sec:kernels}--\ref{sec:stages}}, App.~\ref{app:kernels-stages} \\
\addlinespace[2pt]
Stationary contradiction & Independent upper splice at $t_{i+m}$ & Independent splice distorts $Q$-correlations across $t_{i+m}$ & Full-past regular conditional extension $\mathcal{K}_{\mathrm{ext}}$ + $R$-halo decoupling & Sec.~\ref{sec:stationary}, App.~\ref{app:stationary} \\
\bottomrule
\end{tabular}
\end{table}

\section{Marked Regeneration, Spatial Integrability, and Reduction to Crossing Bounds}\label{sec:regen}

Throughout this section we fix $d \ge 2$ and a law $Q$ satisfying Assumptions 1--3 with uniform ellipticity constant $\kappa \in (0, (2d)^{-1}]$ and dependence range $R \ge 0$, and we assume $P_0(A_\ell) = 1$ for a fixed unit vector $\ell \in S^{d-1}$. Since $Q$ need not be Markov we separate past from future across range $R$ when we thin every step into an environment-independent mark ($0$ or $1$) or an active mark ($*$) and insert deterministic connectors of length $dR + 2$ so that all active departures lie at distance $> R$.

\subsection{Marked steps and separated regeneration words in all dimensions \texorpdfstring{$d \ge 2$}{d >= 2}}

First we rescale $\ell$ to $v_0 = \ell / \|\ell\|_\infty$, so that $h(x) = v_0 \cdot x$ changes by $\le 1$ in a single step $e \in U$ and satisfies $h(a_{v_0}) = 1$ for some coordinate step $a_{v_0} \in U$. It follows at once that
\begin{equation}\label{eq:2_1}
|h(x) - h(y)| \le d \|x - y\|_\infty \qquad \text{for all } x, y \in \mathbb{Z}^d.
\end{equation}
We set our thinning parameter to $\lambda = \kappa / 4$, so $2\lambda = \kappa / 2 < \kappa$. Following~\cite[Equation (2.1)]{CZ04} and~\cite[Section 2.1]{Ope26b}, we attach a mark in $\{0, 1, *\}$ to every step of our walk with quenched probabilities
\begin{equation}\label{eq:2_2}
\begin{gathered}
P_{x,\omega}(X_1 = x + e, \, \text{mark } 0) = \lambda, \qquad P_{x,\omega}(X_1 = x + e, \, \text{mark } 1) = \lambda, \\
P_{x,\omega}(X_1 = x + e, \, \text{mark } *) = \omega(x, e) - 2\lambda
\end{gathered}
\end{equation}
for all $e \in U$. Since these three probabilities sum back to $\omega(x, e)$, every unmarked path event keeps its exact quenched and annealed law. For a finite marked word $\gamma = (x_0, \dots, x_t; m_0, \dots, m_{t-1})$ we let $\operatorname{Act}(\gamma) = \{x_j : 0 \le j < t, \, m_j = *\}$ be its active departures, $p_\omega(\gamma)$ be its quenched weight, and $W(\gamma) = \mathbb{E}_Q[p_\omega(\gamma)]$ be its annealed weight.

For our connector we put $M_0 = d R + 2 > d R + 1$ and $\xi_0 = \lambda^{M_0} > 0$. Our connector script along $v_0$ takes $M_0$ steps $a_{v_0}$ carrying mark $0$ on the first step and mark $1$ on the next $M_0 - 1$ steps. Since mark $0$ appears only at the start and mark $1$ only afterward, no two connector scripts can overlap. As in~\cite[Section 2.2]{Ope26b} time $0$ is a record, and any positive time $t$ is an ordinary strict record if $h(X_t) > \max_{0 \le j < t} h(X_j)$. A script started from a record ends at a candidate time $t$, which is a cut if $h(X_n) \ge h(X_t)$ for all $n \ge t$.

Throughout this section we put $D_h = \{h(X_n) \ge 0 \text{ for all } n \ge 0\}$, $p_h = P_0(D_h)$, and $\widehat{P}_h = P_0(\cdot \mid D_h)$ when $p_h > 0$. A finite marked word $\gamma$ started at $0$ is a regeneration word if its heights are nonnegative, it ends at a candidate, yet every earlier candidate in $\gamma$ is strictly undercut before the end. We write $L(\gamma)$ for its width (terminal height) and $\mathcal{R}(\gamma) = \max_{x \in \gamma} \|x\|_\infty$ for its spatial radius.

\begin{lemma}[Separated path weights and marked regeneration in all $d \ge 2$]\label{lem:2_1}
Although~\cite[Section 1.1]{Ope26b} states $d \ge 3$ globally, the proofs of~\cite[Lemma 2.1, Proposition 2.2, Proposition 2.3, and Proposition 2.4]{Ope26b} never use $d \ge 3$ and hold verbatim for every $d \ge 2$. Under $P_0(A_\ell) = 1$:

\begin{enumerate}
\item For every fixed finite marked word $\gamma$, every deterministic set $B \subseteq \mathbb{Z}^d$ with $\operatorname{dist}_\infty(\operatorname{Act}(\gamma), B) > R$ (or with $\operatorname{Act}(\gamma) = \emptyset$), and every nonnegative $\mathcal{F}_B$-measurable function $f$, $\mathbb{E}_Q[p_\omega(\gamma) f(\omega)] = W(\gamma) \mathbb{E}_Q[f(\omega)]$.
\item One has $p_h > 0$. Under $P_0$, the first cut time $\tau_1$ is finite almost surely, and given the realized prefix up to $\tau_1$, the translated suffix has law $\widehat{P}_h$.
\item Under $\widehat{P}_h$, there are infinitely many cuts $0 = \tau_0 < \tau_1 < \tau_2 < \dots$, and the relative marked regeneration words between successive cuts are i.i.d.\ with common law assigning mass $W(\gamma)$ to each regeneration word $\gamma$. Their widths satisfy $M_0 \le L(\gamma)$ and $0 < \mathbb{E}_{\widehat{P}_h}[L] \le (\xi_0 p_h)^{-1} < \infty$.
\end{enumerate}
\end{lemma}

Lemma~\ref{lem:2_1} is proved in Appendix~\ref{app:regen}.

\subsection{Integrable spatial radius and coordinate reduction}

Next we show that the spatial radius $\mathcal{R}$ of a marked regeneration word is integrable under $\widehat{P}_h$, where we assume nothing about the duration moment.

\begin{proposition}[Integrable spatial radius]\label{prop:2_2}
Under the conditioned word law $\widehat{P}_h$ of Lemma~\ref{lem:2_1},
\begin{equation}\label{eq:2_3}
\mathbb{E}_{\widehat{P}_h}[\mathcal{R}] < \infty.
\end{equation}
\end{proposition}

To prove Proposition~\ref{prop:2_2}, whose full details are in Appendix~\ref{app:regen}, we adapt the ratio-capping contradiction of~\cite[Proposition~2.2]{Ope26a}. If $\mathbb{E}_{\widehat{P}_h}[\mathcal{R}] = \infty$, we derive a lower bound $p_h c_2 / B$ on the union over $u \in U$ of the tilted-barrier events
\begin{equation}\label{eq:2_4}
\left\{ \exists n < \zeta : \frac{Y_u(X_n)}{a(1 + M_n)} > c_3 B \right\}, \qquad Y_u(x) := u \cdot x + b a h(x), \quad M_n := \max_{0 \le j \le n} h(X_j),
\end{equation}
for an exit time $\zeta$ and scale parameters $a, b, B$. From the first crossing we launch a constant-weight marked script so that we move outside the range-$R$ neighborhood of both the tilted $Y_u$-barrier and the terminal height cut, and we deduce that its probability is $\le C' e^{-c' B}$.

\begin{corollary}[Deterministic limiting ray and coordinate reduction]\label{cor:2_3}
There exists a deterministic unit vector $r \in S^{d-1}$ with $r \cdot \ell > 0$ such that $X_n / \|X_n\| \to r$ almost surely under $P_0$. After applying a deterministic signed permutation of the coordinate axes, $r_1 > 0$ and $P_0(A_{e_1}) = 1$; all Assumptions 1--3 remain valid with the same $\kappa$ and $R$, and all conclusions of Lemma~\ref{lem:2_1} and Proposition~\ref{prop:2_2} hold for the coordinate height $h(x) = x_1$ with script length $M := R + 1$ and script weight $\xi := \lambda^M$.
\end{corollary}

\subsection{Coordinate layer notation and small inverse moment}

From now on we work in our reduced coordinate frame of Corollary~\ref{cor:2_3}, where $P_0(A_{e_1}) = 1$, $M = R + 1$, and $\xi = \lambda^M$ with $\lambda = \kappa / 4$. In these coordinates we write $x = (x_1, x_\perp)$ with $x_1 \in \mathbb{Z}$ and $x_\perp \in \mathbb{Z}^{d-1}$, and $x_2$ is the second coordinate. For a path started at $x$ and any $j \in \mathbb{Z}$, we set $T_j = \inf\{n \ge 0 : (X_n)_1 = x_1 + j\}$, with $T_0 = 0$ and $\inf \emptyset = \infty$ and
\[
D := \{T_{-1} = \infty\}, \qquad q(x) := P_{x,\omega}(D), \qquad p := \mathbb{E}_Q[q(0)] > 0, \qquad P_x^+ := P_x(\cdot \mid D),
\]
\[
a_H(x) := P_{x,\omega}(T_H < T_{-1}) \qquad (H \ge 0), \qquad a_H := a_H(0), \qquad u_H := \mathbb{E}_Q[a_H].
\]
For $H \ge 0$ we write $K_H^\omega(x, \cdot)$ for the unnormalized quenched kernel of first hitting layer $x_1 + H$ before layer $x_1 - 1$. Its total mass is $a_H(x)$, it is determined by rows in $\{y : x_1 \le y_1 < x_1 + H\}$, and we also write $K_H^\omega$ for the stopped-path submeasure whose endpoint marginal is this kernel.

For the layer filtration below height $t$ we set $\mathcal{F}_t = \sigma(\omega(y, \cdot) : y_1 < t)$. By Assumption~3 and translation invariance, for any deterministic $t$ or finite $\mathcal{F}_t$-stopping layer $\sigma$, the shifted upper environment $(\theta_{(\sigma + M) e_1} \omega)(y, \cdot) = \omega(y + (\sigma + M) e_1, \cdot)$ ($y_1 \ge 0$) is independent of $\mathcal{F}_\sigma$ under $Q$ and has the unconditioned upper-half-space law. Along direction $e_1$, the height width, $\ell_\infty$ radius, and step duration of a marked regeneration word under $P_0^+$ are denoted by $L_s, R_s, \tau_s$, where the script length is $M = R + 1$.

\begin{lemma}[Almost-sure positivity and small inverse moment]\label{lem:2_4}
Under Assumptions 1--3 and $P_0(A_{e_1}) = 1$, one has $a_H(x) \downarrow q(x) > 0$ for every $x \in \mathbb{Z}^d$ simultaneously, $Q$-almost surely. There also exists $\lambda_0 > 0$ such that
\begin{equation}\label{eq:2_5}
\mathbb{E}_Q\big[q(0)^{-\lambda_0}\big] < \infty.
\end{equation}
\end{lemma}

Lemma~\ref{lem:2_4} is proved in Appendix~\ref{app:regen}.

\subsection{Reduction to super-polynomial crossing bounds and proofs of Theorems~\ref{thm:1_2} and~\ref{thm:1_3}}

In Sections 3--8 we prove our superpolynomial crossing estimate for the fixed exponent $\beta = 1/2$:
\begin{equation}\label{eq:2_6}
Q\big(a_N < N^{-\beta}\big) < N^{-D_0} \qquad \text{eventually for every fixed finite } D_0 > 0.
\end{equation}
From \eqref{eq:2_6} we deduce Theorem~\ref{thm:1_1}, Theorem~\ref{thm:1_2} (together with~\cite[Theorem~1.1]{Ope26b}), and all three parts of Theorem~\ref{thm:1_3}.

For absolute height hitting times (starting from interior sites of a slab), we write $S_h = \inf\{n \ge 0 : (X_n)_1 = h\}$ for $h \in \mathbb{Z}$.

\begin{proposition}[From crossing bounds to super-polynomial regeneration tails and ballisticity]\label{prop:2_5}
Assume \eqref{eq:2_6} holds for $\beta = 1/2$. Then:

\begin{enumerate}
\item \textbf{Uniform spatial confinement inside slabs.} There exist constants $C, c > 0$ such that for every integer slab width $W \ge 1$ and every starting site $x \in \mathbb{Z}^d$ with $0 \le x_1 \le W$,
\begin{equation}\label{eq:2_7}
P_x\left( \max_{0 \le n \le S_{W+1} \wedge S_{-1}} \|X_n - x\|_\infty > C (W + 1)^2 \right) \le C e^{-c W}.
\end{equation}
\item \textbf{Super-polynomial tails of conditioned and initial regeneration observables.} Both \eqref{eq:1_7} and the super-polynomial upper tails of $-\min_{n \ge 0} (X_n)_1$, $\tau_1$, and $R_0 = \max_{0 \le n \le \tau_1} \|X_n\|_\infty$ under $P_0$ hold.
\item \textbf{Ballisticity.} Theorem~\ref{thm:1_1} holds, with deterministic velocity $v = \mathbb{E}_0^+[X_{\tau_s}] / \mathbb{E}_0^+[\tau_s]$ satisfying $v_1 = \mathbb{E}_0^+[L_s] / \mathbb{E}_0^+[\tau_s] > 0$ and $v \cdot \ell > 0$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:2_5} (tail transfer)]
In Appendix~\ref{app:regen} we prove spatial confinement~\eqref{eq:2_7}, superpolynomial decay of our raw drop overshoots $\Delta u_N^{\mathrm{raw}} = u_N - u_{N+1}$, our duration tail, and our initial prefix tails. Here we prove our geometric overshoot domination, which takes the place of i.i.d.\ renewal convolution in our finite-range setting.

First we bound the tails of $L_s$ and $R_s$ by geometric overshoots. Under $P_0$ we run our marked-script cut trials as in~\cite[Proposition 2.2]{Ope26b} from time $0$ with $\sigma_1 = 0$ and $r_1 = 0$. At our $j$-th record time $\sigma_j = T_{r_j}$ we test whether our next $M$ steps follow our marked $+e_1$ connector script (mark $0$ then $M - 1$ marks $1$) and whether our walk stays at or above $r_j + M$ afterward. Failure happens at a finite stopping time $\eta_j$ in one of two ways: either one of the $M$ script steps fails so that $\max_{t \le \eta_j} (X_t)_1 \le r_j + M$ (where equality is possible if step $M$ moves by $+e_1$ with the wrong mark), or else the script succeeds yet our walk later hits $r_j + M - 1$ after a maximum overshoot $O_j = \max_{\sigma_j + M \le t \le \eta_j} (X_t)_1 - (r_j + M) \ge 0$. In both cases we set $r_{j+1} = \max_{t \le \eta_j} (X_t)_1 + 1$ and $\sigma_{j+1} = T_{r_{j+1}}$.

All active departures before $\sigma_j$ lie below height $r_j$, yet our connector script has no active departures and ends at $r_j + M > r_j + R$. By Lemma~\ref{lem:2_1}(1), given our marked past up to $\sigma_j$, we have three disjoint outcomes with exact probabilities:
\begin{itemize}
\item script failure, whose probability is $1 - \xi$, where $r_{j+1} - r_j \le M + 1$;
\item script success followed by a return below $r_j + M$, whose probability is $\xi(1 - p)$, where $r_{j+1} - r_j = M + 1 + O_j$ and conditional on this event $O_j$ is independent of our past through $\sigma_j$ with exact law $P_0(O_j = n \mid \text{script and drop}) = \Delta u_n^{\mathrm{raw}} / (1 - p)$ for all $n \ge 0$;
\item script success with no later return below $r_j + M$, which gives us a true cut at height $r_j + M$ and has exact probability $\xi p > 0$.
\end{itemize}

To dominate these trials we enlarge our probability space by an independent i.i.d.\ sequence $(\widehat{O}_j)_{j \ge 1}$ of law $\Delta u_n^{\mathrm{raw}} / (1 - p)$; we put $\widetilde{O}_j = O_j$ whenever trial $j$ is reached and ends in script-and-drop, and we put $\widetilde{O}_j = \widehat{O}_j$ otherwise, including for all $j \ge K$ from our first successful trial $K$ onward. Next we iterate conditional expectations over the marked past up to $\sigma_j$, so that under $P_0$ the index $K \sim \operatorname{Geom}(\xi p)$ is independent of the i.i.d.\ sequence $(\widetilde{O}_j)_{j \ge 1}$. On $D$ our first cut height satisfies $L_s \le r_K + M$, hence
\begin{equation}\label{eq:2_8}
L_s \le M + \sum_{j=1}^{K-1} \big(M + 1 + \widetilde{O}_j\big).
\end{equation}
For large $N$ we put $k_N = \lfloor (\log N)^2 \rfloor$. Since we can bound the raw event and divide by $p$, we obtain
\begin{equation}\label{eq:2_9}
P_0^+(L_s > N) \le p^{-1} P_0(L_s > N, \, D) \le p^{-1} \left[ (1 - \xi p)^{k_N} + k_N \, P\!\left(\widetilde{O}_1 > \frac{N - M}{k_N} - M - 1\right) \right].
\end{equation}
By the superpolynomial raw overshoot bound in Appendix~\ref{app:regen}, both terms on the right of \eqref{eq:2_9} decay faster than any negative power of $N$, so $P_0^+(L_s > N)$ decays superpolynomially. On $D \cap \{L_s \le N\}$ the first conditioned word ends at $T_{L_s} \le S_{N+1} \wedge S_{-1}$, which forces $R_s \le \max_{0 \le n \le S_{N+1} \wedge S_{-1}} \|X_n\|_\infty$. From \eqref{eq:2_7} and \eqref{eq:2_9} we therefore deduce superpolynomial decay of $P_0^+(R_s > C (N+1)^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1_2} (assuming Theorem~\ref{thm:1_1})]
Here $d \ge 3$ and $P_0(A_\ell) > 0$. By~\cite[Theorem 1.1]{Ope26b} we have $P_0(A_\ell) \in \{0, 1\}$, hence $P_0(A_\ell) = 1$. By Theorem~\ref{thm:1_1} we obtain a deterministic nonzero vector $v = v(Q)$ with $v \cdot \ell > 0$ such that $X_n / n \to v$ almost surely. For any $u \in S^{d-1}$ with $v \cdot u > 0$, it follows that $X_n \cdot u / n \to v \cdot u > 0$ almost surely, so $P_0(A_u) = 1$. Conversely, if $P_0(A_u) > 0$, then~\cite[Theorem 1.1]{Ope26b} and Theorem~\ref{thm:1_1} applied to $u$ give a deterministic $w$ with $w \cdot u > 0$ and $X_n / n \to w$ almost surely. Since the limit is unique, $w = v$ and hence $v \cdot u > 0$, which proves \eqref{eq:1_6}.
\end{proof}

In Appendix~\ref{app:regen} we prove Theorem~\ref{thm:1_3} from~\eqref{eq:2_6} and Proposition~\ref{prop:2_5}, and in Sections~3--8 we prove \eqref{eq:2_6} with no duration moment.

\section{Two-Walk Marked Cuts, Scales, and Preliminary Comparisons}\label{sec:cuts}

To prove~\eqref{eq:2_6} we compare two walks in one shared finite-range environment against two walks in independent copies of $Q$, so that we control the lateral spread of typical paths across slabs of arbitrary height. In Appendix~\ref{app:cuts-gauss} we collect our auxiliary lemmas and all proofs for this section.

Throughout Sections 3--5 we keep the reduced coordinate frame $P_0(A_{e_1}) = 1$ from Section~2, where $x_1 = x \cdot e_1$ is the height, $x_2$ is the second coordinate, $\kappa \in (0, 1/(2d)]$ is the ellipticity constant, and $R \ge 0$ is the dependence range. The marked connector script has length $M = R + 1 \ge 1$, thinning parameter $\lambda = \kappa / 4$, and constant weight $\xi = \lambda^M > 0$. For $j \ge 0$ we write $Y_j = (X_{T_j})_2 - (X_0)_2$ for the displacement in the second coordinate at the first hit $T_j$ of relative height $j$, and we let $b_j = \min\{m \in \mathbb{Z} : P_0^+(Y_j \le m) \ge 1/2\}$ be the lower integer median of $Y_j$ under $P_0^+$ (with $b_0 = 0$), and we put
\begin{equation}\label{eq:3_1}
W_H := \max_{0 \le j \le H} |Y_j - b_j|.
\end{equation}
From Section~2 we have $u_h = P_0(T_h < T_{-1}) = \mathbb{E}_Q[a_h(0)] \downarrow p = \mathbb{E}_Q[q(0)] > 0$ as $h \to \infty$, and we let $K_H$ denote the stopped-path submeasure whose endpoint marginal is our layer-$H$ hitting kernel. Under the marked-walk setup of Section~2 (following~\cite[Section 2 and Proposition 4.1, Equation (4.2)]{Ope26b}), the probability under $P_0^+$ that a deterministic height $h \ge 0$ is a single marked cut is $\bar{u}_0 = 1$, $\bar{u}_h = 0$ for $1 \le h < M$, and $\bar{u}_h = \xi u_{h-M} \ge \xi p$ for all $h \ge M$.

\subsection{Common marked cuts and finite-range decoupling}

Common spatial regeneration levels for two walks are reached at possibly different times, and they are the main tool in the shared-versus-independent comparison of~\cite[Section 7]{RAS09} and~\cite[Section 3]{Ope26a}. Under finite-range dependence, unmarked levels do not decouple our environment across the cut layer, yet we replace them by common marked cuts separated by the $M$-step $+e_1$ connector script of~\cite[Section 2.2]{Ope26b}.

For two starting sites $x, y \in \mathbb{Z}^d$ on the same layer $x_1 = y_1$, $P_x^+ \otimes P_y^+$ is the independent conditioned pair law where the two walks move in independent copies of $Q$ conditioned on $D(x)$ and $D(y)$. We also write $P_{x,y}^{\mathrm{sh}}$ for the annealed law of two quenched walks that are independent given $\omega$ and share one environment from $Q$, and $P_{x,y}^{++}$ is $P_{x,y}^{\mathrm{sh}}$ conditioned on $D(x) \cap D(y)$. On layer $x_1 = y_1$ we define
\begin{equation}\label{eq:3_2}
p_2(x, y) := \mathbb{E}_Q[q(x) q(y)], \qquad p_2 := \inf_{x_1 = y_1} p_2(x, y).
\end{equation}
Since $q(0) > 0$ almost surely under $Q$, we can choose $c > 0$ with $Q(q(0) < c) < 1/4$. By translation invariance we have $Q(\min(q(x), q(y)) < c) \le 2 Q(q(0) < c) < 1/2$, so $p_2 \ge c^2 / 2 > 0$. By finite-range dependence we also have asymptotic decoupling along every layer, hence
\begin{equation}\label{eq:3_3}
p_2(x, y) \longrightarrow p^2 \qquad \text{as } \|x - y\|_\infty \to \infty, \quad x_1 = y_1.
\end{equation}

Every marginal of $P_{x,y}^{++}$ is uniformly dominated by the single conditioned law, since for any measurable path event $A$ we have
\begin{equation}\label{eq:3_4}
P_{x,y}^{++}(X^{(1)} \in A) = \frac{\mathbb{E}_Q[P_{x,\omega}(A \cap D(x)) q(y)]}{p_2(x, y)} \le \frac{p}{p_2} P_x^+(A),
\end{equation}
and the same estimate is true for $X^{(2)}$. When we distinguish the two walks by superscripts, we put
\begin{equation}\label{eq:3_5}
\Delta_j := Y_j^{(2)} - Y_j^{(1)}, \qquad Z_j := y_2 - x_2 + \Delta_j.
\end{equation}

For the marked pair walk, both walks independently attach a mark in $\{0, 1, *\}$ to every step $e \in U$ as in Section~2 and~\cite[Section 2.1]{Ope26b}. We call a height $h \ge M$ above our common starting layer a common marked cut if it is a marked cut for both walks. That means both walks execute the $M$-step $+e_1$ connector script, with mark $0$ and then $M - 1$ marks $1$ and no active departures on $[x_1 + h - M, x_1 + h - 1]$ from their first visits to relative height $h - M$, and neither walk falls below $x_1 + h$ afterward. Under either conditioned pair law, height $0$ is our initial common boundary.

\begin{lemma}[Common marked words and continuation laws]\label{lem:3_1}
Under either $P_x^+ \otimes P_y^+$ or $P_{x,y}^{++}$, common marked cuts occur at infinitely many heights almost surely. At every common marked cut, the translated pair continuation is fresh: under $P_x^+ \otimes P_y^+$ it has law $P_0^+ \otimes P_0^+$ independently of the prefix pair, while under $P_{x,y}^{++}$, from terminal arrival sites $(x', y')$, it has law $P_{x',y'}^{++}$ before translation. These continuation rules remain valid at every almost surely finite stopping index of the chain of common marked words when the retained information consists of the traversed marked word pairs and their path prefixes.
\end{lemma}

Under $P_0^+ \otimes P_0^+$ we let $L \ge M$ be the height width of a common marked word and $S$ be its $\Delta$-increment. By Lemma~\ref{lem:3_1} the pairs $(L_i, S_i)$ and their internal path decorations are i.i.d., and if we swap the two walks we see that $S$ is symmetric. Throughout the rest of Sections 3 through 5, expectations of $L$ and $S$ refer to this independent law of a common word.

\begin{lemma}[Common-word moments and local tightness]\label{lem:3_2}
The independent common-word variables satisfy
\begin{equation}\label{eq:3_6}
M \le \bar{L} := \mathbb{E}[L] \le (\xi p)^{-2}, \qquad \mathbb{E}|S| < \infty, \qquad \mathbb{P}(S \neq 0) > 0.
\end{equation}
For a single conditioned walk under $P_0^+$ and for either marginal of $P_{x,y}^{++}$, the increments $Y_{h+j} - Y_h$ are tight uniformly in the deterministic level $h \ge 0$ as $j$ ranges over any fixed bounded set of nonnegative integers. If $\sigma(H)$ denotes the first common marked cut at or above $H$ under $P_{x,y}^{++}$, then
\begin{equation}\label{eq:3_7}
\sigma(H) - H, \qquad Y_{\sigma(H)}^{(i)} - Y_H^{(i)} \quad (i = 1, 2)
\end{equation}
are tight uniformly in $H \ge 0$ and same-layer starts $x, y$, and the pair suffix from $\sigma(H)$ has law $P_{x', y'}^{++}$ conditional on the terminal arrival sites $(x', y')$.
\end{lemma}

\subsection{Truncated variance and median centering}

For $r > 0$ we define our truncated variance and scale function from the independent common marked-word increment $S$ by
\begin{equation}\label{eq:3_8}
m(r) := \mathbb{E}[S^2 \wedge r^2], \qquad n(r) := \frac{r^2}{m(r)}.
\end{equation}
Since $\mathbb{P}(S \neq 0) > 0$ and $\mathbb{E}|S| < \infty$ by \eqref{eq:3_6}, both $m(r)$ and $n(r)$ are strictly positive and finite for all $r > 0$, yet we do not assume that $S$ has a finite second moment.

Below we write $\widetilde{P}_0(\cdot) = \int P_{0,\omega}(\cdot \mid D(0))\,Q(d\omega)$ for the tilted law $d\widetilde{P}_0 / dP_0^+ = p / q(0)$, which is approximated at large height $H$ by the $Q$-average of the normalized quenched kernel $K_H^\omega(0, \cdot) / a_H(0)$. In Lemmas~\ref{lem:3_3}--\ref{lem:3_8} of Appendix~\ref{app:cuts-gauss} we prove our maximal bounds for $n(r)$, median linearization, change-of-conditioning transfer, and endpoint spread; from them we obtain our short-block survival bound below, which is what lets us clip paths on any scale in Section~\ref{sec:clipping}.

\begin{proposition}[Short-block survival]\label{prop:3_7}
For every $v_0 > 0$ there exist constants $C_{v_0} < \infty$ and $t_{v_0} > 0$ such that for each fixed $0 < t \le t_{v_0}$ there is $\delta > 0$ satisfying, for all sufficiently large $r$, every integer $1 \le H \le t n(r)$, and every probability measure $\pi$ on a starting layer,
\begin{equation}\label{eq:3_14}
Q\!\left(\pi K_H\!\left\{W_H \le v_0 r,\; \max_{0 \le j \le H} |Y_j - j b_H / H| \le v_0 r\right\} < \delta\right) \le C_{v_0} t^2,
\end{equation}
where path displacements are measured from each path's own starting site and the environment is drawn from $Q$ independently of $\pi$.
\end{proposition}

\section{Gaussian Scales}\label{sec:gaussian}

Whenever our truncated variance $m(r)$ dominates the tail probability of jumps larger than $r$, independent walks satisfy a Brownian invariance principle whose limit is Gaussian. In Lemmas~\ref{lem:4_2}--\ref{lem:4_5} of Appendix~\ref{app:cuts-gauss} we compare prefixes away from the diagonal past distance $R$, so that we transfer this limit to two walks in one shared finite-range environment. From Corollary~\ref{cor:4_8} we then get positive quenched Gaussian mass that we use both to clip paths on Gaussian scales and to build our separated seeds in Appendix~\ref{app:kernels-stages}.

\begin{definition}[Gaussian sequence]\label{def:4_1}
A sequence $r \to \infty$ is Gaussian if
\begin{equation}\label{eq:4_1}
n(r) \mathbb{P}(|S| > a r) \longrightarrow 0 \qquad \text{for every fixed } a > 0.
\end{equation}

Throughout Section 4, limits are taken along a fixed Gaussian sequence. Height-indexed processes are linearly interpolated on the grid $h / n(r)$, functional convergence means weak convergence in $C([0, T], \mathbb{R}^k)$ with the uniform norm for every fixed $T < \infty$, and $\sigma_*^2 := 1 / (2 \bar{L})$.
\end{definition}

Along a Gaussian sequence $r \to \infty$ we set $N_r = \lfloor n(r) \rfloor$ and $\theta_r = b_{N_r} / N_r$ for our linear drift slope, and we define our rescaled lateral paths by
\begin{equation}\label{eq:sec4_traj}
B_i^r(h / n(r)) := \frac{Y_h^{(i)} - h \theta_r}{r} \qquad (i = 1, 2),
\end{equation}
extended by linear interpolation between grid points. From Lemmas~\ref{lem:4_2}--\ref{lem:4_5} in Appendix~\ref{app:cuts-gauss} we deduce that diagonal occupation vanishes, hence our quenched Gaussian mass is strictly positive.

\begin{proposition}[Vanishing diagonal occupation]\label{prop:4_6}
Along every Gaussian sequence, under $P_{0,0}^{++}$, for each fixed finite $T > 0$,
\begin{equation}\label{eq:4_8}
\lim_{\rho \downarrow 0} \limsup_{r \to \infty} \frac{1}{n(r)} \mathbb{E}_{0,0}^{++}\!\left[\sum_{0 \le h \le T n(r)} \mathbf{1}_{\{|Z_h| \le \rho r\}}\right] = 0.
\end{equation}
\end{proposition}

\begin{proposition}[Independent joint limit for shared paths]\label{prop:4_7}
Along every Gaussian sequence, under $P_{0,0}^{++}$, the pair $(B_1^r, B_2^r)$ defined in~\eqref{eq:sec4_traj} converges functionally to two independent Brownian motions, each of variance parameter $\sigma_*^2$.
\end{proposition}

\begin{corollary}[Quenched Gaussian mass]\label{cor:4_8}
Along every Gaussian sequence, the quenched path under $D(0)$-conditioning converges in $Q$-probability to Brownian motion of variance parameter $\sigma_*^2$ in the sense of bounded continuous path tests on~\eqref{eq:sec4_traj}. For every $\rho > 0$ and every $b^*(r) \to \infty$, setting $H = \lfloor n(r) \rfloor$, there exists $c_\rho > 0$ depending only on $\rho$ and $Q$ such that
\begin{equation}\label{eq:4_11}
Q\!\left(\frac{K_H(0, \{W_H \le b^*(r) r,\; |Y_H - b_H| \le \rho r\})}{a_H(0)} \ge c_\rho\right) \longrightarrow 1.
\end{equation}
The same assertion holds at every translated starting site $x \in \mathbb{Z}^d$.
\end{corollary}

\section{Clipping Paths on Arbitrary Scales}\label{sec:clipping}

On non-Gaussian scales large single jumps can break a Brownian limit, yet our proof needs nothing more than a positive fraction of quenched mass inside a tube of width $\eta r$ over height $T n(r)$. Here we chain our short-block survival bound (Proposition~\ref{prop:3_7}) across marked collars so that we prove the clipping bound below on all scales (via Lemma~\ref{lem:5_2} in Appendix~\ref{app:kernels-stages}), which is our main tool when we prove our $k$-tuple kernel bounds in Section~\ref{sec:kernels}.

\begin{proposition}[Clipping at arbitrary scales]\label{prop:5_1}
For any fixed $0 < T < \infty$, $\eta > 0$, and $p_{\mathrm{err}} > 0$, there exists $d_0 > 0$ such that for all sufficiently large $r$, some deterministic slope $s_r \in \mathbb{R}$ satisfies, with $H_{\mathrm{tot}} := \lceil T n(r) \rceil$,
\begin{equation}\label{eq:5_1}
Q\!\left(K_{H_{\mathrm{tot}}}\!\left(x,\, \left\{\max_{0 \le j \le H_{\mathrm{tot}}} |Y_j - j s_r| \le \eta r\right\}\right) \ge d_0\right) > 1 - p_{\mathrm{err}}.
\end{equation}
The bound holds at every prescribed starting site $x \in \mathbb{Z}^d$ with the same $d_0$ and $s_r$, and taking first-hit prefixes yields the same lower bound at every shorter horizon $0 \le H \le H_{\mathrm{tot}}$.
\end{proposition}

\section{Kernel Tools and Zero-Leakage Collar-Copy Shifts}\label{sec:kernels}

Here we lift single-walk clipping to $k$-tuples of quenched walks that are independent given $\omega$, so that we can use them in our separated stages (Section~\ref{sec:stages}) and our outward-order bound (Section~\ref{sec:stationary}). In Appendix~\ref{app:kernels-stages} we state and prove the remaining kernel tools, including Lemmas~\ref{lem:6_1}, \ref{lem:6_3} and Propositions~\ref{prop:6_2}, \ref{prop:6_4}.

In Sections~6--8 we still use the signed coordinate frame from Section~\ref{sec:regen}, with height $x_1 = x \cdot e_1$, horizontal slices $\mathbb{Z}^{d-1}$, and collar width $M = R + 1 \ge 1$. Since $|x_1 - y_1| \le \|x - y\|_\infty$, two sets separated vertically by $M$ or more layers lie at $\ell_\infty$-distance $> R$, so their environment $\sigma$-algebras are $Q$-independent.

Throughout we fix $k \ge 2$. Given any probability measure $\pi$ on $k$-tuples of horizontal sites $x = (x^{(1)}, \dots, x^{(k)}) \in (\mathbb{Z}^{d-1})^k$ on a layer $u \in \mathbb{Z}$, we put
\[
\Gamma_{u, h}^\pi := \int \Big(\bigotimes_{i=1}^k K_{u \to u+h}^\omega(x^{(i)}, \cdot)\Big)\, \pi(dx)
\]
for our quenched $k$-tuple submeasure from layer $u$ to layer $u + h$ on paths that do not drop below $u$. When $u$ is clear or shifted to $0$ by stationarity we write $\Gamma_h^\pi = \Gamma_{0,h}^\pi$, and we set
\[
\operatorname{sep}(x) := \min_{1 \le i < j \le k} \big|x_2^{(i)} - x_2^{(j)}\big|
\]
for the second-coordinate gap of $x = (x^{(1)}, \dots, x^{(k)})$. For $d' > 0$ and an integer $h \ge 1$ we let
\[
R_h(d') := \Big\{ \max_{0 \le s \le h} \max_{1 \le i, j \le k} \big| Y_s^{(i)} - Y_s^{(j)} \big| \le d' \Big\},
\]
where $Y_s^{(i)}$ is the second-coordinate shift of walk $i$ from its start at its first hit of relative height $s$. Since $R_h(d')$ depends on relative motions alone, it cuts $\operatorname{sep}(x)$ by $\le d'$ and its budgets add when we chain paths.

\begin{lemma}[Zero-leakage deterministic collar-copy shift]\label{lem:6_0}
Let $u \in \mathbb{Z}$, let $m \ge 1$ be an integer, and let $\pi$ be any probability measure on $(\mathbb{Z}^{d-1})^k$ that is measurable with respect to $\mathcal{F}_u$. For every environment $\omega$ in the full-measure uniform-ellipticity set and every horizontal tuple $z = (z^{(1)}, \dots, z^{(k)}) \in (\mathbb{Z}^{d-1})^k$, the quenched no-drop kernel across $m$ layers satisfies
\begin{equation}\label{eq:6_1}
\bigotimes_{i=1}^k K_{u \to u+m}^\omega(z^{(i)}, z^{(i)}) \ge \kappa^{km}.
\end{equation}
Hence, for every integer $H \ge m$ and every nonnegative measurable functional $F$ on $k$-tuple trajectories from layer $u + m$ to layer $u + H$ that stay at or above layer $u + m$,
\begin{equation}\label{eq:6_2}
\Gamma_{u, H}^\pi(F_{\mathrm{ext}}) \ge \kappa^{km} \, \Gamma_{u+m, H-m}^\pi(F),
\end{equation}
where $F_{\mathrm{ext}}$ evaluates $F$ on the suffix after $m$ consecutive $+e_1$ steps for each particle, and $\pi$ on the right-hand side is the unmodified vertical translate of $\pi$ placed on layer $u + m$. When $m \ge M = R + 1$, the starting distribution $\pi$ on layer $u + m$ is $\mathcal{F}_u$-measurable and strictly $Q$-independent of all environment rows at layers $\ge u + m$, while all horizontal coordinates, relative displacements, and pairwise separations are preserved identically.
\end{lemma}

\begin{proof}
From any $(u, z^{(i)})$ a walk that takes $m$ straight $+e_1$ steps never drops below layer $u$, lands at $(u+m, z^{(i)})$, and has quenched weight $\prod_{j=0}^{m-1} \omega((u+j, z^{(i)}), e_1) \ge \kappa^m$, so our $k$-fold product gives us \eqref{eq:6_1}. To prove \eqref{eq:6_2} we restrict our $k$-tuple kernel from layer $u$ to paths that start with those $m$ upward steps and remain at or above $u + m$ afterward; by the quenched Markov property at first hits of layer $u + m$ we obtain \eqref{eq:6_2}, since no path above $u + m$ can visit below $u$. In addition any site with $x_1 \ge u + m$ is at $\ell_\infty$ distance $\ge m$ from every site with $x_1 < u$, hence when $m \ge R + 1$ finite-range dependence tells us that $\mathcal{F}_u$ and $\sigma(\omega(x, \cdot) : x_1 \ge u + m)$ are $Q$-independent.

Below we use this shift as a composition rule. Suppose we choose a submeasure $\nu$ of $\Gamma_{u, h}^\pi$ with $\|\nu\| > 0$ that is $\mathcal{F}_{u+h}$-measurable, normalize its endpoint marginal to $\pi' = \nu / \|\nu\|$, copy $\pi'$ up by $m \ge M$ layers via Lemma~\ref{lem:6_0}, and continue from layer $u + h + m$ with a local no-drop kernel. Then $\|\nu\| \kappa^{km}$ times our continued mass sits inside the original-floor kernel $\Gamma_{u, h+m+h'}^\pi$, and the translated upper environment on layers $\ge u + h + m$ is independent of $\mathcal{F}_{u+h}$ under $Q$.
\end{proof}

\begin{figure}[t!]
\centering
\includegraphics[width=0.98\textwidth]{fig2_frd_mechanisms.pdf}
\caption{Finite-range decoupling tools. (a)~In the deterministic collar-copy shift (Lemma~\ref{lem:6_0}), we copy the retained $\mathcal{F}_u$-measurable tuple law $\pi$ on $\{x_1 = u\}^k$ straight up across the inclusive $M$-layer collar $[u, u + R]$ ($M = R + 1$) by forced $+e_1$ steps of quenched probability $\ge \kappa^{kM}$, or $\ge \kappa^{k(M+1)}$ across $M + 1$ layers after a failure. Since no row in $[u, u + R]$ enters $\pi$, all layers $\ge u + M$ are $Q$-independent of $\mathcal{F}_u$. (b)~In the exact full-past regular conditional extension $\mathcal{K}_{\mathrm{ext}}^{(t_{i+m})}$ (Lemma~\ref{lem:8_2}), we extend $\omega|_{< t_{i+m}}$ above $t_{i+m}$ given $\mathcal{F}_{t_{i+m}}$ so that true $Q$-correlations across the $R$-thick boundary $[t_{i+m} - R, t_{i+m} + R - 1]$ are preserved with no splice error. When we omit the single initial collar $[t_i, t_i + R]$, the remaining upper half-space has exact marginal law $Q^\uparrow$.}
\label{fig:mechanisms}
\end{figure}

\subsection{An outward-order kernel}

In Section~\ref{sec:stationary} we rule out sustained exponential mass loss; we show that any two separated tails of our stationary profile can maintain their horizontal separation at polynomial quenched cost. For two sites $x, y$ on the same layer, say layer $0$, we define the quenched probability of outward order by
\[
p_H^{\to}(x, y) := \big(K_H^\omega(x, \cdot) \otimes K_H^\omega(y, \cdot)\big)\big\{Y_H^{(2)} \ge Y_H^{(1)}\big\},
\]
where both walks move in the same environment $\omega$ and stay at or above layer $0$. Thus $p_H^{\to}(x, y)$ is the quenched mass of pairs whose signed gap $y_2 - x_2$ does not shrink over $H$ layers.

\begin{proposition}[Outward order at polynomial cost]\label{prop:6_5}
There exist constants $A_\to, c > 0$ and a nonnegative random function $Z(x, y; \omega)$ of the upper half-space environment $\{\omega(z, \cdot) : z_1 \ge 0\}$ such that, simultaneously for all sites $x, y$ on layer $0$ (and by translation for any common starting layer, shifting the upper half-space accordingly) and every integer $H \ge 1$,
\begin{equation}\label{eq:6_7}
-\log p_H^{\to}(x, y) \le A_\to \log(1 + H) + Z(x, y; \omega), \qquad \sup_{x_1 = y_1 = 0} \mathbb{E}_Q\big[\exp(c Z(x, y; \omega))\big] < \infty.
\end{equation}
For every fixed truncation $B' \in (0, \infty)$, the capped remainder $Z(x, y; \omega) \wedge B'$ is approximable in $Q$-probability, uniformly over pairs $(x, y)$ on layer $0$, by bounded functions depending only on fixed-radius upper-row neighborhoods of $x$ and $y$.
\end{proposition}

\section{Separated Stages and Episode Bounds}\label{sec:stages}

Suppose toward a contradiction that~\eqref{eq:2_6} fails for $\beta = 1/2$ and some fixed $D_0 > 0$, so that $Q(a_N(0) < N^{-\beta}) \ge N^{-D_0}$ along infinitely many integers $N \to \infty$. If we condition $Q$ on this bad event we obtain our tilted environment law $Q_N(\cdot) = Q(\cdot \mid a_N(0) < N^{-\beta})$, whose relative entropy satisfies
\begin{equation}\label{eq:7_1}
\mathrm{KL}(Q_N \mid Q) = -\log Q\big(a_N(0) < N^{-\beta}\big) \le D_0 \log N.
\end{equation}
For any height scale $s > 0$ we set $r_s = \inf\{r > 0 : n(r) \ge s\}$. Across $[0, N]$ we build a sequence of episodes where every passing $k$-tuple stage multiplies $s$ by $e^{gb}$ and retains a fraction $\ge e^{-kb}$ of our $k$-walk mass, so that we obtain our per-episode loss bound $c_i \le B_0/k + 2b J_i$ in~\eqref{eq:7_7}. Any failed stage divides $s$ by $e^{fb}$ and restarts via Lemma~\ref{lem:6_0}. Since failed stages are rare under $Q$ with exponential decay, our entropy bound~\eqref{eq:7_1} keeps their expected count under $Q_N$ bounded by $O(\log N)$, and~\eqref{eq:7_8} controls our total stage count $J$. Since the losses telescope to $\sum_i c_i = -\log a_N(0) \ge \beta \log N$, the expected number of episodes $\mathbb{E}_{Q_N}[M_{\mathrm{ep}}]$ is of order $\log N$, as Lemma~\ref{lem:7_2} records in~\eqref{eq:7_9}. In Appendix~\ref{app:kernels-stages} we give our stage details and proofs.

\subsection{Separated extensions}

\begin{proposition}[Separated stages]\label{prop:7_1}
There exist fixed constants $f, g, \chi, K > 0$ and an integer $k \ge 2$ satisfying
\begin{equation}\label{eq:7_2}
\frac{1}{g} < \frac{\beta}{64}, \qquad \frac{(1 + f/g) D_0}{K} < \frac{\beta}{64},
\end{equation}
with the following property. For every sufficiently large fixed $b$, set $B := kb$; there exists a sufficiently large fixed floor $s_{\mathrm{fl}} = s_{\mathrm{fl}}(b, R, \kappa)$ such that, for every scale $s \ge s_{\mathrm{fl}}$, setting
\[
s_- := s e^{-fb}, \qquad s_+ := s e^{gb}, \qquad H := \lfloor s e^{\chi b} \rfloor,
\]
and for every deterministic initial probability $\pi$ on $(\mathbb{Z}^{d-1})^k$ supported on $\{\operatorname{sep} \ge r_s\}$, a fresh FRD environment of law $Q$ satisfies
\begin{equation}\label{eq:7_3}
\begin{aligned}
\Gamma_h^\pi\big\{\operatorname{sep}(\mathrm{endpoints}) \ge r_{s_-}\big\} &\ge e^{-B} \qquad (1 \le h \le H), \\
\Gamma_H^\pi\big\{\operatorname{sep}(\mathrm{endpoints}) \ge r_{s_+}\big\} &\ge e^{-B}
\end{aligned}
\end{equation}
with $Q$-probability at least $1 - e^{-2Kb}$. Each test in \eqref{eq:7_3} uses the full kernel from the stage base; passing an intermediate test imposes no restriction on later tests.
\end{proposition}

\subsection{Episode operation}

Using only the tests in~\eqref{eq:7_3}, we build adapted episodes across $[0, N]$, separated by zero-leakage collar-copy shifts over $M$ layers. Given $f, g, \chi, K, k$ from Proposition~\ref{prop:7_1}, we choose $b \ge (M + 1)\log(1/\kappa)$ large and fix $s_{\mathrm{fl}}$ so that Proposition~\ref{prop:7_1} applies, and we start our first episode at $t_0 = 0$.

At any episode start $t < N$, the normalized endpoint law of a single walk on layer $t$ is $\mu_t = K_t^\omega(0, \cdot) / a_t(0)$. From layer $t$ we push $\mu_t^{\otimes k}$ apart sideways until its separation satisfies $\operatorname{sep} \ge r_{s_{\mathrm{fl}}}$, and then we shift it straight upward by $M = R + 1$ layers onto $u = t + M$ using bounded-length paths of quenched weight $\ge e^{-B_0}$, where $B_0 = B_0(k, s_{\mathrm{fl}}, R, \kappa) < \infty$ is determined by our fixed stage parameters. From layer $u$ we then iterate the traversal and growth conditions of~\eqref{eq:7_3}. Between stages we apply Lemma~\ref{lem:6_0} across $M$ layers at cost $\kappa^{kM}$ after a success, or across $M + 1$ layers at cost $\kappa^{k(M+1)}$ after a failure, until the scale falls below $s_{\mathrm{fl}}$ or we reach $N$. In Appendix~\ref{app:kernels-stages} we give our full episode construction right before the proof of Lemma~\ref{lem:7_2}.

Over $[0, N]$ we write $J$ and $F$ for our total numbers of stages and failed stages, and $M_{\mathrm{ep}}$ for our number of episodes, with boundaries $0 = t_0 < t_1 < \dots < t_{M_{\mathrm{ep}}} = N$. For $0 \le i < M_{\mathrm{ep}}$ we set
\[
h_i := t_{i+1} - t_i, \qquad J_i := \#\{\text{stages in episode } i\}, \qquad c_i := \log\frac{a_{t_i}(0)}{a_{t_{i+1}}(0)}.
\]
Every non-terminal episode $0 \le i \le M_{\mathrm{ep}} - 2$ contains our initial injection collar of height $M = R + 1$, which gives us the lower bound
\begin{equation}\label{eq:7_6}
h_i \ge R + 1 \qquad (0 \le i \le M_{\mathrm{ep}} - 2).
\end{equation}
Every stage check and collar shift depends only on rows below its revealed horizon $u_{\mathrm{rev}}$, and our next stage starts at $u \ge u_{\mathrm{rev}} + M$. Every stage start and episode boundary $t_i$ is therefore a bounded stopping time for $(\mathcal{F}_t)_{t \ge 0}$; every stage sees a shifted upper field $\theta_{u e_1} \omega|_{\ge 0}$ whose law is $Q^\uparrow$ and which is independent of all rows we revealed earlier under $Q$.

\begin{lemma}[Episode bounds]\label{lem:7_2}
For sufficiently large fixed $b$, the episode construction satisfies $M_{\mathrm{ep}} \le J + 1$, the deterministic lower bound \eqref{eq:7_6}, and, for every $0 \le i < M_{\mathrm{ep}}$,
\begin{equation}\label{eq:7_7}
0 \le c_i \le \frac{B_0}{k} + 2b J_i, \qquad \log(1 + h_i) \le C(1 + J_i).
\end{equation}
For all sufficiently large $N$,
\begin{equation}\label{eq:7_8}
J \le \frac{\log N}{gb} + (1 + f/g) F + 1.
\end{equation}
Under the conditioned bad-event law $Q_N$, there exist constants $c, C > 0$ and $L_0 < \infty$ (independent of $N$) such that
\begin{equation}\label{eq:7_9}
c \log N \le \mathbb{E}_{Q_N}[M_{\mathrm{ep}}] \le \mathbb{E}_{Q_N}[M_{\mathrm{ep}} + J] \le C \log N, \qquad \mathbb{E}_{Q_N}\!\Big[\sum_{i=0}^{M_{\mathrm{ep}}-1} c_i \mathbf{1}_{\{J_i \le L_0\}}\Big] \ge c \log N.
\end{equation}
With the padding $t_i := N$ for $i \ge M_{\mathrm{ep}}$, each $t_i$ is a bounded $\mathcal{F}_t$-stopping time and $\{i < M_{\mathrm{ep}}\} = \{t_i < N\} \in \mathcal{F}_{t_i}$.
\end{lemma}

\section{Stationary Profiles, Exact Conditional Extensions, and the Contradiction}\label{sec:stationary}

From our tilted laws $Q_N$ and adapted episodes in Section~\ref{sec:stages} we extract a shift-invariant limiting array of local endpoint profiles whose normalization-loss rate is positive, $\mathbb{E} c_0 > 0$ (Figure~\ref{fig:mechanisms}(b)). In Appendix~\ref{app:stationary} we prove Lemmas~\ref{lem:8_1}, \ref{lem:8_3}, \ref{lem:8_4} and Proposition~\ref{prop:8_5}. Below we prove Lemma~\ref{lem:8_2}, Proposition~\ref{prop:8_6}, and Theorem~\ref{thm:1_1}.

\subsection{The stationary array and exact regular conditional extension}

Below we write $Q^\uparrow$ for the $Q$-law of the upper half-space environment $(\omega(l, z))_{l \ge 0, \, z \in \mathbb{Z}^{d-1}}$. Since $\Omega = \Delta_U^{\mathbb{Z}^d}$ is compact and metrizable, for every $t \in \mathbb{Z}$ there is a regular conditional probability kernel $\mathcal{K}_{\mathrm{ext}}^{(t)}(\omega|_{< t}, d\omega_{\ge t}) = Q(\omega|_{\ge t} \in d\omega_{\ge t} \mid \mathcal{F}_t)$, which is simply the vertical $t$-shift of $\mathcal{K}_{\mathrm{ext}} = \mathcal{K}_{\mathrm{ext}}^{(0)}$, where no Markov property is needed.

To build a stationary array we extend our episode sequence from Section~\ref{sec:stages} to all $i \in \mathbb{Z}$, where we put $t_i = 0$ for $i < 0$, $t_i = N$ for $i \ge M_{\mathrm{ep}}$, and $h_i = J_i = c_i = 0$ outside $0 \le i < M_{\mathrm{ep}}$. For every $i$ we set $\mu_i^* = K_{t_i}^\omega(0, \cdot) / a_{t_i}(0)$, and conditional on $\omega$ we sample independent anchors $U_{i, a} \sim \mu_i^*$ ($a \ge 1$) so that we can track widely separated mass clusters of $\mu_i^*$ modulo horizontal shifts in a subsequential limit and not lose mass at infinity.

For every $(i, m) \in \mathbb{Z} \times \mathbb{Z}_{\ge 1}$ we form $\widetilde{\omega}^{(i, m)}$ where we keep $\omega$ below $t_{i+m}$ and we sample all layers $\ge t_{i+m}$ from $\mathcal{K}_{\mathrm{ext}}^{(t_{i+m})}(\omega|_{< t_{i+m}}, \cdot)$, independently across $(i, m)$. Inside a countable compact product space (cf.~\cite[Theorem~3.2]{MV16}, \cite[Theorem~2.8]{BC20}) we record the compactified marks $(h_i, J_i, c_i)$, the horizontal anchor offsets $O_{ia, jb} = U_{j, b} - U_{i, a} \in \mathbb{Z}^{d-1} \cup \{\infty\}$, the local profiles $w_j^{ia}(z) = \mu_j^*(U_{i, a} + z) \in [0, 1]$, and the shifted extended upper fields
\begin{equation}\label{eq:8_1}
\widetilde{\Omega}_{i, m, a}^{(R)}(l, z) := \widetilde{\omega}^{(i, m)}\big(t_i + M + l, \, U_{i, a} + z\big) \qquad (m \ge 1, \, l \ge 0, \, z \in \mathbb{Z}^{d-1}),
\end{equation}
where $M = R + 1$. We let $\tau$ shift episode indices by $+1$, and we define the occupation-averaged law $L_N[F] = (\mathbb{E}_{Q_N}[M_{\mathrm{ep}}])^{-1} \mathbb{E}_{Q_N, \mathrm{aux}}[\sum_{i=0}^{M_{\mathrm{ep}}-1} F(\tau^i \mathrm{array})]$.

\begin{lemma}[Stationary episode limit]\label{lem:8_1}
Along a subsequence, $L_N$ converges weakly to a $\tau$-invariant probability law $L$. Under $L$, simultaneously for every $i \in \mathbb{Z}$,
\begin{equation}\label{eq:8_2}
R + 1 \le h_i < \infty, \qquad J_i, c_i < \infty, \qquad \mathbb{E}_L\big[c_i + \log(1 + h_i)\big] < \infty, \qquad \mathbb{E}_L[c_i] > 0.
\end{equation}
Every stored environment row is uniformly elliptic with bound $\kappa$.
\end{lemma}

For $i \in \mathbb{Z}$ and $m \ge 1$ we set $H_{i, m} = \sum_{s=i}^{i+m-1} h_s$ and $C_{i, m} = \sum_{s=i}^{i+m-1} c_s$. By \eqref{eq:8_2} we have $H_{i, m} \ge m(R + 1) \ge R + 1$ almost surely under $L$ for every $i \in \mathbb{Z}$ and $m \ge 1$. By the ergodic theorem (\cite[Theorem 6.2.1]{Dur19}) and $\mathbb{E}_L[c_0] > 0$, there exists $\zeta > 0$ such that the $\tau$-invariant event
\begin{equation}\label{eq:8_3}
E := \Big\{ \lim_{m \to \infty} \frac{C_{0, m}}{m} > \zeta \Big\}
\end{equation}
satisfies $L(E) > 0$.

\subsection{Exact conditional extension and finite-window entropy}

Here we recall relative entropy $\mathrm{KL}(P_1 \mid P_2) = \int f \log f\, dP_2$ ($f = dP_1 / dP_2$, or $+\infty$ if $P_1 \not\ll P_2$; see~\cite{KL51} and~\cite[Section~II-B]{SV16}) and its variational formula
\begin{equation}\label{eq:8_4}
\mathrm{KL}(P_1 \mid P_2) = \sup_{F \text{ bounded measurable}} \big( P_1 F - \log P_2 e^F \big).
\end{equation}
From~\eqref{eq:8_4} we get three standard facts: data processing under shared Markov kernels or projections, our binary bound $\mathrm{KL}(P_1 \mid P_2) \ge s \log(1/t) - \log 2$ for an event of probabilities $s$ and $t \in (0, 1)$, and joint lower semicontinuity under weak convergence on compact metric spaces. At index $i$ we write $A_i = ((O_{ia, ib})_{a, b \ge 1}, (w_i^{ia}(z))_{a \ge 1, z \in \mathbb{Z}^{d-1}})$, and we let $\mathcal{R}(A_i, d\phi)$ be our reference kernel on upper-field tuples $\phi = (\Omega_a)_{a \ge 1}$ where anchors in one finite-offset class share one shifted $Q^\uparrow$-field yet distinct classes get independent copies of $Q^\uparrow$.

\begin{lemma}[Finite-window entropy via exact conditional extension]\label{lem:8_2}
There exists a constant $C_E < \infty$ such that, for every $i \in \mathbb{Z}$ and every $m \ge 1$, the $L$-law of $(A_i, (\widetilde{\Omega}_{i, m, a}^{(R)})_{a \ge 1})$ has relative entropy at most $C_E m$ with respect to its own $A_i$-marginal followed by the reference kernel $\mathcal{R}(A_i, d\phi)$.
\end{lemma}

\begin{proof}
At finite $N$ we fix deterministic integers $i \ge 0$ and $m \ge 1$, and we set $\mathcal{H}_i = \sigma(\mathcal{F}_{t_i}, (U_{i, a})_{a \ge 1})$ and $\Phi_i^{(R)} = (\widetilde{\Omega}_{i, m, a}^{(R)})_{a \ge 1}$, so that $A_i$ is $\mathcal{H}_i$-measurable.

First we determine the conditional law of $\widetilde{\omega}^{(i, m)}|_{[t_i + M, \infty)}$ given $\mathcal{H}_i$ under $Q$ with the same anchor and extension draws. For any fixed $s \ge 0$ we restrict to $\{t_i = s\} \in \mathcal{F}_s$. Since $(U_{i, a})$ is determined by $\mathcal{F}_{t_i}$ and independent auxiliary draws, on $\{t_i = s\}$ the $\sigma$-field $\mathcal{H}_i$ is independent of $\sigma(\omega(x, \cdot) : x_1 \ge s + M)$ by finite-range dependence, as $\operatorname{dist}_\infty((-\infty, s - 1], [s + M, \infty)) = M + 1 > R$. Also $t_{i+m} \ge t_i$ is a bounded $(\mathcal{F}_t)$-stopping time. For any bounded measurable $G$ of $\widetilde{\omega}^{(i, m)}$ and any $E_s \in \mathcal{F}_s$ contained in $\{t_i = s\}$, we split over $\{t_{i+m} = n\} \in \mathcal{F}_n$ ($n \ge s$) and use the defining property of $\mathcal{K}_{\mathrm{ext}}^{(n)}$ to get
\[
\begin{aligned}
\mathbb{E}_{Q, \mathrm{aux}}\!\big[\mathbf{1}_{E_s} G(\widetilde{\omega}^{(i, m)})\big]
&= \sum_{n=s}^N \mathbb{E}_Q\!\Big[\mathbf{1}_{E_s \cap \{t_{i+m} = n\}} \int G\big(\omega|_{< n}, \omega'\big)\, \mathcal{K}_{\mathrm{ext}}^{(n)}(\omega|_{< n}, d\omega')\Big] \\
&= \sum_{n=s}^N \mathbb{E}_Q\!\big[\mathbf{1}_{E_s \cap \{t_{i+m} = n\}} G(\omega)\big] = \mathbb{E}_Q\!\big[\mathbf{1}_{E_s} G(\omega)\big].
\end{aligned}
\]
The exact conditional extension therefore preserves the full joint $Q$-law of $(\mathcal{F}_s, \omega)$ on $\{t_i = s\}$, so no splice error is introduced. When we restrict $G$ to layers $\ge s + M$ we find that under $Q$ given $\mathcal{H}_i$ the shifted field $(\widetilde{\omega}^{(i, m)}(t_i + M + l, z))_{l \ge 0, \, z \in \mathbb{Z}^{d-1}}$ has exact unconditioned law $Q^\uparrow$ and is independent of $\mathcal{H}_i$. We write $\mathcal{R}_N(A_i, d\phi)$ for the law of a single $Q^\uparrow$-field viewed from the anchor frames $(U_{i, a})_{a \ge 1}$. By horizontal shift invariance of $Q^\uparrow$, it is determined by $\mathcal{H}_i$ through the pairwise offsets in $A_i$, and $Q_{\mathrm{aux}}(\Phi_i^{(R)} \in d\phi \mid \mathcal{H}_i) = \mathcal{R}_N(A_i, d\phi)$.

For $t \ge 0$ we set $L_t = dQ_N|_{\mathcal{F}_t} / dQ|_{\mathcal{F}_t}$. Since the anchor sampling kernel at $i$ is the same under $Q_N$ and $Q$, the Radon--Nikodym derivative of $\mathcal{F}_{t_{i+m}}$ under $Q_N(\cdot \mid \mathcal{H}_i)$ against $Q(\cdot \mid \mathcal{H}_i)$ is $L_{t_{i+m}} / L_{t_i}$. Since we extend by the same Markov kernel $\mathcal{K}_{\mathrm{ext}}^{(t_{i+m})}$ under both $Q_N$ and $Q$, the likelihood ratio on the enlarged space of extended fields $\widetilde{\omega}^{(i, m)}$ is still $L_{t_{i+m}} / L_{t_i}$.

Next we discard all rows below $t_i + M$ to project $\widetilde{\omega}^{(i, m)}$ onto $\Phi_i^{(R)}$. On the short terminal event $t_{i+m} < t_i + M$, the discarded collar $[t_i, t_i + R]$ consists of resampled rows of $\widetilde{\omega}^{(i, m)}$ rather than unstopped rows of $\omega$. Since relative entropy can only decrease under projection, this step adds no error term. By \eqref{eq:8_4} for every bounded measurable $F$ we have
\[
\mathbb{E}_{Q_N, \mathrm{aux}}\!\big[F(A_i, \Phi_i^{(R)}) \,\big|\, \mathcal{H}_i\big] \le \mathbb{E}_{Q_N}\!\big[\log L_{t_{i+m}} - \log L_{t_i} \,\big|\, \mathcal{H}_i\big] + \log \int e^{F(A_i, \phi)} \, \mathcal{R}_N(A_i, d\phi).
\]
Then we multiply by $\mathbf{1}_{\{i < M_{\mathrm{ep}}\}} \in \mathcal{H}_i$, average over $i \ge 0$ as in $L_N$, and pull the logarithm outside by Jensen's inequality. The relative entropy of the $L_N$-law of $(A_0, \Phi_0^{(R)})$ against its own $A_0$-marginal followed by $\mathcal{R}_N(A_0, d\phi)$ can therefore be bounded above by
\[
\frac{1}{\mathbb{E}_{Q_N}[M_{\mathrm{ep}}]} \sum_{i=0}^{N-1} \mathbb{E}_{Q_N}\!\big[\log L_{t_{i+m}} - \log L_{t_i}\big] \le \frac{m \, \mathrm{KL}(Q_N \mid Q)}{\mathbb{E}_{Q_N}[M_{\mathrm{ep}}]} \le \frac{m D_0 \log N}{c \log N} =: C_E m.
\]
Here the sum telescopes since $t_i = N$ for $i \ge N$ and $\mathbb{E}_{Q_N}[\log L_{t_i}] = \mathrm{KL}(Q_N|_{\mathcal{F}_{t_i}} \mid Q|_{\mathcal{F}_{t_i}}) \ge 0$, and the last step uses \eqref{eq:7_1} and \eqref{eq:7_9}.

In Appendix~\ref{app:stationary} we check the weak convergence $L_N(dA_0) \otimes \mathcal{R}_N(A_0, d\phi) \Rightarrow L(dA_0) \otimes \mathcal{R}(A_0, d\phi)$ using clopen finite-offset neighborhoods. By lower semicontinuity of relative entropy we carry the bound $C_E m$ to $L$ at $i = 0$, and by shift invariance we extend it to every $i \in \mathbb{Z}$.
\end{proof}

\subsection{Profiles, shifted-collar updates, and multiplicities}

We partition all labels $(i, a)$ into equivalence classes by finite horizontal offset; within any class, profiles at time $j$ viewed from different anchors are translates of one another whose total mass is $\le 1$. Since every normalized profile $\mu_{i+m}^*$ divides our quenched kernel by $a_{t_{i+m}}(0) = e^{-C_{i,m}} a_{t_i}(0)$, forward evolution across $m$ episodes carries an exponential factor $e^{C_{i,m}}$ in~\eqref{eq:8_6}, which rules out vanishing-density dust and leads us to our stationary contradiction below.

\begin{lemma}[Sampling identities]\label{lem:8_3}
Under $L$, simultaneously for all $i, j \in \mathbb{Z}$, $a \ge 1$, and $z \in \mathbb{Z}^{d-1}$,
\begin{equation}\label{eq:8_5}
\lim_{n \to \infty} 2^{-n} \sum_{b=1}^{2^n} \mathbf{1}_{\{O_{ia, jb} = z\}} = w_j^{ia}(z) \qquad \text{almost surely.}
\end{equation}
Almost surely, no distinct label $(j, b) \neq (i, a)$ has finite offset $z$ from $(i, a)$ while $w_j^{ia}(z) = 0$.
\end{lemma}

\begin{lemma}[Shifted-collar profile updates and averaged survival]\label{lem:8_4}
Under $L$, almost surely for every $i \in \mathbb{Z}$, $m \ge 1$, and $a \ge 1$, writing $H := H_{i, m} \ge R + 1$, $C := C_{i, m}$, and $\Omega := \widetilde{\Omega}_{i, m, a}^{(R)}$, one has coordinatewise on $\mathbb{Z}^{d-1}$:
\begin{equation}\label{eq:8_6}
w_{i+m}^{ia} \ge e^C \kappa^{R+1} \, w_i^{ia} K_{H - R - 1}^{\Omega},
\end{equation}
where $K_0^{\Omega}$ is the identity kernel. Almost surely for every $i \in \mathbb{Z}$ and $m \ge 1$,
\begin{equation}\label{eq:8_7}
\limsup_{n \to \infty} 2^{-n} \sum_{a=1}^{2^n} a_{H_{i, m} - R - 1}\big(0; \widetilde{\Omega}_{i, m, a}^{(R)}\big) \le \kappa^{-(R+1)} e^{-C_{i, m}}.
\end{equation}
\end{lemma}

Below we call a current label $(i, a)$ \emph{proper} if $w_i^{ia}(0) > 0$, and \emph{dust} if $w_i^{ia}(0) = 0$.

\begin{proposition}[Finitely many persistent full-support profiles]\label{prop:8_5}
On the positive-probability $\tau$-invariant event $E$ of \eqref{eq:8_3}, there is no dust. The proper equivalence classes form the same finite nonempty collection at every time $i \in \mathbb{Z}$, and the profile of every proper class has full support on $\mathbb{Z}^{d-1}$.
\end{proposition}

\subsection{Eliminating positive stationary normalization growth}

To isolate a single profile, we condition $L$ on the positive-probability $\tau$-invariant event $E$, choose one of the finitely many persistent proper classes uniformly at random so that the choice commutes with $\tau$, and at every time $i$ recenter by the least current label $a_i$ of that marked class. In this way we obtain a stationary marked law $L^*$.

For a fixed integer $m \ge 1$ we write $H_m = H_{0, m} \ge m(R + 1) \ge R + 1$ and $C_m = C_{0, m}$. In the horizontal frame of time $0$ we let $w_0$ and $w_m$ be the marked profiles at times $0$ and $m$, and we set $\Omega_m = \widetilde{\Omega}_{0, m, a_0}^{(R)}$ for the shifted extended upper field viewed from $a_0$. By Lemma~\ref{lem:8_4} we have
\begin{equation}\label{eq:8_8}
w_m \ge e^{C_m} \kappa^{R+1} \, w_0 K_{H_m - R - 1}^{\Omega_m} \qquad \text{coordinatewise.}
\end{equation}

Under $L^*$ the profile $w_m$ has the same law as $w_0$ up to a random horizontal shift. For $D^* = (A_0, a_0)$, which determines $w_0$ and involves no future marks or profiles, our relative-entropy chain rule from Lemma~\ref{lem:8_2} (checked in Appendix~\ref{app:stationary}) tells us that for any fixed $m \ge 1$ the $L^*$-law of $(D^*, \Omega_m)$ has finite relative entropy with respect to the product reference law
\begin{equation}\label{eq:8_9}
L^*(dD^*) \otimes Q^\uparrow(d\Omega).
\end{equation}

\begin{proposition}[No positive stationary normalization rate]\label{prop:8_6}
Under the stationary marked law $L^*$, $\mathbb{E}_{L^*}[c_0] = 0$.
\end{proposition}

\begin{proof}
Given an integer separation parameter $L_{\mathrm{tail}} \ge 1$ and any full-support subprobability measure $w$ on $\mathbb{Z}^{d-1}$, we define the shift-invariant two-tail statistic
\[
T_{L_{\mathrm{tail}}}(w) := \max_{j \in \mathbb{Z}} \min\big\{ w(z_2 \le j), \, w(z_2 \ge j + L_{\mathrm{tail}}) \big\}.
\]
Since $w$ has full support and finite total mass, $0 < T_{L_{\mathrm{tail}}}(w) \le 1$, and a maximizing integer $j_{L_{\mathrm{tail}}}$ exists; we choose the smallest one in a measurable way. As $L_{\mathrm{tail}} \to \infty$ for a fixed full-support $w$, we have $j_{L_{\mathrm{tail}}} \to -\infty$ and $j_{L_{\mathrm{tail}}} + L_{\mathrm{tail}} \to +\infty$. Indeed if $j_{L_{\mathrm{tail}}}$ remained bounded below along a subsequence, the left tail would remain bounded away from zero even as the right tail vanished, hence shifting the cut left by $1$ would strictly raise the minimum; and the same argument shows that $j_{L_{\mathrm{tail}}} + L_{\mathrm{tail}} \to +\infty$.

For any fixed $m \ge 1$ we let $\alpha_-$ and $\alpha_+$ be the normalized restrictions of $w_0$ to $\{z_2 \le j_{L_{\mathrm{tail}}}\}$ and $\{z_2 \ge j_{L_{\mathrm{tail}}} + L_{\mathrm{tail}}\}$, put $\widetilde{H}_m = H_m - R - 1 \ge 0$, and let $Q_{L_{\mathrm{tail}}}$ be the mass of endpoint pairs $(u, v)$ with $v_2 - u_2 \ge L_{\mathrm{tail}}$ under
\[
\big(\alpha_- K_{\widetilde{H}_m}^{\Omega_m}\big) \otimes \big(\alpha_+ K_{\widetilde{H}_m}^{\Omega_m}\big).
\]
Every starting pair $(x, y)$ from $\alpha_- \otimes \alpha_+$ satisfies $y_2 - x_2 \ge L_{\mathrm{tail}}$. By finite relative entropy \eqref{eq:8_9}, the full-measure bound of Proposition~\ref{prop:6_5} transfers from $Q^\uparrow$ to $\Omega_m$ simultaneously for all countably many starting pairs and integer heights $\widetilde{H} \ge 1$, and it is trivial at $\widetilde{H} = 0$ since $p_0^\to = 1$. By Jensen's inequality we get
\[
\log Q_{L_{\mathrm{tail}}} \ge -A_\to \log(1 + H_m) - Z_{L_{\mathrm{tail}}}, \qquad Z_{L_{\mathrm{tail}}} := \iint Z\big((0, x), (0, y); \Omega_m\big)\, \alpha_-(dx)\,\alpha_+(dy).
\]
For our pushed-forward tails we write $\nu_\pm = \alpha_\pm K_{\widetilde{H}_m}^{\Omega_m}$, and we choose the smallest integer $j$ with $\nu_-(u_2 \le j) \ge Q_{L_{\mathrm{tail}}} / 2$. Then $\nu_-(u_2 < j) < Q_{L_{\mathrm{tail}}} / 2$, hence we have $\nu_+(v_2 \ge j + L_{\mathrm{tail}}) \ge Q_{L_{\mathrm{tail}}} / 2$; otherwise splitting $\{v_2 - u_2 \ge L_{\mathrm{tail}}\}$ into $u_2 < j$ and $u_2 \ge j$ would bound $Q_{L_{\mathrm{tail}}}$ below itself. Since both initial tails of $w_0$ have mass $\ge T_{L_{\mathrm{tail}}}(w_0)$, this cut and \eqref{eq:8_8} yield
\begin{equation}\label{eq:8_10}
\log T_{L_{\mathrm{tail}}}(w_m) - \log T_{L_{\mathrm{tail}}}(w_0) \ge C_m - (R + 1)\log(1/\kappa) - A_\to \log(1 + H_m) - Z_{L_{\mathrm{tail}}} - \log 2.
\end{equation}

To remove the environmental bias from $Z_{L_{\mathrm{tail}}}$, we show
\begin{equation}\label{eq:8_11}
\limsup_{L_{\mathrm{tail}} \to \infty} \mathbb{E}_{L^*}[Z_{L_{\mathrm{tail}}}] \le M_Z := \sup_{x, y} \mathbb{E}_Q[Z(x, y; \omega)] < \infty.
\end{equation}
In Appendix~\ref{app:stationary} we prove \eqref{eq:8_11} by local approximation past our $R$-halo.

For every fixed $L_{\mathrm{tail}}$ and $m$, the right side of \eqref{eq:8_10} is integrable under $L^*$ by Lemma~\ref{lem:8_1} and \eqref{eq:8_11}. The nonpositive variables $X = \log T_{L_{\mathrm{tail}}}(w_0)$ and $Y = \log T_{L_{\mathrm{tail}}}(w_m)$ have the same law by shift invariance of $T_{L_{\mathrm{tail}}}$ and stationarity of $L^*$, and $Y - X$ has integrable negative part by \eqref{eq:8_10}. Truncating both at $-B$ we get an integrable zero-mean difference whose positive and negative parts increase in monotone fashion to $(Y - X)_+$ and $(Y - X)_-$, so $\mathbb{E}_{L^*}[Y - X] = 0$. Taking expectations in \eqref{eq:8_10} and sending $L_{\mathrm{tail}} \to \infty$ via \eqref{eq:8_11}, we have
\begin{equation}\label{eq:8_12}
m \, \mathbb{E}_{L^*}[c_0] \le A_\to \, \mathbb{E}_{L^*}[\log(1 + H_m)] + (R + 1)\log(1/\kappa) + M_Z + \log 2.
\end{equation}
The term $(R + 1)\log(1/\kappa)$ is constant in $m$. Putting $Z_i = \log(1 + h_i)$ and using $\log(1 + H_m) \le \log m + \max_{0 \le i < m} Z_i$, we have for any $T > 0$
\[
\mathbb{E}_{L^*}[\log(1 + H_m)] \le \log m + T + m \, \mathbb{E}_{L^*}[Z_0 \mathbf{1}_{\{Z_0 > T\}}].
\]
Then we divide \eqref{eq:8_12} by $m$, we send $m \to \infty$, and we send $T \to \infty$ using $\mathbb{E}_{L^*}[Z_0] < \infty$ from Lemma~\ref{lem:8_1}. Thus we get $\mathbb{E}_{L^*}[c_0] \le 0$, and $c_0 \ge 0$, so we conclude that $\mathbb{E}_{L^*}[c_0] = 0$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:1_1}]
On our shift-invariant event $E$ of \eqref{eq:8_3} the ergodic theorem gives us $\mathbb{E}_{L^*}[c_0] \ge \zeta > 0$ and contradicts Proposition~\ref{prop:8_6}. No sequence of bad events $Q_N$ can exist, hence we have \eqref{eq:2_6} for $\beta = 1/2$ and any $D_0 > 0$. By Proposition~\ref{prop:2_5} our regeneration time $\tau_s$ has superpolynomial tails, so $\mathbb{E}_0^+[\tau_s] < \infty$ and $X_n / n$ converges almost surely under $P_0$ to a deterministic vector $v \in \mathbb{R}^d$ whose first coordinate is positive along our limiting ray from Corollary~\ref{cor:2_3}. When we undo our signed coordinate permutation from Section~2, we conclude that $X_n / n \to v$ almost surely under $P_0$ with $v \cdot \ell > 0$, which completes our proof of Theorem~\ref{thm:1_1}.
\end{proof}

\section{Discussion}\label{sec:discussion}

In Theorems~\ref{thm:1_1}--\ref{thm:1_3} we prove that Sznitman's ballisticity conjecture holds for all stationary, ergodic, uniformly elliptic, finite-range-dependent random environments in every dimension $d \ge 2$ and every range $R \ge 0$. With no Kalikow, Markovian, or Gibbs assumptions we prove $v \cdot \ell > 0$, superpolynomial tails, $(P_J^*)_u$ on the velocity hemisphere, and an annealed functional CLT. Between $d = 1$~\cite{Sol75} and polynomial mixing in $d \ge 3$~\cite{BZZ06}, we highlight three open questions.

\begin{openquestion}[Exponential and stretched-exponential mixing beyond finite range]\label{oq:mixing}
In Theorems~\ref{thm:1_1}--\ref{thm:1_3} we cover every finite range $R < \infty$, yet the examples of Bramson, Zeitouni, and Zerner~\cite{BZZ06} show that Theorem~\ref{thm:1_2} fails for general polynomially mixing laws in $d \ge 3$. If $Q$ is stationary, ergodic, uniformly elliptic, and exponentially or stretched-exponentially $\phi$-mixing or $\psi$-mixing with no $r$-Markovian or Gibbs assumption, does $P_0(A_\ell) = 1$ still force $v \cdot \ell > 0$, and is $P_0(A_\ell) \in \{0, 1\}$ true in $d \ge 3$?
\end{openquestion}

\begin{openquestion}[Quantitative velocity lower bounds and non-uniform ellipticity]\label{oq:speed}
Our multiscale profile argument in Sections~\ref{sec:kernels}--\ref{sec:stationary} is qualitative; can we make it quantitative so that we get explicit lower bounds on $v \cdot \ell$ in terms of $d$, $\kappa$, $R$, and $p_h$? Under finite-range dependence, does $P_0(A_\ell) = 1$ still imply $v \cdot \ell > 0$ if we relax uniform ellipticity to polynomial moments for $\omega(0, e)^{-1}$?
\end{openquestion}

\begin{openquestion}[Directional zero--one law in two dimensions under finite-range dependence]\label{oq:zero-one-2d}
In $d \ge 3$ we pair Theorem~\ref{thm:1_1} with the finite-range directional zero--one law of~\cite{Ope26b} so that we lift $P_0(A_\ell) > 0$ to $v \cdot \ell > 0$ in Theorem~\ref{thm:1_2}, yet in $d = 2$ Merkl and Zerner~\cite{MZ01} proved $P_0(A_\ell) \in \{0, 1\}$ for i.i.d.\ environments. In $d = 2$, is $P_0(A_\ell) \in \{0, 1\}$ true for every stationary, ergodic, uniformly elliptic, finite-range-dependent law with $R \ge 1$?
\end{openquestion}

\appendix

\section{Technical Proofs for Marked Regeneration and Theorem~\ref{thm:1_3}}\label{app:regen}

\begin{proof}[Proof of Lemma~\ref{lem:2_1}]
In~\cite[Section~2]{Ope26b}, both~\cite[Lemma~2.1]{Ope26b} and~\cite[Propositions~2.2--2.4]{Ope26b} use only Assumptions~1--3, the Lipschitz bound~\eqref{eq:2_1}, uniform ellipticity~\eqref{eq:1_2}, and $M_0 > d R + 1$. The dimension hypothesis $d \ge 3$ enters later in~\cite{Ope26b} when two directional escapes are played off against each other. Since $P_0(A_\ell) = 1 > 0$ we obtain $p_h > 0$ from~\cite[Proposition~2.3]{Ope26b}, items~2 and~3 from~\cite[Proposition~2.2]{Ope26b}, and $\mathbb{E}_{\widehat{P}_h}[L] < \infty$ from~\cite[Proposition~2.4]{Ope26b}. In detail we let $S$ count the ordinary strict records between successive cuts. Every record raises $h$ by $\le 1$, so $L \le S$. By~\cite[Equation~(2.10)]{Ope26b} we have $\widehat{P}_h(i + M_0 \text{ is a cut index}) \ge \xi_0 p_h$, and by the elementary renewal theorem we obtain $1 / \mathbb{E}_{\widehat{P}_h}[S] \ge \xi_0 p_h$, so $\mathbb{E}_{\widehat{P}_h}[L] \le \mathbb{E}_{\widehat{P}_h}[S] \le (\xi_0 p_h)^{-1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:2_2}]
In this proof we adapt the ratio-capping contradiction of~\cite[Proposition 2.2]{Ope26a} to range-$R$ dependence; we insert a constant-weight marked launch script that clears the range-$R$ neighborhood of both our tilted $Y$-barrier and our terminal height cut. Suppose toward a contradiction that $\mathbb{E}_{\widehat{P}_h}[\mathcal{R}] = \infty$. For $s > 0$ we put $I(s) = \mathbb{E}_{\widehat{P}_h}[\min(\mathcal{R}, s)]$, which is increasing, concave, unbounded, and $o(s)$ as $s \to \infty$, and we set $H_k = \sum_{j=1}^k L_j$ with $H_0 = 0$.

By Lemma~\ref{lem:2_1} and the strong law for the i.i.d.\ widths $(L_j)$, there exist $c > 0$, $C < \infty$, and $C_0 \ge 1$ such that $c k - C_0 \le H_k \le C k + C_0$ for all $k \ge 0$ with $\widehat{P}_h$-probability greater than $0.95$. Then we choose an integer $C_1$ with $C_1 c > C + 4$, we fix $b > 1/c$, and we choose $\eta > 0$ so that $4 C_1 \eta < 0.1$. For large $a \ge 1$ we let $N$ be the least positive integer with $I(a N) \ge \eta a$; then $N \to \infty$ and $\eta a \le I(a N) < 2 \eta a$. When we apply Hopf's maximal ergodic inequality~\cite{Gar65} to the truncated radii $\min(\mathcal{R}_j, a C_1 N)$ as in~\cite[Proposition 2.2]{Ope26a}, we find that with $\widehat{P}_h$-probability greater than $0.8$ the first $C_1 N$ words satisfy both the height bounds above and $\sum_{j=1}^k \mathcal{R}_j \le a k$ for all $1 \le k \le C_1 N$.

For the barrier we take a large $B > 1$, we choose $i_0$ so that $\sum_{i \ge i_0} \widehat{P}_h(L > i) < \eta / (4B)$ and $C(i-1) + C_0 + i \le (C+2)i$ for all $i \ge i_0$, and take $a$ large enough that $N \ge i_0$ and $I(B a i_0) < \eta a / 4$. Next we count indices $i \in [i_0, N]$ where $\mathcal{R}_i > B a i$, $L_i \le i$, and all earlier words are within the template. As in~\cite[Proposition 2.2]{Ope26a}, there are constants $c_2 > 0$ independent of $B$ and $a$ and $c_3 > 0$ such that the union over the $2d$ signed coordinate vectors $u \in U$ of the events~\eqref{eq:2_4} has raw probability $\ge p_h c_2 / B$, where $\zeta$ is the exit time from $\{h \ge 0, \, M_n \le (C+2) N\}$.

Given $u \in U$ we put $Q_n = Y_u(X_n) / [a(1 + M_n)]$ and look at any finite prefix ending at the first crossing $\sigma < \zeta$ of $Q_n > t$. Since $M_j$ is nondecreasing we have $Y_u(X_j) \le t a (1 + M_j) \le t a (1 + M_\sigma) < Y_u(X_\sigma)$ for all $j < \sigma$. Every departure site $x$ before $\sigma$ therefore satisfies $Y_u(x) < Y_u(X_\sigma)$ and $h(x) \le (C+2)N$, and \eqref{eq:2_1} gives
\[
|Y_u(x) - Y_u(y)| \le (1 + b a d) \|x - y\|_\infty \qquad \text{for all } x, y \in \mathbb{Z}^d.
\]
To launch clear of the past we fix an integer length
\[
M_0' > C_0 + d R + 2 \qquad \text{with} \qquad M_0' b > (1 + b d) R + 1 + b C_0 + 2.
\]
From $X_\sigma$ we prescribe $M_0'$ consecutive steps $a_{v_0}$ with mark $0$ on the first step and mark $1$ on the rest, so that our launch script has no active departures and has exact probability $\lambda^{M_0'}$, which is independent of $\omega$. Thus it raises $h$ by $M_0'$ and raises $Y_u$ by at least $M_0'(b a - 1)$.

At its endpoint $z_0 = X_\sigma + M_0' a_{v_0}$ we impose a translated $\widehat{P}_h$-continuation whose first $C_1 N$ marked regeneration words satisfy the template above, an event of mass $> 0.8 p_h$. Inside word $k + 1$ ($0 \le k < C_1 N$), every site $y$ satisfies
\[
Y_u(y) - Y_u(X_\sigma) \ge M_0'(b a - 1) + b a (c k - C_0) - a(k + 1) = a(b c - 1) k + \big(M_0' b - b C_0 - 1\big) a - M_0' > (1 + b a d) R
\]
for all sufficiently large $a$, since $b c > 1$ and $M_0' b - b C_0 - 1 > (1 + b d) R + 2$. Every site of our first $C_1 N$ template words is therefore at $\ell_\infty$ distance $> R$ from every prefix departure site, since every prefix departure has $Y_u < Y_u(X_\sigma)$. For the terminal marked cut of our $C_1 N$-th template word we have height bounded below by
\[
h(X_\sigma) + M_0' + c C_1 N - C_0 > (C + 2) N + d R + 2
\]
for large $N$. Any site visited after that cut has height above $(C+2)N + d R$, hence by \eqref{eq:2_1} it lies at $\ell_\infty$ distance $> R$ from all prefix departures. Since the $M_0'$ launch steps carry no active departures, by Lemma~\ref{lem:2_1}(1) we obtain exact factorization, so the continuation has conditional raw probability $\ge \varepsilon_0 = 0.8 \lambda^{M_0'} p_h > 0$, independent of $B, a, t$, and the prefix. Along this continuation the walk exits $\{M_n \le (C+2)N\}$ by the end of the $C_1 N$-th template word, and $Q_n$ remains below $t + K$ for a constant $K$ independent of $B, a, t$ as in~\cite[Proposition 2.2]{Ope26a}. Next we iterate across the levels $t_j = 1 + j K$ and bound the probability of \eqref{eq:2_4} by $C' e^{-c' B}$, which contradicts the lower bound $p_h c_2 / B$ for large $B$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:2_3}]
By Lemma~\ref{lem:2_1} and Proposition~\ref{prop:2_2} the i.i.d.\ marked regeneration displacements have finite nonzero mean $w$ with $h(w) = \mathbb{E}_{\widehat{P}_h}[L] > 0$, and by Borel--Cantelli we have $\mathcal{R}_k / k \to 0$ almost surely. Here we interpolate inside every word and ignore the finite initial prefix to get $X_n / \|X_n\| \to r = w / \|w\|$ almost surely with $r \cdot \ell > 0$. Here we choose a signed coordinate axis on which $r$ has positive coordinate and relabel it $e_1$; this leaves $\mathbb{Z}^d$, $U$, $\kappa$, and the $\ell_\infty$ range $R$ unchanged and gives $P_0(A_{e_1}) = 1$. For the coordinate height $x_1$ we have $|x_1 - y_1| \le \|x - y\|_\infty$, improving \eqref{eq:2_1} by a factor of $d$. A connector script of $M = R + 1$ consecutive $+e_1$ steps with mark $0$ first, then $M - 1$ marks $1$, and weight $\xi = \lambda^M$ separates every active prefix row $x_1 < r$ from every continuation row $x_1 \ge r + M$ by $\ell_\infty$ distance $\ge M > R$. Hence we apply Lemma~\ref{lem:2_1} and Proposition~\ref{prop:2_2} with height $x_1$ and $M = R + 1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:2_4}]
By uniform ellipticity the walk cannot remain forever in any finite slab under $P_{x,\omega}$, hence $a_H(x) \downarrow q(x)$ pointwise on the full-measure ellipticity set. To check that $q(0) > 0$ almost surely with no independent layers, we combine $P_0(A_{e_1}) = 1$, stationarity, and countability of $\mathbb{Z}^d$ and get a full-measure shift-invariant event $\Omega_1$ on which uniform ellipticity holds everywhere and $P_{x,\omega}(A_{e_1}) = 1$ for every $x \in \mathbb{Z}^d$. Here we fix $\omega \in \Omega_1$ and suppose $q(x) > 0$ for some $x \in \mathbb{Z}^d$. On $D(x) \cap A_{e_1}$ of quenched probability $q(x) > 0$, the walk makes a last visit to layer $\{y_1 = x_1\}$ at some finite time $n$, steps by $+e_1$ to layer $x_1 + 1$, and never falls below $x_1 + 1$ again. Here we sum over $n \ge 0$ and departure sites $y$ with $y_1 = x_1$, apply the quenched Markov property at time $n$, and write
\[
0 < q(x) = \sum_{n=0}^\infty \sum_{y_1 = x_1} P_{x,\omega}\!\Big(X_n = y,\, \min_{0 \le j \le n} (X_j)_1 \ge x_1\Big)\, \omega(y, e_1)\, q(y + e_1).
\]
Hence at least one site $z = y + e_1$ on layer $x_1 + 1$ satisfies $q(z) > 0$. Any other site $w'$ on layer $x_1 + 1$ can move to $z$ in $\|w' - z\|_1$ horizontal steps within that layer and not fall below $x_1 + 1$, hence $q(w') \ge \kappa^{\|w' - z\|_1} q(z) > 0$. Likewise any site $w$ with $w_1 \le x_1$ reaches layer $x_1 + 1$ in $x_1 + 1 - w_1$ upward steps $+e_1$, hence $q(w) > 0$. By upward induction, on $\Omega_1$ the condition $q(x) > 0$ forces $q(y) > 0$ for every $y \in \mathbb{Z}^d$. The event $E_+ = \Omega_1 \cap \{q(0) > 0\} = \Omega_1 \cap \{\forall y \in \mathbb{Z}^d, \, q(y) > 0\}$ is therefore shift-invariant. Since $\mathbb{E}_Q[q(0)] = p > 0$, we have $Q(E_+) > 0$, and by ergodicity (Assumption~1) we get $Q(E_+) = 1$.

For the inverse moment \eqref{eq:2_5} we set $\mu_H(\cdot) = K_H^\omega(0, \cdot) / a_H$ for the $\mathcal{F}_H$-measurable quenched probability measure at the first hit on layer $H$. For $H \ge 0$ we append $M = R + 1$ straight $+e_1$ steps from every site $x$ on layer $H$, where every step has quenched weight $\ge \kappa$, and impose $D$ from $x + M e_1$; this gives
\[
q(0) \ge a_H \, \kappa^M \int q(x + M e_1) \, \mu_H(dx).
\]
Every $q(x + M e_1)$ depends only on rows at heights $\ge H + M > H + R$, hence it is independent of $\mathcal{F}_H$ with the same marginal law as $q(0)$ under $Q$. On $\{q(0) / a_H < s\}$, more than half of the $\mu_H$-mass lies on sites where $q(x + M e_1) \le 2 s \kappa^{-M}$. By conditional expectation and Markov's inequality we find
\[
Q\big(q(0) / a_H < s \;\big|\; \mathcal{F}_H\big) \le 2 Q\big(q(0) \le 2 s \kappa^{-M}\big).
\]
If we split over the values of any finite $\mathcal{F}_t$-stopping layer, we get the same conditional estimate there. Since $q(0) > 0$ almost surely we choose $\delta \in (0, \kappa^{M+1})$ small enough that $\rho = 2 Q(q(0) \le 2 \delta \kappa^{-(M+1)}) < 1$, and we put $H_j = \inf\{H \ge 0 : a_H < \delta^j\}$ for $j \ge 1$. One upward step gives $a_{H+1} \ge \kappa a_H$, hence on $\{H_j < \infty\}$ we have $a_{H_j} \ge \kappa \delta^j$. Thus $\{H_{j+1} < \infty\} \subseteq \{q(0)/a_{H_j} < \delta/\kappa\}$, and we have $Q(H_{j+1} < \infty \mid \mathcal{F}_{H_j}) \le \rho$ on $\{H_j < \infty\}$. By induction on $j$ we get $Q(q(0) < \delta^j) = Q(H_j < \infty) \le \rho^{j-1}$. Then we choose $\lambda_0 > 0$ with $\rho \delta^{-\lambda_0} < 1$ and sum over $\delta^{j+1} \le q(0) < \delta^j$ to conclude \eqref{eq:2_5}.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:2_5}]
\emph{Uniform spatial confinement.} To bound lateral spread we fix a signed lateral coordinate vector $u \in \{\pm e_2, \dots, \pm e_d\}$, an integer $W \ge 1$, and a starting site $x \in \mathbb{Z}^d$ with $0 \le x_1 \le W$. By Corollary~\ref{cor:2_3} if we take $b > \max(2 R, 2 / r_1)$ then $Y(z) = u \cdot z + b z_1$ is transient to $+\infty$ almost surely. By Lemma~\ref{lem:2_1} in direction $Y$ we get positive raw probability for $\{Y(X_n - X_0) \ge 0 \;\forall n \ge 0\}$. Since $X_n / \|X_n\| \to r$ with $r_1 > 0$, we choose $C_2$ large enough that $\{Y(X_n - X_0) \ge 0 \;\forall n \ge 0, \, \max_{0 \le n \le T_{W+1}} \|X_n - X_0\|_\infty \le C_2 (W + 1)\}$ has raw probability $\ge c_0 > 0$ for some fixed $c_0$ uniformly in $W \ge 1$. Here $|Y(z) - Y(z')| \le (1 + b)\|z - z'\|_\infty$ for all $z, z' \in \mathbb{Z}^d$, and one nearest-neighbor step shifts $Y$ by $\le 1 + b$.

Then we choose $C_3 > 2(1 + b) C_2 + 2 b M + 2(1 + b)$, and under $P_x$ we track the first time before $S_{W+1} \wedge S_{-1}$ when $Y(X_n - x) > j C_3 (W + 1)$ for $1 \le j \le W$. At that moment the walk is at a strict $Y$-record, since all earlier departures had strictly smaller $Y$, and its $Y$-overshoot is $\le 1 + b$. From that record we prescribe $M = R + 1$ marked constant-weight $+e_1$ steps of cost $\xi = \lambda^M$ with no active departures; they raise $Y$ by $b M > (1 + b) R$, and then we impose the translated favorable event above up to relative height $W + 1$.

Every site visited during that favorable event has $Y$-increment above $(1 + b) R$ over the record, hence by $|Y(z) - Y(z')| \le (1 + b)\|z - z'\|_\infty$ it lies at $\ell_\infty$ distance $> R$ from every prior departure. By Lemma~\ref{lem:2_1}(1) this continuation occurs with conditional probability $\ge \xi c_0 > 0$. Exit from the strip happens by relative height $W + 1$ past the script or earlier via $S_{-1}$, and before exit the launch overshoot plus the increase of $Y$ is below $1 + b + b M + (1 + b) C_2 (W + 1) < C_3 (W + 1)$. Conditionally at every crossing we therefore block the next crossing before exit with probability $\ge \xi c_0$. By induction over $j = 1, \dots, W$ we bound the chance of exceeding $C_3 (W + 1)^2$ before exit by $(1 - \xi c_0)^W$. Since $|(X_n - x)_1| \le W + 1$ before exit, by a union bound over all $2(d - 1)$ signed lateral coordinates we prove \eqref{eq:2_7}.

\emph{Superpolynomial decay of raw drop overshoots.} For $N \ge 1$ we put $\Delta u_N^{\mathrm{raw}} = u_N - u_{N+1} = P_0(T_N < T_{-1} < T_{N+1})$. On $\{T_N < T_{-1} < T_{N+1}\}$, every descending visit to levels $N, \dots, 0$ after $T_N$ occurs before $T_{N+1} \wedge T_{-1} = S_{N+1} \wedge S_{-1}$. At $x = 0$ with $W = N$ we apply \eqref{eq:2_7} so that we confine the walk through $T_{N+1} \wedge T_{-1}$ to $\mathcal{B}_{N+1} = [-C (N+1)^2, C (N+1)^2]^d \cap \mathbb{Z}^d$. By \eqref{eq:2_6}, translation invariance, and a union bound over the $|\mathcal{B}_{N+1}| \le (2 C (N+1)^2 + 1)^d$ sites, the environment event
\[
E_N^{\mathrm{good}} := \big\{ a_{N+1}(x) \ge (N+1)^{-\beta} \text{ for every } x \in \mathcal{B}_{N+1} \big\}
\]
satisfies $Q((E_N^{\mathrm{good}})^c) = O_D(N^{-D})$ for every $D > 0$. Here we take $\omega \in E_N^{\mathrm{good}}$ and restrict $\{T_N < T_{-1} < T_{N+1}\}$ to $\mathcal{B}_{N+1}$. At the first visits after $T_N$ to every descending layer $N, N - 1, \dots, 0$, by the quenched strong Markov property the walk hits layer $N + 1$ before dropping one further layer with probability $\ge a_{N+1}(x) \ge (N+1)^{-\beta}$. The confined quenched probability is therefore $\le (1 - (N+1)^{-\beta})^{N+1} \le \exp(-(N+1)^{1-\beta})$. From this bound, \eqref{eq:2_7}, and $Q((E_N^{\mathrm{good}})^c)$ we get superpolynomial decay of $\Delta u_N^{\mathrm{raw}}$ in $N$.

\emph{Duration tail and ballisticity.} For the duration bound we fix $A > 2d - 1 + \beta$ and set $E_N' = \{a_N(x + e_1) \ge N^{-\beta} \text{ for all } x \in \mathcal{B}_{N+1} \text{ with } 0 \le x_1 < N\}$. By \eqref{eq:2_6} the probability $Q((E_N')^c)$ decays superpolynomially. On $E_N'$, from any visit to $x \in \mathcal{B}_{N+1}$ with $0 \le x_1 < N$, the walk can take one $+e_1$ step and cross $N$ layers with no drop so that it leaves $[0, N]$ before returning to $x$; this occurs with quenched probability $\ge \kappa a_N(x + e_1) \ge \kappa N^{-\beta}$. By the quenched strong Markov property the visit count at every such site before $T_N \wedge T_{-1}$ is stochastically dominated by a geometric random variable of parameter $\kappa N^{-\beta}$. Since $\mathcal{B}_{N+1} \cap \{0 \le x_1 < N\}$ contains $\le C' N^{2d-1}$ sites, having $T_N \wedge T_{-1} > N^A$ inside $\mathcal{B}_{N+1}$ forces some site to be visited $\ge \lfloor N^A / (C' N^{2d-1}) \rfloor$ times. By a union bound over sites the quenched probability is $\le C' N^{2d-1} (1 - \kappa N^{-\beta})^{\lfloor N^{A - 2d + 1}/C' \rfloor}$, which decays stretched-exponentially since $A - 2d + 1 > \beta$. Hence $P_0(T_N \wedge T_{-1} > N^A)$ decays superpolynomially, and from
\begin{equation}\label{eq:2_10}
P_0^+(\tau_s > N^A) \le P_0^+(L_s > N) + p^{-1} P_0(T_N \wedge T_{-1} > N^A)
\end{equation}
we get superpolynomial decay of $P_0^+(\tau_s > t)$, which proves \eqref{eq:1_7}. In particular $\mathbb{E}_0^+[\tau_s] < \infty$. By Lemma~\ref{lem:2_1}(3) and the strong law of large numbers we get $X_n / n \to v = \mathbb{E}_0^+[X_{\tau_s}] / \mathbb{E}_0^+[\tau_s]$ almost surely, where $v_1 = \mathbb{E}_0^+[L_s] / \mathbb{E}_0^+[\tau_s] > 0$. Since $v$ is a positive multiple of the ray $r$ from Corollary~\ref{cor:2_3}, we have $v \cdot \ell > 0$.

\emph{Initial raw prefix tails.} For the minimum height we write $H_{\min} = -\min_{n \ge 0}(X_n)_1 \ge 0$. By translation invariance we have $P_0(H_{\min} \ge N) = P_0(S_{-N} < \infty) = P_{N e_1}(S_0 < \infty)$. Under $P_{N e_1}$, where $S_N = 0$, we decompose $\{S_0 < \infty\}$ into the disjoint events $F_k = \{S_{k N} < S_0 < S_{(k+1) N}\}$ for $k \ge 1$. For $k \ge 1$ we set $W_k = (k + 1) N - 1$ and $\mathcal{B}_{(k+1)N}' = [-2 C ((k+1)N)^2, 2 C ((k+1)N)^2]^d \cap \mathbb{Z}^d$, which covers the ball of radius $C((k+1)N)^2$ around $N e_1$ for $C \ge 1$. By \eqref{eq:2_6} and a union bound over $\mathcal{B}_{(k+1)N}'$, the event
\[
G_k := \Big\{\forall y \in \mathcal{B}_{(k+1)N}' : a_{(k+1)N}(y) \ge ((k+1)N)^{-\beta}\Big\}
\]
satisfies $Q(G_k^c) \le C_D ((k+1) N)^{-D}$ for every $D > 0$. On $F_k$ the walk started at $N e_1$ reaches $0$ or $(k+1)N$ no later than exiting $[0, W_k]$, since $W_k = (k+1)N - 1$. At $x = N e_1$ with width $W = W_k$ we apply \eqref{eq:2_7} so that we confine the walk to $\mathcal{B}_{(k+1)N}'$ until $S_0 \wedge S_{(k+1)N}$ off an event of probability $\le C e^{-c W_k}$.

For $\omega \in G_k$ we restrict to $\mathcal{B}_{(k+1)N}'$. At the first visits after $S_{k N}$ to every descending level $k N, k N - 1, \dots, 1$, the walk hits $(k+1)N$ before dropping another layer, and hence before hitting $0$, with quenched probability $\ge a_{(k+1)N}(y) \ge ((k+1)N)^{-\beta}$. By the quenched strong Markov property we have
\[
P_{N e_1, \omega}\big(F_k \cap \{\text{confined to } \mathcal{B}_{(k+1)N}'\}\big) \le \left(1 - ((k+1)N)^{-\beta}\right)^{k N} \le \exp\!\left(-\frac{1}{2}\sqrt{k N}\right).
\]
When we sum over $k \ge 1$, we find that $P_0(H_{\min} \ge N)$ decays superpolynomially in $N$. Under $P_0$ we run the same cut-detection trials and bound the first raw cut height by $(X_{\tau_1})_1 \le M + \sum_{j=1}^{K-1}(M + 1 + \widetilde{O}_j)$, which also has a superpolynomial upper tail. On $\{H_{\min} \le N,\, (X_{\tau_1})_1 \le N\}$ the walk lies above $-N - 1$ before $\tau_1$ and hits its first cut at $(X_{\tau_1})_1 \le N$, hence $\tau_1 = S_{(X_{\tau_1})_1} \le S_{N+1} \wedge S_{-N-1}$. To bound $R_0$ and $\tau_1$ we shift $[-N, N]$ upward by $N e_1$ with width $W = 2N$ and start at interior height $N$, and we combine \eqref{eq:2_7} at width $W = 2N$ with the visit-count bound above on $[-N, N]$, where box volume is $O(N^{2d})$ and threshold is $t = N^A$ for any fixed $A > 2d + 2$; thus we get
\[
\begin{aligned}
P_0\big(R_0 > C (2N + 1)^2\big) &\le P_0(H_{\min} > N) + P_0\big((X_{\tau_1})_1 > N\big) + C e^{-c N}, \\
P_0\big(\tau_1 > N^A\big) &\le P_0(H_{\min} > N) + P_0\big((X_{\tau_1})_1 > N\big) + C_D N^{-D}
\end{aligned}
\]
for every $D > 0$, which proves superpolynomial upper tails for both $R_0$ and $\tau_1$ under $P_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1_3} (assuming~\eqref{eq:2_6} and Proposition~\ref{prop:2_5})]
Item 1 is Proposition~\ref{prop:2_5}(2).

For item 2 we fix $u \in S^{d-1}$ with $v \cdot u > 0$ and $b > 0$, and we set $\Delta_k = (X_{\tau_{k+1}} - X_{\tau_k}) \cdot u$ and $R_k = \max_{\tau_k \le n \le \tau_{k+1}} \|X_n - X_{\tau_k}\|_\infty$ for $k \ge 1$. Under $P_0$ the pairs $(\Delta_k, R_k)_{k \ge 1}$ are i.i.d.\ with $\mu = \mathbb{E}[\Delta_1] = \mathbb{E}_0^+[\tau_s] (v \cdot u) > 0$ and finite moments of all positive orders by item 1. Suppose $\widetilde{T}_{-b L}^u < T_L^u$. Then either $R_0 \ge b L / (2 d)$ since $|x \cdot u| \le d \|x\|_\infty$, or for some $k \ge 1$ we have $(X_{\tau_k} - X_{\tau_1}) \cdot u - d R_k \le -b L / 2$. When we write $(X_{\tau_k} - X_{\tau_1}) \cdot u = \sum_{j=1}^{k-1} (\Delta_j - \mu) + (k-1)\mu$, the second case forces that for some $k \ge 1$, either
\[
d R_k \ge \frac{b L + (k-1)\mu}{4} \qquad \text{or} \qquad \sum_{j=1}^{k-1}(\Delta_j - \mu) \le -\frac{b L + (k-1)\mu}{4}.
\]
Then we choose an integer $q > J + 1$. By Markov's inequality and item 1 we have $\sum_{k=1}^\infty P(d R_k \ge (b L + (k-1)\mu)/4) \le C_q \sum_{k=1}^\infty (b L + (k-1)\mu)^{-2q} \le C_q' L^{1 - 2q}$. For the centered i.i.d.\ sum, Rosenthal's moment inequality or Marcinkiewicz--Zygmund gives $\mathbb{E}[|\sum_{j=1}^{k-1}(\Delta_j - \mu)|^{2q}] \le C_q k^q$, so by Markov's inequality we find
\[
\sum_{k=1}^\infty P\left(\sum_{j=1}^{k-1}(\Delta_j - \mu) \le -\frac{b L + (k-1)\mu}{4}\right) \le C_q \sum_{k=1}^\infty \frac{k^q}{(b L + (k-1)\mu)^{2q}} \le C_q'' L^{1 - q}.
\]
By item 1 we also have $P_0(R_0 \ge b L / (2d)) = O_q(L^{-q})$. Since $q - 1 > J$, when we multiply by $L^J$ and send $L \to \infty$ we establish \eqref{eq:1_8}.

For item 3, which is the annealed functional CLT, we define $Y_k = (X_{\tau_{k+1}} - X_{\tau_k}) - v (\tau_{k+1} - \tau_k) \in \mathbb{R}^d$ for $k \ge 1$. By Lemma~\ref{lem:2_1}(3) and item 1 the vectors $(Y_k)_{k \ge 1}$ are i.i.d.\ mean-zero with all moments finite. For $\Gamma = \operatorname{Cov}(Y_1)$ and $\Sigma = \Gamma / \mathbb{E}_0^+[\tau_s]$, we show that $\Gamma \succ 0$ and hence $\Sigma \succ 0$. Suppose toward a contradiction that $\theta \in \mathbb{R}^d \setminus \{0\}$ satisfies $\theta^T \Gamma \theta = 0$, whence $\theta \cdot (X_{\tau_s} - v \tau_s) = 0$ almost surely under $P_0^+$. Every marked regeneration word $\gamma$ with $W(\gamma) > 0$ has positive probability under $P_0^+$, hence $\theta \cdot (\operatorname{end}(\gamma) - v \, \operatorname{len}(\gamma)) = 0$ for all such $\gamma$. Since $\lambda = \kappa / 4$ every mark-$*$ transition has probability $\omega(x, e) - 2\lambda \ge \kappa / 2 > 0$. To force $\theta = 0$ we examine $d + 2$ explicit marked regeneration words in which every prefix step before the terminal $M$-step marked $+e_1$ script carries mark $*$, so no earlier candidates appear, all heights are nonnegative, and the terminal script starts from a strict height record:
\begin{itemize}
\item $\gamma_0$, which takes one mark-$*$ step $+e_1$ followed by the script of $M$ marked $+e_1$ steps (displacement $(M+1)e_1$ and length $M+1$);
\item $\gamma_0'$, which takes two mark-$*$ steps $+e_1$ followed by the script of $M$ marked $+e_1$ steps (displacement $(M+2)e_1$ and length $M+2$);
\item $\gamma_1^{\mathrm{back}}$, which takes four mark-$*$ steps $+e_1, -e_1, +e_1, +e_1$ (heights $0 \to 1 \to 0 \to 1 \to 2$, strict record at height $2$) followed by the script of $M$ marked $+e_1$ steps (displacement $(M+2)e_1$ and length $M+4$);
\item for every $j \in \{2, \dots, d\}$, $\gamma_j$, which takes two mark-$*$ steps $+e_j, +e_1$ (heights $0 \to 0 \to 1$, strict record at height $1$) followed by the script of $M$ marked $+e_1$ steps (displacement $e_j + (M+1)e_1$ and length $M+2$).
\end{itemize}

Every word has weight $W(\gamma) \ge (\kappa / 2)^4 \lambda^M > 0$. If we subtract $\gamma_0'$ from $\gamma_1^{\mathrm{back}}$, we get $2(\theta \cdot v) = 0$ and hence $\theta \cdot v = 0$. If we subtract $\gamma_0$ from $\gamma_j$ we find $\theta_j = \theta \cdot v = 0$ for every $j \in \{2, \dots, d\}$. From $\gamma_0$ we then get $(M+1)\theta_1 = (M+1)(\theta \cdot v) = 0$, hence $\theta_1 = 0$, which contradicts $\theta \neq 0$ and proves $\Sigma \succ 0$.

For the invariance principle we define $W^{(m)}(s) = m^{-1/2} \sum_{k=1}^{\lfloor m s \rfloor} Y_k$ and $k_n(t) = \max\{k \ge 1 : \tau_k \le \lfloor n t \rfloor\}$, where $k_n(t) = 0$ when $\lfloor n t \rfloor < \tau_1$. By coordinate tightness via one-dimensional step-process Donsker~\cite[Section 14, Theorem 14.1]{Bil99} and the multivariate finite-dimensional CLT, we have $W^{(m)} \Rightarrow B_\Gamma$ in $D([0, \infty), \mathbb{R}^d)$. By the strong law for the i.i.d.\ durations $\tau_{k+1} - \tau_k$ with finite $\tau_1$, the time change $\phi_n(t) = (k_n(t) - 1)_+ / n$ converges almost surely, uniformly on every compact interval $[0, T]$, to $\phi(t) = t / \mathbb{E}_0^+[\tau_s]$. By the random time-change composition lemma~\cite[Section 14, pp. 151--152]{Bil99} we deduce $W^{(n)}(\phi_n(t)) \Rightarrow B_\Gamma(\phi(t)) \stackrel{d}{=} B_\Sigma(t)$ in $D([0, \infty), \mathbb{R}^d)$. On $\{k_n(t) \ge 1\}$ we have
\[
X_{\tau_{k_n(t)}} - \tau_{k_n(t)} v = (X_{\tau_1} - \tau_1 v) + \sum_{j=1}^{k_n(t) - 1} Y_j = (X_{\tau_1} - \tau_1 v) + \sqrt{n}\, W^{(n)}(\phi_n(t)).
\]
Hence for every $t \in [0, T]$, on $\{k_n(t) \ge 1\}$ we get
\[
\big\| (X_{\lfloor n t \rfloor} - \lfloor n t \rfloor v) - \sqrt{n}\, W^{(n)}(\phi_n(t)) \big\|_\infty \le R_0 + \|v\|_\infty \tau_1 + R_{k_n(t)} + \|v\|_\infty (\tau_{k_n(t)+1} - \tau_{k_n(t)}).
\]
When $\lfloor n t \rfloor < \tau_1$ the left side is $\le R_0 + \|v\|_\infty \tau_1$, and $|n t - \lfloor n t \rfloor| \|v\|_\infty \le \|v\|_\infty$. Since $\mathbb{E}_0^+[R_s^3 + \tau_s^3] < \infty$, for every $\varepsilon > 0$ we have $P_0(\max_{1 \le k \le n T + 1} (R_k + (\tau_{k+1} - \tau_k)) > \varepsilon \sqrt{n}) \le (n T + 1) C (\varepsilon \sqrt{n})^{-3} \to 0$. Thus we conclude that $\sup_{0 \le t \le T} \|B^{(n)}(t) - W^{(n)}(\phi_n(t))\|_\infty \to 0$ in probability for every $T > 0$, which proves \eqref{eq:1_9}.
\end{proof}

\section{Two-Walk Scale Comparisons and Gaussian Limits}\label{app:cuts-gauss}

\subsection*{Proofs for Section~\ref{sec:cuts}}

\begin{proof}[Proof of asymptotic decoupling~\eqref{eq:3_3}]
To see \eqref{eq:3_3}, we fix $\varepsilon > 0$ and approximate $q(0) \in [0, 1]$ in $L^1(Q)$ within $\varepsilon$ by a $[0, 1]$-valued measurable function $f_K(\omega)$ that depends only on $[-K, K]^d$. Whenever $x_1 = y_1$ and $\|x - y\|_\infty > 2K + R$, the boxes $x + [-K, K]^d$ and $y + [-K, K]^d$ lie at $\ell_\infty$ distance $> R$, hence $f_K \circ \theta_x$ and $f_K \circ \theta_y$ are $Q$-independent. By stationarity and the triangle inequality we have $|\mathbb{E}_Q[q(x) q(y)] - (\mathbb{E}_Q[f_K])^2| \le 2\varepsilon$ and $|p^2 - (\mathbb{E}_Q[f_K])^2| \le 2\varepsilon$, which proves \eqref{eq:3_3}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:3_1}]
Here we work under our raw pair laws, which may be independent or shared. Given finite marked prefixes of both walks up to some integer height $H$, we advance them to their first hits of height $h_0 = H + 1$ so that all their active departures lie below $h_0$. From those arrival sites we force our $M$-step $+e_1$ connector script for both walks, which moves them straight up to $h_0 + M$ with weight $\xi^2$ and no active departures on $[h_0, h_0 + M - 1]$, and we then impose both no-drop events above $h_0 + M$. Since all active prefix departures are at height $\le h_0 - 1$ and all continuation departures are at height $\ge h_0 + M$, the $\ell_\infty$ gap between these deterministic row sets is $\ge M + 1 = R + 2 > R$.

By finite-range dependence and the two-walk form of~\cite[Lemma 2.1]{Ope26b} we find that both scripts and continuations succeed with conditional probability $\xi^2 p^2$ when the environments are independent and $\xi^2 p_2(x', y') \ge \xi^2 p_2 > 0$ when they are shared. Whenever a script fails or either walk later falls below $h_0 + M$, it happens in finite time, and since they are transient to $+\infty$ almost surely, they reach a fresh candidate height above both explored pasts. Since $\xi^2 p_2 > 0$ is uniform we conclude that the first common marked cut is almost surely finite under the raw laws. When we condition on $D(x) \cap D(y)$, whose probability is $p^2$ or $p_2(x, y) > 0$, finiteness is preserved, and as we iterate the continuation law below we obtain infinitely many common marked cuts almost surely.

For the continuation law we fix a pair $(w_1, w_2)$ of finite marked prefixes from $(x, y)$ to their first hits $(x', y')$ of a common relative height $L \ge M$. We call $(w_1, w_2)$ admissible if they both stay at or above $x_1$, both end with our $M$-step marked script from their first hits of $x_1 + L - M$ to $x_1 + L$, and every intermediate height $j \in [M, L - 1]$ where both run our $M$-step script from their first hits of $x_1 + j - M$ fails inside $(w_1, w_2)$ so that some prefix later drops below $x_1 + j$. Since every script begins at a first hit of $x_1 + L - M$, no earlier step can be taken from height $\ge x_1 + L - M$; since mark $0$ cannot coincide with mark $1$, no two scripts can overlap and no script can straddle $x_1 + L$.

Thus $(w_1, w_2)$ is admissible precisely when it is the prefix pair up to the first positive common marked cut whenever both suffixes remain at or above $x_1 + L$. Every active departure of $(w_1, w_2)$ is below $x_1 + L - M = x_1 + L - R - 1$, yet every departure of a suffix pair in $D(x') \cap D(y')$ is at height $\ge x_1 + L$, so their $\ell_\infty$ distance is $\ge R + 2 > R$. For $(w_1, w_2)$ we write $A_{x,y}^{\mathrm{sh}}(w_1, w_2)$ for its raw annealed weight under $P_{x,y}^{\mathrm{sh}}$, and by finite-range dependence we have for any measurable suffix-pair event $B$
\[
P_{x,y}^{++}\big((w_1, w_2) \text{ is the first common marked word and suffix} \in B\big) = A_{x,y}^{\mathrm{sh}}(w_1, w_2)\,\frac{p_2(x', y')}{p_2(x, y)}\,P_{x',y'}^{++}(B).
\]
In independent environments both endpoint factors equal $p^2$ and cancel to $1$, so when we translate the two walks on their own we get suffix law $P_0^+ \otimes P_0^+$ independent of $(w_1, w_2)$. Since we can sum over the countably many admissible pairs and iterate, we establish the Markov continuation rules at every finite stopping index.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:3_2}]
Under $P_0^+ \otimes P_0^+$ our renewal mass of common marked cuts at height $h$ is $c_0 = 1$, $c_h = 0$ for $1 \le h < M$, and $c_h = \bar{u}_h^2 = \xi^2 u_{h-M}^2 \ge (\xi p)^2$ when $h \ge M$. For $t \in (0, 1)$ we set $f(t) = \sum_{k \ge M} \mathbb{P}(L = k) t^k$. From our renewal identity $\sum_{h \ge 0} c_h t^h = (1 - f(t))^{-1}$ and the lower bound $\sum_{h \ge M} c_h t^h \ge (\xi p)^2 t^M / (1 - t)$, we find $(1 - f(t)) / (1 - t) \le (\xi p)^{-2} t^{-M}$. As we let $t \uparrow 1$ we get $f(1) = 1$ and $\bar{L} = \mathbb{E}[L] \le (\xi p)^{-2}$ (compare~\cite[Proposition 4.3]{Ope26b}), and $L \ge M$ by construction.

For $i \in \{1, 2\}$ we let $N_i$ count the single marked words of walk $i$ completed up to the first common marked cut; since each single word has width $\ge M \ge 1$, we have $N_i \le L$. The event $\{N_i \ge j\}$ depends only on the first $j - 1$ single marked words of walk $i$ and the independent single-cut sequence of the other walk, so it is independent of our spatial radius $R_{s,j}^{(i)}$ of the $j$-th single word of walk $i$. By $\mathbb{E}[R_s] < \infty$ from Proposition~\ref{prop:2_2} and Tonelli's theorem, we obtain
\[
\mathbb{E}\!\left[\sum_{j=1}^{N_i} R_{s,j}^{(i)}\right] = \mathbb{E}[N_i]\,\mathbb{E}[R_s] \le \bar{L}\,\mathbb{E}[R_s] < \infty.
\]
Since $|S|$ is bounded by the sum of these two total radii, it follows that $\mathbb{E}|S| < \infty$. By uniform ellipticity we can choose two short mark-$*$ prefixes from $0$ to level $1$ with distinct $x_2$-displacements: one step $+e_1$ to $e_1$, and two steps $+e_2, +e_1$ to $e_1 + e_2$, neither of which triggers an earlier candidate script. After we append the $M$-step marked $+e_1$ script to level $M + 1$ and fresh continuations above $M + 1$, it gives us a first common marked cut at $M + 1$ with $S \neq 0$ of positive probability, which proves \eqref{eq:3_6}.

For local tightness we consider either the single or the independent common marked-word renewal sequence, with word width $L'$ and any almost surely finite word-size functional $A$, and we let $A_{\mathrm{word}}$ be the size of the word starting at the last renewal boundary $\le h$. If we sum over that boundary height $h - j$ and use renewal independence and the unit upper bound on renewal masses, then we have
\[
\mathbb{P}(A_{\mathrm{word}} > s) \le \sum_{j=0}^{h} \mathbb{P}(L' > j,\, A > s) \le \mathbb{E}[L' \mathbf{1}_{\{A > s\}}] \longrightarrow 0 \qquad (s \to \infty),
\]
since $\mathbb{E}[L'] < \infty$. When we apply this estimate to $A = L'$ and to the maximal spatial displacement inside a word, we get uniform tightness in $h$ of first-hit displacements across any bounded interval $[h, h + j]$ under $P_0^+$, and hence also for both marginals of $P_{x,y}^{++}$ by \eqref{eq:3_4}.

To prove \eqref{eq:3_7}, we fix integers $m \ge 1$ and $B > M$ and inspect the $m$ candidate cut heights $h_r = H + M + r B$ for $r = 0, 1, \dots, m - 1$. Here we call failure at $h_r$ visible if either walk fails the $M$-step marked $+e_1$ script from its first hit of $h_r - M$, or if both complete the script to $h_r$ and one walk then falls below $h_r$ before hitting $h_r + B - M$. Under $P_{x,y}^{\mathrm{sh}}$, when both walks reach $h_r - M$, all earlier visible-failure checks ($0 \le j < r$) depend only on active departure rows below $h_j + B - M \le h_r - M$ (since $h_{r-1} + B - M = h_r - M$). At height $h_r - M$ we impose both $M$-step connector scripts to $h_r$ and both fresh continuations above $h_r$; those continuations inspect only rows at height $\ge h_r$, which are at $\ell_\infty$ distance $\ge M + 1 = R + 2 > R$ from all prior active rows. By finite-range dependence this succeeds with conditional probability $\ge \xi^2 p_2 > 0$ and prevents visible failure at $h_r$.

Under the raw law we find that the probability that all $m$ heights suffer visible failure is $\le (1 - \xi^2 p_2)^m$, or $\le p_2^{-1}(1 - \xi^2 p_2)^m$ under $P_{x,y}^{++}$. Suppose instead that $h_r$ is not a common marked cut yet has no visible failure. Then they both complete our script to $h_r$ and reach $h_r + B - M$ before falling below $h_r$, but one walk eventually falls below $h_r$ later. That walk has no single marked cut in $[h_r, h_r + B - M]$, so its single marked word covering $h_r$ is wider than $B - M$. By \eqref{eq:3_4}, the covering-word bound, and a union bound over $0 \le r < m$, we deduce
\[
P_{x,y}^{++}\big(\sigma(H) > H + M + (m - 1) B\big) \le p_2^{-1}(1 - \xi^2 p_2)^m + C m\,\mathbb{E}[L_s \mathbf{1}_{\{L_s > B - M\}}].
\]
After we take $m$ large and then $B$ large, we obtain uniform tightness of $\sigma(H) - H$. Uniform tightness of $Y_{\sigma(H)}^{(i)} - Y_H^{(i)}$ then follows from fixed-interval local tightness, and by Lemma~\ref{lem:3_1} we get the suffix law since $\sigma(H)$ is a stopping index of the common-word chain.
\end{proof}

\begin{lemma}[Scale and maximal estimates]\label{lem:3_3}
The function $n : (0, \infty) \to (0, \infty)$ is continuous and nondecreasing, tends to $+\infty$ as $r \to \infty$, and is strictly increasing for all sufficiently large $r$. Writing $r_s$ for its inverse on large scales ($n(r_s) = s$),
\begin{equation}\label{eq:3_9}
n(c r) \ge c^2 n(r) \quad (0 < c \le 1), \qquad n(r) \ge \frac{r}{\mathbb{E}|S|}.
\end{equation}
For independent copies $S_j$ of $S$, put $M_H^S := \max_{0 \le i \le H} |\sum_{j=1}^i S_j|$. Uniformly over all integers $H \ge 0$ and reals $z > 0$,
\begin{equation}\label{eq:3_10}
\mathbb{E}\big[(M_H^S)^2 \wedge z^2\big] \le C H m(z), \qquad \mathbb{P}(M_H^S > z) \le \frac{C H}{n(z)}.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:3_3}]
Since $m(r)/r^2 = \mathbb{E}[(S^2/r^2) \wedge 1]$ is continuous, nonincreasing, and strictly decreasing once $r$ exceeds a bounded interval carrying positive probability for $|S|$, the function $n$ is continuous, nondecreasing, and eventually strictly increasing. By monotonicity of $m$ we have $n(cr) = c^2 r^2 / m(cr) \ge c^2 r^2 / m(r) = c^2 n(r)$ for $0 < c \le 1$, and from $S^2 \wedge r^2 \le r |S|$ we get $n(r) \ge r / \mathbb{E}|S| \to \infty$. To prove \eqref{eq:3_10} we replace every $S_j$ by the symmetric mean-zero truncation $\widetilde{S}_j = S_j \mathbf{1}_{\{|S_j| \le z\}}$. By Doob's $L^2$ maximal inequality we have $\mathbb{E}[\max_{i \le H} (\sum_{j=1}^i \widetilde{S}_j)^2] \le 4 H \mathbb{E}[S^2 \mathbf{1}_{\{|S| \le z\}}]$. On $\bigcup_{j=1}^H \{|S_j| > z\}$, whose probability is $\le H \mathbb{P}(|S| > z)$, we have $(M_H^S)^2 \wedge z^2 \le z^2$. Next we add the two estimates and find $\mathbb{E}[(M_H^S)^2 \wedge z^2] \le 4 H m(z)$, and by Markov's inequality we obtain the tail bound in \eqref{eq:3_10}.
\end{proof}

\begin{lemma}[Exact-level comparison via marked connectors]\label{lem:3_4}
There is a constant $C = C(Q) < \infty$ such that for every integer $H \ge 0$ and every $z > 0$,
\begin{equation}\label{eq:3_11}
P_0^+(W_H > z) \le C \mathbb{P}(M_{H+1}^S > z).
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:3_4}]
When $H = 0$ we have $W_0 = 0$ and \eqref{eq:3_11} is trivial, so we may assume $H \ge 1$. For a raw first walk from $0$ we let $A$ be the event that there is some $h \in \{1, \dots, H\}$ where $T_h < T_{-1}$ and $|Y_h - b_h| > z$, and on $A$ we take the smallest such $h$. Given our first-walk prefix up to $T_h$, an independent raw second walk from $0$ reaches height $h$ before $-1$ with $Y_h^{(2)}$ on the opposite side of $b_h$ from $Y_h^{(1)}$, and its probability is $\ge p / 2$, since $P_0(T_h < T_{-1}, Y_h^{(2)} \text{ opposite } Y_h^{(1)}) \ge P_0(D(0), Y_h^{(2)} \text{ opposite } Y_h^{(1)}) \ge p / 2$. On this joint prefix event through height $h$ we have $|\Delta_h| = |Y_h^{(2)} - Y_h^{(1)}| > z$, and all active departure rows of both prefixes lie below $h$.

From layer $h$ we extend both prefixes from their first hits of height $h$ by the $M$-step $+e_1$ connector script to height $h + M$, and we impose both fresh no-drop events above $h + M$. Since the $+e_1$ script leaves the second coordinate fixed, we still have $|\Delta_{h+M}| = |\Delta_h| > z$. All active prefix departures are below $h$, the scripts have no active departures, and both continuations remain at heights $\ge h + M$, at distance $M + 1 = R + 2 > R$. By finite-range dependence they both succeed with conditional probability $\xi^2 p^2$. Thus $D^{(1)}(0) \cap D^{(2)}(0)$ holds, and we see that $h + M$ is a common marked cut at height $\le H + M$. Since every common marked word has width $\ge M$, we have that there are $\le \lfloor (H + M) / M \rfloor \le H + 1$ common marked words up to height $h + M$. Next we divide the raw joint probability by $p^2$ and obtain
\[
\mathbb{P}(M_{H+1}^S > z) \ge \frac{\xi^2 p}{2} P_0(A) \ge \frac{\xi^2 p^2}{2} P_0^+(W_H > z),
\]
which proves \eqref{eq:3_11} with $C = 2 / (\xi^2 p^2)$.
\end{proof}

\begin{lemma}[Median linearization on short blocks]\label{lem:3_5}
There is a constant $C = C(Q) < \infty$ such that for all sufficiently small $t > 0$ and all sufficiently large $r$ (depending on $t$), uniformly in integers $1 \le H \le t n(r)$,
\begin{equation}\label{eq:3_12}
\max_{0 \le j \le H} |b_j - j b_H / H| \le C \sqrt{t}\, r.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:3_5}]
By \eqref{eq:3_9}--\eqref{eq:3_11} we choose $C_0 < \infty$ large and $t_0 > 0$ small so that $C_0 \sqrt{t_0} \le 1$ and, for every $0 < t \le t_0$, every large $r$, and every $1 \le H \le t n(r)$,
\[
P_0^+\big(W_{2H} > C_0 \sqrt{t}\, r\big) < \frac{\xi p}{4}.
\]
First we show that uniformly over integers $i, j \ge 0$ with $i + j \le 2H$,
\[
b_{i+j} = b_i + b_j + O(\sqrt{t}\, r).
\]
When $i \ge M$, our event $C_i$ that height $i$ is a single marked cut has probability $\bar{u}_i = \xi u_{i-M} \ge \xi p$ under $P_0^+$, and conditional on $C_i$ the translated suffix from $i$ has fresh law $P_0^+$. Thus we have $P_0^+(C_i \cap \{|Y_i - b_i| \le C_0 \sqrt{t}\,r\} \cap \{|Y_{i+j} - b_{i+j}| \le C_0 \sqrt{t}\,r\} \cap \{|(Y_{i+j} - Y_i) - b_j| \le C_0 \sqrt{t}\,r\}) \ge \xi p - \frac{3}{4} \xi p > 0$, so by the triangle inequality we get $|b_{i+j} - b_i - b_j| \le 3 C_0 \sqrt{t}\,r$. If $0 \le i < M$ and $j \ge M$, we swap $i$ and $j$ and use $C_j$. If both $i, j < M$, then $i + j < 2M$ varies over a finite set, so $|b_i|, |b_j|, |b_{i+j}| \le C_{2M}$ for a fixed $C_{2M}$, and we get $|b_{i+j} - b_i - b_j| \le 3 C_{2M} \le C_0 \sqrt{t}\,r$ for large $r$.

For $0 \le j < H$ we put $d_j = b_j - j b_H / H$. By approximate additivity on $j + j$, and also on $H + (2j - H)$ when $2j \ge H$, we get $2 d_j = d_{2j \bmod H} + O(\sqrt{t}\,r)$ uniformly in $0 \le j < H$. If we take the maximum over $0 \le j < H$, we bound $\max_{0 \le j < H} |d_j|$ by half itself plus $O(\sqrt{t}\,r)$; since $d_H = 0$, this proves \eqref{eq:3_12}.
\end{proof}

For quenched kernel estimates it is convenient to work with the unreweighted mixture
\[
\widetilde{P}_x(\cdot) := \int P_{x,\omega}(\cdot \mid D(x))\, Q(d\omega).
\]
In Lemma~\ref{lem:3_6} we transfer large-scale fluctuation estimates from $P_0^+$ to $\widetilde{P}_0$ and to the average under $Q$ of the normalized finite-height kernel $K_H / a_H$. In Proposition~\ref{prop:3_7} we then prove short-block survival under finite-range dependence via a zero-leakage vertical collar-copy restart.

\begin{lemma}[Transfer between conditioned laws]\label{lem:3_6}
There is a fixed constant $C = C(Q) < \infty$ such that along any sequences of integers $H \ge 0$ and reals $z \to \infty$,
\begin{equation}\label{eq:3_13}
\limsup \widetilde{P}_0(W_H > z) \le C \limsup P_0^+(W_H > z / C).
\end{equation}
If in addition $H \to \infty$, then \eqref{eq:3_13} also holds with the left-hand side evaluated under the $Q$-average of the normalized first-hit kernel $K_H(0, \cdot) / a_H(0)$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:3_6}]
On our joint space of environment and path, our Radon--Nikodym derivative is $d\widetilde{P}_0 / dP_0^+ = p / q(0) \in L^1(P_0^+)$. Given $\varepsilon > 0$ we can choose a bounded nonnegative function $g(\omega)$, measurable on a finite slab $[-K, K]$ so that every row it uses has height $\le K$, that is within $\varepsilon$ of $p / q(0)$ in $L^1(P_0^+)$. When $\limsup P_0^+(W_H > z / 10) \ge 0.3$, our bound \eqref{eq:3_13} is trivial for $C \ge 10$, hence we may assume that $P_0^+(W_H > z / 10) < 0.3$ for all large indices. Next we fix an integer $s_0 \ge 1$. By local tightness in Lemma~\ref{lem:3_2}, we have $|b_{h+s} - b_h| \le 0.3 z$ uniformly over $0 \le s \le s_0$ and $h + s \le H$ for large indices, since $|Y_h - b_h| \le z/10$, $|Y_{h+s} - b_{h+s}| \le z/10$, and $|Y_{h+s} - Y_h| \le z/10$ all have probability above $0.7$ eventually and hence intersect.

For the cutoff we let $s$ be the first single marked cut of the walk at height $\ge K + M + 1$, which is an almost surely finite stopping index of our single marked-word chain. Every active prefix departure before $s$ is below $s - M$ and every row used by $g$ is at height $\le K < s - M$, yet every row of the suffix from $s$ has height $\ge s$, hence the $\ell_\infty$ gap between these row sets is $\ge M + 1 = R + 2 > R$. By finite-range dependence and marked-word factorization, under the measure with density $g / \mathbb{E}_0^+[g]$ relative to $P_0^+$, the translated suffix from $s$ has exact law $P_0^+$ and is independent of both $g$ and the prefix up to $s$.

For fixed $g$ we choose $s_0$ large enough that $\{s > s_0\}$ has $g$-weighted probability $\le \varepsilon$. Since $z \to \infty$ both $\{\max_{j \le s} |Y_j| > z/10\}$ and $\{\max_{j \le s_0} |b_j| > z/10\}$ have vanishing $g$-weighted probability, and off those events we have $|Y_j - b_j| \le z$ for all $j \le s$. For $s < j \le H$ we put $Y_u' = Y_{s+u} - Y_s$, so that
\[
|Y_j - b_j| \le |Y_s| + |Y_{j-s}' - b_{j-s}| + |b_{j-s} - b_j| \le 0.4 z + |Y_{j-s}' - b_{j-s}|.
\]
Hence $\{W_H > z\}$ forces the fresh suffix from $s$ to satisfy $\{W_H' > z / 10\}$. Next we take limit superiors, return from $g$ to $p/q(0)$ in $L^1(P_0^+)$, and send $\varepsilon \downarrow 0$, so that we prove \eqref{eq:3_13}. In any fixed environment $\omega$ we have $D(0) \subseteq \{T_H < T_{-1}\}$, hence on prefixes up to the first visit through height $H$ the total variation distance between $P_{0,\omega}(\cdot \mid D(0))$ and $K_H(0, \cdot) / a_H(0)$ is $\le 1 - q(0) / a_H(0)$. When we average under $Q$ we get $\mathbb{E}_Q[1 - q(0)/a_H(0)] \to 0$ as $H \to \infty$ by dominated convergence, since $a_H(0) \downarrow q(0) > 0$ almost surely under $Q$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:3_7}]
For any $v_0 > 0$ we put $w_0 = v_0 / 8$ and $\theta = b_H / H$. We choose $t_{v_0} > 0$ small enough that Lemma~\ref{lem:3_5} yields, for all large $r$ and all $1 \le H \le t n(r)$ with $0 < t \le t_{v_0}$,
\[
\max_{0 \le j \le H} |b_j - j \theta| \le \frac{w_0 r}{2}, \qquad (R + 2) |\theta| \le w_0 r.
\]
The second inequality comes from the first at $j = 1$, which gives $|\theta| \le |b_1| + w_0 r / 2$: we shrink $t_{v_0}$ until $C \sqrt{t_{v_0}} (R + 2) \le w_0 / 2$ and take $r$ large so that $(R + 2)|b_1| \le w_0 r / 2$. From \eqref{eq:3_9}--\eqref{eq:3_11} and \eqref{eq:3_13}, by contradiction along a worst-case sequence $1 \le H(r) \le t n(r)$, we find $\mathbb{E}_Q[P_{0,\omega}(W_H > w_0 r / 2 \mid D(0))] \le C_{v_0} t$ uniformly in $1 \le H \le t n(r)$ for large $r$.

First we prove a one-failure bound. We choose $\delta_0 \in (0, 1/4)$ with $Q(q(0) < 4 \delta_0) \le t$, and we call a starting site $x$ favorable if $q(x) \ge 4 \delta_0$ and $P_{x,\omega}(W_H \le w_0 r / 2 \mid D(x)) \ge 1/2$. By stationarity and Markov's inequality, favorable sites carry $\ge 1/2$ of our measure $\pi$ off an event of $Q$-probability $\le C_{v_0} t$. From any favorable site, raw paths on $D(x)$ staying in $\{W_H \le w_0 r / 2\}$ have mass $\ge 2 \delta_0$, and their first-hit prefixes remain within $w_0 r$ of $j \theta$ for all $0 \le u \le H$. Here we put
\[
M_u^\pi := \pi K_u\!\left\{\max_{0 \le j \le u} |Y_j - j \theta| \le w_0 r\right\},
\]
so that we have $Q(\exists\, u \in \{0, \dots, H\} : M_u^\pi < \delta_0) \le C_{v_0} t$ uniformly in $\pi$, with no independence across starting sites needed.

Next we perform a collar-copy restart after a first failure. By translation invariance we place the starting layer at height $0$. Sequentially we inspect $M_u^\pi$ for $u = 0, 1, \dots, H$, and we let $s \le H$ be the first height where $M_s^\pi < \delta_0$; whenever $s$ is finite, we have $s \ge 1$ since $M_0^\pi = 1$. Since $K_u^\omega$ is determined by rows $\{0, \dots, u - 1\}$, both $\{s \le H\}$ and the passing submeasure $\mu_{s-1}$ at layer $s - 1$, whose mass is $M_{s-1}^\pi \ge \delta_0$, are $\mathcal{F}_s$-measurable.

If $s + R + 1 \ge H$ we extend all paths in $\mu_{s-1}$ by $H - (s - 1) \le R + 2$ straight $+e_1$ steps to layer $H$. By uniform ellipticity we retain quenched mass $\ge \kappa^{R+2} \delta_0$; since the horizontal coordinates are constant along those steps, the slope error increases by $\le (R + 2)|\theta| \le w_0 r$ and is still within $2 w_0 r$ of $j \theta$.

Suppose instead that $s' = s + R + 1 < H$. We let $\pi_{s-1}$ be the normalized endpoint marginal of $\mu_{s-1}$ on layer $s - 1$, where we keep the disintegration of $\mu_{s-1}$ over its path histories and do not expose $q$ or the favorable-site event. Next we copy $\pi_{s-1}$ straight up to layer $s'$ and set $\widetilde{\pi}_{s'}((s', z)) = \pi_{s-1}((s - 1, z))$. Then $\widetilde{\pi}_{s'}$ is $\mathcal{F}_s$-measurable and uses no information from the collar $[s, s + R]$. Every row at height $\ge s' = s + R + 1$ lies at $\ell_\infty$ distance $\ge R + 2 > R$ from all rows at height $\le s - 1$, so given $\mathcal{F}_s$ the translated upper field $\theta_{s' e_1}\omega|_{\ge 0}$ has exact law $Q^\uparrow$ and is independent of $\widetilde{\pi}_{s'}$. Since we can apply our one-failure bound from $\widetilde{\pi}_{s'}$ with the same slope $\theta = b_H / H$ and horizon $H$, which covers the remaining height $H - s'$, we see that conditional on $\{s < H - R - 1\}$ a second failure before height $H$ has probability $\le C_{v_0} t$. Then we multiply by $Q(s \le H) \le C_{v_0} t$ and bound our two-failure probability by $C_{v_0}^2 t^2$.

Off the two-failure event, whenever a restart takes place at $s' < H$, every site $(s - 1, z)$ reaches $(s', z)$ by $R + 2$ straight $+e_1$ steps of quenched probability $\ge \kappa^{R+2}$, which adds no horizontal motion and changes our slope error by $\le (R + 2)|\theta| \le w_0 r$. As we concatenate the prefix histories of $\mu_{s-1}$ (disintegrated by endpoint), those $R + 2$ vertical steps (which factor out $\kappa^{R+2}$), and the restarted prefixes from $\widetilde{\pi}_{s'}$, we obtain a submeasure of $\pi K_H$, since local no-drop conditions shrink the original-floor kernel. Its mass is $\ge \delta_0 \kappa^{R+2} \delta_0 = \kappa^{R+2} \delta_0^2$, and its prefixes remain within $3 w_0 r$ of $j \theta$ and therefore within $3 w_0 r + w_0 r / 2 < v_0 r$ of $b_j$. Then we set $\delta = \min\{\delta_0, \kappa^{R+2} \delta_0^2\}$ and adjust $C_{v_0}$ so that we conclude \eqref{eq:3_14}.
\end{proof}

\begin{lemma}[Spread at the truncated-variance scale]\label{lem:3_8}
Under the independent conditioned pair law $P_0^+ \otimes P_0^+$, there is a constant $c > 0$ such that for all sufficiently large $r$,
\begin{equation}\label{eq:3_15}
\Pr\big(|\Delta_{\lfloor n(r) \rfloor}| > c r\big) \ge c.
\end{equation}
If $0 < l < 1$ and $\varepsilon > 0$ are fixed and $r \to \infty$ along a sequence satisfying $n(r) \mathbb{P}(|S| > l r) \ge \varepsilon$, then for every sufficiently small fixed $t > 0$ (depending on $l, \varepsilon$),
\begin{equation}\label{eq:3_16}
\liminf_{r \to \infty} \Pr\big(|\Delta_{\lfloor t n(r) \rfloor}| > l r / 4\big) \ge c_{l, \varepsilon} t.
\end{equation}
Hence, relative to any deterministic endpoint center, a single $P_0^+$-walk has at least one-fourth the corresponding separation probability of deviating by half the threshold in at least one deterministic sign.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:3_8}]
Given any fixed $s > 0$ we set $H = \lfloor s n(r) \rfloor$ and $k = \lfloor H / \bar{L} \rfloor$. By Lemma~\ref{lem:3_2} the gap between $H$ and our last common marked cut is tight, and by the renewal strong law our count $N(H)$ of completed common words by height $H$ satisfies $|N(H) - k| = o_{\Pr}(n(r))$. On $\{|N(H) - k| \le a n(r)\}$ we bound the difference between our two sums using maximal sums over fixed forward and backward windows of length $\lceil a n(r) \rceil$ around $k$. By \eqref{eq:3_9} and \eqref{eq:3_10}, for any fixed $\rho > 0$ the chance of exceeding $\rho r$ is $\le O_\rho(a) + o(1)$; as we send $a \downarrow 0$ we conclude that $\Delta_H - \sum_{i=1}^k S_i = o_{\Pr}(r)$.

For \eqref{eq:3_15} we set $s = 1$ and $V = \sum_{i=1}^k (S_i^2 \wedge r^2)$. Then $\mathbb{E}[V] = k m(r) \asymp r^2$ and $\mathbb{E}[V^2] \le k r^2 m(r) + k^2 m(r)^2 = O(r^4)$, hence by Paley--Zygmund we have $V \ge c_1 r^2$ with positive probability that is uniform in $r$. Conditional on the magnitudes $(|S_i|)_{i=1}^k$, the nonzero signs are independent Rademacher variables, so $\sum_{i=1}^k S_i$ has conditional variance $Q_k = \sum_{i=1}^k S_i^2 \ge V$ and conditional fourth moment $\le 3 Q_k^2$. When we apply Paley--Zygmund a second time we find that $|\sum_{i=1}^k S_i| \ge c_2 \sqrt{Q_k} \ge c_2 \sqrt{c_1}\, r$ holds with uniformly positive conditional probability, and the $o_{\Pr}(r)$ approximation then gives \eqref{eq:3_15}.

To prove \eqref{eq:3_16} we set $s = t$ and $p_r = \mathbb{P}(|S| > l r)$, so that by hypothesis and our definition of $m(r)$ we have $\varepsilon \le n(r) p_r \le l^{-2}$. Among our $k \sim t n(r) / \bar{L}$ summands, we see that the chance that one and only one has magnitude $> l r$ is $\ge c_{l,\varepsilon} t$ for small fixed $t > 0$ and large $r$. Conditional on the index of that unique large summand, the other $k - 1$ summands are independent symmetric variables conditioned on $|S_i| \le l r$, so their sum has variance $\le k \mathbb{E}[S^2 \mathbf{1}_{\{|S| \le l r\}}] / (1 - p_r) \le C t r^2$. For small fixed $t$, by Chebyshev's inequality we find that their sum lies in $[-l r / 2, l r / 2]$ with probability $\ge 1/2$, so the total sum is $> l r / 2$ in magnitude with probability $\ge \frac{1}{2} c_{l,\varepsilon} t$. As we send $r \to \infty$ at fixed $t$ and use $\Delta_H - \sum_{i=1}^k S_i = o_{\Pr}(r)$, we obtain \eqref{eq:3_16}. Finally if two independent copies differ by more than $a$, at least one is farther than $a / 2$ from any deterministic center, and one sign carries $\ge 1/2$ of that probability for a single walk.
\end{proof}

\subsection*{Auxiliary lemmas and proofs for Section~\ref{sec:gaussian}}

\begin{lemma}[Independent first-hit fluctuations]\label{lem:4_2}
Along any Gaussian sequence, under $P_0^+ \otimes P_0^+$ the interpolated process $\Delta_h / r$ converges functionally to Brownian motion of variance parameter $1 / \bar{L}$, and under $P_0^+$ the centered process $(Y_h - b_h) / r$ converges functionally to Brownian motion of variance parameter $\sigma_*^2$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:4_2}]
Along our renewal chain we put $C_m = \sum_{i=1}^m L_i$, $A_m = \sum_{i=1}^m S_i$, $N(h) = \max\{m : C_m \le h\}$, and $\widehat{\Delta}_h = A_{N(h)}$. By \eqref{eq:4_1}, for any fixed $\eta \in (0, 1)$ we have $0 \le m(r) - \mathbb{E}[S^2 \mathbf{1}_{\{|S| \le \eta r\}}] \le r^2 \mathbb{P}(|S| > \eta r)$, which is $o(m(r))$. Here we diagonalize and choose $\eta_r \downarrow 0$ such that $n(r) \mathbb{P}(|S| > \eta_r r) \to 0$ and $\mathbb{E}[(S_i^{(r)})^2] / m(r) \to 1$, where $S_i^{(r)} = S_i \mathbf{1}_{\{|S_i| \le \eta_r r\}}$. If we truncate summands on any fixed interval $[0, T n(r)]$, then the path changes with vanishing probability, and our scaled variables $S_i^{(r)} / r$ are i.i.d.\ mean-zero with variance $(1 + o(1)) / n(r)$ and fourth moment $\le \eta_r^2$ times their variance.

By characteristic functions we obtain Brownian finite-dimensional limits, and by the fourth-moment maximal inequality we bound the expected fourth-power oscillation over $\lfloor \delta n(r) \rfloor$ summands by $O(\delta^2 + \delta \eta_r^2)$, hence $A_m / r$ is tight. Since $C_m / m \to \bar{L}$ almost surely, we have $\sup_{0 \le h \le T n(r)} \allowbreak |N(h)/n(r) - h/(\bar{L} n(r))| \to 0$ in probability, so random time change carries $\widehat{\Delta}_h / r$ in law to Brownian motion of variance parameter $1 / \bar{L}$.

To move from common marked cuts to any fixed level $h$, we use Lemma~\ref{lem:3_2} and obtain $\Delta_h - \widehat{\Delta}_h = o_{\Pr}(r)$ at every fixed $h$, which gives us our finite-dimensional limits. For tightness we fix $\delta > 0$ and partition $[0, T n(r)]$ into consecutive blocks of length $\lfloor \delta n(r) \rfloor$. Under the raw independent pair law we take the first level $h$, if any, in some block with start $a$ where both walks remain at or above $0$ and $|\Delta_h - \Delta_a| > \rho r$. Then we append both $M$-step marked $+e_1$ connector scripts from $h$ to $h + M$ (so $\Delta_{h+M} = \Delta_h$) and impose both fresh no-drop events at height $h + M$. By finite-range dependence this multiplies our raw prefix weight by $\xi^2 p^2$ and forces $D^{(1)}(0) \cap D^{(2)}(0)$ so that $h + M$ is a common marked cut. Next we divide by $p^2$ and obtain
\begin{multline*}
\mathbb{P}(\text{an offense}) \le (\xi p)^{-2} \mathbb{P}\big(\exists\,\text{block start } a \text{ and } h \text{ in that block}:
\\ h + M \text{ is a common marked cut and } |\Delta_{h+M} - \Delta_a| > \rho r\big).
\end{multline*}
Even if $h + M$ lands in the next block, $M$ is fixed and $\delta n(r) \to \infty$, so $h + M$ is within $\lfloor \delta n(r) \rfloor + M$ of the block start $a$, and
\[
|\Delta_{h+M} - \Delta_a| \le |\widehat{\Delta}_{h+M} - \widehat{\Delta}_a| + |\Delta_a - \widehat{\Delta}_a|.
\]
The maximum of $|\Delta_a - \widehat{\Delta}_a|$ over the finitely many deterministic block starts $a$ is $o_{\Pr}(r)$, yet the modulus of continuity of $\widehat{\Delta} / r$ vanishes as $\delta \downarrow 0$ since its limit is continuous, so it can be controlled uniformly. Hence $\Delta_h / r$ is tight, and it converges in law in $C([0, T], \mathbb{R})$ to Brownian motion of variance parameter $1 / \bar{L}$.

To recover our single-path limit we work on $[0, T + 1]$ so that grid endpoints can be ignored, and we let $\mu_r$ be the law of our interpolated process $Y_h / r$ in $C([0, T + 1], \mathbb{R})$. Since the i.i.d.\ difference law is tight, we can choose compact sets $K_j$ that capture it up to error $\varepsilon_j^2$, where $\varepsilon_j \downarrow 0$ and $\sum_j \varepsilon_j < 1$. By Markov's inequality on $\int \mu_r(f + K_j)\,\mu_r(df) \ge 1 - \varepsilon_j^2$, there exist deterministic center paths $f_r$ in the support of $\mu_r$, piecewise linear on the grid $h / n(r)$, such that the shifted laws $\mu_r(f_r + \cdot)$ are tight.

Along any convergent subsequence with continuous limit $G$, the i.i.d.\ difference $G - G'$ is Brownian motion of variance parameter $1 / \bar{L}$. To identify $G$ we apply Cram\'er's normal decomposition to any finite linear combination $Z$ of coordinates of $G$. If $Z, Z'$ are i.i.d.\ and $Z - Z'$ is normal, when we intersect the tails of $Z$ with $\{|Z'| \le C_0\}$ we see that $f(z) = \mathbb{E}[e^{zZ}]$ is entire of order $\le 2$ and zero-free since $f(z) f(-z) = \mathbb{E}[e^{z(Z-Z')}]$. Since its logarithm $g$ satisfies $\operatorname{Re} g(z) \le C(1 + |z|^2)$, we deduce that $g$ is quadratic and $Z$ is normal. Hence $G$ is a continuous Gaussian process with covariance $\sigma_*^2 \min(s, t)$ and continuous mean $m_G(t) = \mathbb{E}[G(t)]$. Since every normal marginal has unique median $m_G(t)$, by weak convergence we get $b_h / r - f_r(h/n(r)) \to m_G$ uniformly on $[0, T]$. When we subtract our interpolated medians, $m_G$ cancels and we obtain Brownian motion of variance parameter $\sigma_*^2$ along every subsequence.
\end{proof}

\begin{lemma}[Linearization of medians on Gaussian scales]\label{lem:4_3}
Uniformly over integers $k, j \ge 0$ with $k + j \le T n(r)$ for each fixed $T < \infty$,
\begin{equation}\label{eq:4_2}
b_{k+j} - b_k - b_j = o(r).
\end{equation}
Setting $N_r := \lfloor n(r) \rfloor$ and $\theta_r := b_{N_r} / N_r$,
\begin{equation}\label{eq:4_3}
\max_{0 \le h \le T n(r)} |b_h - h \theta_r| = o(r), \qquad \theta_r = o(r).
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:4_3}]
For the limit we take sequences $k, j$ with $k / n(r) \to s$ and $j / n(r) \to t$. We fix any bounded nonnegative integer offset $m_0$ and any sequence $h \le T n(r)$. By local tightness (Lemma~\ref{lem:3_2}) we have $(Y_{h+m_0} - Y_h) / r \to 0$ in probability, and by Lemma~\ref{lem:4_2} we have $((Y_{h+m_0} - b_{h+m_0}) - (Y_h - b_h)) / r \to 0$ in probability, so when we subtract them we get $(b_{h+m_0} - b_h) / r \to 0$. Thus if $k$ stays bounded along a subsequence, $|b_k| = O(1)$ and $(b_{k+j} - b_j) / r \to 0$, which proves \eqref{eq:4_2}.

Now we assume instead that $k \to \infty$ (hence $k \ge M$ eventually), and we let $C_k$ be the event that $k$ is a single marked cut under $P_0^+$, so $P_0^+(C_k) = \bar{u}_k = \xi u_{k-M} \ge \xi p$. Given $C_k$ the prefix through $k - M$ has the raw law conditioned on $\{T_{k-M} < T_{-1}\}$ (which differs in total variation from our $P_0^+$ prefix by $\le 1 - p / u_{k-M} \to 0$), the script of $M$ steps in direction $+e_1$ from $k - M$ to $k$ does not move $Y$, and the translated suffix from $k$ is an independent $P_0^+$ walk. Since $(b_k - b_{k-M}) / r \to 0$, by Lemma~\ref{lem:4_2} we have $(Y_{k+j} - b_k - b_j) / r \Rightarrow N(0, \sigma_*^2 (s + t))$ under $P_0^+(\cdot \mid C_k)$, but under $P_0^+$ the same normal limit holds with centering $b_{k+j}$. For $d_r = (b_k + b_j - b_{k+j}) / r$, we see that the unconditioned law centered at $b_{k+j}$ dominates $\xi p$ times the $C_k$-conditional law with that same centering. By tightness $d_r$ is bounded, and any subsequential limit $d$ satisfies $N(0, v) \ge \xi p\, N(d, v)$ with $v = \sigma_*^2 (s + t)$, hence $d = 0$ whether $v > 0$ or $v = 0$. Compactness of $[0, T]^2$ makes \eqref{eq:4_2} uniform.

Now we put $d_j = b_j - j \theta_r$ for $0 \le j < N_r$. From \eqref{eq:4_2} applied to $j + j$ and (when $2j \ge N_r$) to $N_r + (2j - N_r)$, we get $2 d_j = d_{2j \bmod N_r} + o(r)$ uniformly, hence $\max_{0 \le j < N_r} |d_j| = o(r)$. For $h = q N_r + j$ with bounded $q \le T$, we apply \eqref{eq:4_2} no more than $q$ times and obtain the first claim in \eqref{eq:4_3}. At $h = 1$ we get $|b_1 - \theta_r| = o(r)$, hence $\theta_r = o(r)$.
\end{proof}

\begin{lemma}[Shared marginal limits]\label{lem:4_4}
Under $P_{x,y}^{++}$, each marginal process
\begin{equation}\label{eq:4_4}
B_i^r(h / n(r)) := \frac{Y_h^{(i)} - h \theta_r}{r} \qquad (i = 1, 2)
\end{equation}
converges functionally to Brownian motion of variance parameter $\sigma_*^2$, uniformly over all same-layer starts $x = x(r), y = y(r)$ ($x_1 = y_1$), regardless of their separation. Hence the pair $(B_1^r, B_2^r)$ is jointly tight.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:4_4}]
Relative to the single conditioned law $P_x^+$, the first marginal of $P_{x,y}^{++}$ has density $p\, q(y) / p_2(x, y)$. For an integer $J \ge 1$ we replace $q(y)$ by $a_J(y)$ and renormalize. Since $a_J(y) \ge q(y)$ and $\mathbb{E}_Q[q(x)(a_J(y) - q(y))] / p_2(x, y) \le (u_J - p) / p_2$, we find that the total variation distance between this $a_J$-weighted law and the first marginal of $P_{x,y}^{++}$ is $\le C (u_J - p)$ for all $x, y$, yet the normalized densities are bounded above by a fixed constant $C_0$ relative to $P_x^+$.

Since $a_J(y)$ depends only on rows below $x_1 + J$, we stop our single marked-word chain of the first walk at its first single marked cut $s \ge J + M$. Every active prefix departure before $s$ is below $x_1 + s - M$, every row used by $a_J(y)$ is below $x_1 + J \le x_1 + s - M$, and every row of the suffix from $x_1 + s$ has height $\ge x_1 + s$, hence their $\ell_\infty$ distance is $\ge M + 1 = R + 2 > R$. By finite-range dependence and marked-word factorization, under our $a_J$-weighted law the translated suffix from $s$ is a fresh $P_0^+$ walk independent of both $a_J(y)$ and the prefix up to $s$. For fixed $J$ both $s$ and the prefix displacement are tight under $P_x^+$, and hence also under the $C_0$-bounded $a_J$-weighted law. By \eqref{eq:4_3} we have $s / n(r) \to 0$, $Y_s^{(1)} / r \to 0$, and $s \theta_r / r \to 0$ in probability, so Lemmas~\ref{lem:4_2} and~\ref{lem:4_3} give the Brownian limit under our $a_J$-weighted law. Next we send $r \to \infty$ and then $J \to \infty$, where $u_J - p \to 0$, and we obtain the first marginal limit; by symmetry the same holds for the second marginal, and marginal tightness gives us joint tightness.

Next we prove an elementary quenched Harnack bound controlling $R$-proximity between the departure sets of two stopped walks. Here we fix $\omega$ in the full-measure elliptic set where $q(z) > 0$ for all $z \in \mathbb{Z}^d$ (Lemma~\ref{lem:2_4}). For a fixed base height $F$ and an integer $k \ge 1$, we recall $S_h = \inf\{n \ge 0 : (X_n)_1 = h\}$ and we set $D_F = \{S_{F-1} = \infty\}$ and $q_F(z) = P_{z,\omega}(D_F) > 0$ for $z_1 \ge F$. For both walks we stop at $S_{F+k}$, write $\operatorname{Dep}_1, \operatorname{Dep}_2 \subseteq \{z \in \mathbb{Z}^d : F \le z_1 \le F + k - 1\}$ for their departure sets, and take disjoint subsets $I_1, I_2$ of layer $\{z_1 = F + k\}$, with $E_i = \{X_{S_{F+k}}^{(i)} \notin I_i\}$.

On the departure strip $\mathcal{S}_{F,k} = \{z \in \mathbb{Z}^d : F \le z_1 \le F + k - 1\}$ we set $v_i(z) = P_{z,\omega}(X_{S_{F+k}} \in I_i \mid D_F)$, so $v_1(z) + v_2(z) \le 1$. Here we take any $w_1, w_2 \in \mathcal{S}_{F,k}$ with $\|w_1 - w_2\|_\infty \le R$. A shortest nearest-neighbor path $\gamma$ from $w_1$ to $w_2$, which moves along the layer first and then along $e_1$, has length $\|w_1 - w_2\|_1 \le d R$ and remains inside $\mathcal{S}_{F,k}$. Both $\gamma$ and its reverse avoid $F - 1$ and $F + k$ and have quenched probability $\ge \kappa^{dR}$, so $q_F(w_2) \ge \kappa^{dR} q_F(w_1)$ and $P_{w_1,\omega}(X_{S_{F+k}} \in I_2,\, D_F) \ge \kappa^{dR} P_{w_2,\omega}(X_{S_{F+k}} \in I_2,\, D_F)$. Next we divide both sides and obtain
\begin{equation}\label{eq:4_5}
v_2(w_1) \ge \kappa^{dR}\,\frac{q_F(w_2)}{q_F(w_1)}\,v_2(w_2) \ge \kappa^{2dR} v_2(w_2).
\end{equation}
On $\mathcal{S}_{F,k}$ we put $A_1 = \{w \in \mathcal{S}_{F,k} : v_1(w) \le 1 - \frac{1}{2}\kappa^{2dR}\}$ and $A_2 = \{w \in \mathcal{S}_{F,k} : v_2(w) \le \frac{1}{2}\}$. By \eqref{eq:4_5} and $v_1(w_1) + v_2(w_1) \le 1$, any pair $(w_1, w_2) \in \mathcal{S}_{F,k}^2$ with $\|w_1 - w_2\|_\infty \le R$ satisfies either $w_1 \in A_1$ or $w_2 \in A_2$. Here we apply the quenched strong Markov property under $P_{\cdot,\omega}(\cdot \mid D_F)$ at the first visit to $A_1$ before $S_{F+k}$ (where $P_{w,\omega}(E_1 \mid D_F) \ge \frac{1}{2}\kappa^{2dR}$) and at the first visit to $A_2$ before $S_{F+k}$ (where $P_{w,\omega}(E_2 \mid D_F) \ge \frac{1}{2}$), and we take a union bound to arrive at the quenched $R$-proximity inequality
\begin{equation}\label{eq:4_6}
\big(P_{x,\omega}(\cdot \mid D_F) \otimes P_{y,\omega}(\cdot \mid D_F)\big)\big\{\operatorname{dist}_\infty(\operatorname{Dep}_1, \operatorname{Dep}_2) \le R\big\} \le 2 \kappa^{-2dR} P_{x,\omega}(E_1 \mid D_F) + 2 P_{y,\omega}(E_2 \mid D_F).
\end{equation}
\end{proof}

\begin{lemma}[Off-diagonal comparison]\label{lem:4_5}
Fix $a, t > 0$. Uniformly over same-layer starts $x, y$ with $|y_2 - x_2| \ge a r$, the total variation distance between the pair path-prefix laws through relative height $k = \lfloor t n(r) \rfloor$ under $P_{x,y}^{++}$ and under $P_x^+ \otimes P_y^+$ satisfies
\begin{equation}\label{eq:4_7}
\limsup_{r \to \infty} \operatorname{dist}_{\mathrm{TV}} \le C \exp(-c a^2 / t),
\end{equation}
where $C, c > 0$ depend only on $Q$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:4_5}]
At height $x_1 + k$ we set $I_1 = \{z : z_1 = x_1 + k,\, |z_2 - x_2 - k \theta_r| < a r / 3\}$ and $I_2 = \{z : z_1 = x_1 + k,\, |z_2 - y_2 - k \theta_r| < a r / 3\}$. Since $|y_2 - x_2| \ge a r$, the sets $I_1$ and $I_2$ are disjoint. By Lemma~\ref{lem:4_4} and the Gaussian tail estimate we have $\limsup P_{x,y}^{++}(E_1 \cup E_2) \le C e^{-c a^2 / t}$ uniformly in the starts. Next we average \eqref{eq:4_6} against $(q(x) q(y) / p_2(x, y)) Q(d\omega)$ and absorb $2\kappa^{-2dR}$ into $C$, so we have the same $C e^{-c a^2 / t}$ bound for $P_{x,y}^{++}(\operatorname{dist}_\infty(\operatorname{Dep}_1, \operatorname{Dep}_2) \le R)$.

Off the $R$-proximity event we take any pair of finite prefixes from $x, y$ reaching relative height $k$ that do not fall below $x_1$ such that $\operatorname{dist}_\infty(\operatorname{Dep}_1, \operatorname{Dep}_2) > R$. By finite-range dependence their raw annealed weights are identical in a shared environment and in independent environments. When we pass from $\{T_k < T_{-1}\}$ for both walks to $D(x) \cap D(y)$, we remove raw mass $\le 2(u_k - p) \to 0$ under either law. Since $\|x - y\|_\infty \ge |y_2 - x_2| \ge a r \to \infty$, from \eqref{eq:3_3} we get $p_2(x, y) \to p^2$ uniformly over the allowed starts. Thus $P_{x,y}^{++}$ and $P_x^+ \otimes P_y^+$ agree on $\{\operatorname{dist}_\infty(\operatorname{Dep}_1, \operatorname{Dep}_2) > R\}$ up to $o(1)$ in total variation. Since both are probability measures we find that the $R$-proximity mass under $P_x^+ \otimes P_y^+$ satisfies the same upper bound up to $o(1)$, so \eqref{eq:4_7} holds.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:4_6}]
Throughout we fix $1 < \alpha < \gamma < 2$. To bound occupation near the diagonal we use a flattened power potential at common marked cuts, and then we transfer the estimate to all deterministic layers via marked connector scripts.

First we establish drift at nearly Gaussian radii. Given a small $t_0 > 0$, there exist $l \in (0, 1)$, $\varepsilon > 0$, and $u_0 < \infty$ such that any radius $u \ge u_0$ satisfying $n(u) \mathbb{P}(|S| > l u) \le \varepsilon$, which we call good, satisfies, uniformly over same-layer shared starts with $|Z_0| = u$,
\begin{equation}\label{eq:4_9}
\mathbb{E}^{++}\!\left[\left(\frac{|Z_{\sigma(k(u))}|}{u}\right)^\alpha \wedge 2^\alpha\right] \ge 1 + c_* t_0, \qquad P^{++}\!\left(\min_{0 \le h \le k(u)} |Z_h| \le \frac{u}{2}\right) \le C_* e^{-c_* / t_0},
\end{equation}
where $k(u) = \lfloor t_0 n(u) \rfloor \ge 1$, and $c_*, C_* > 0$ are independent of small $t_0$. Here $l, \varepsilon, u_0$, and hence the notion of good and the cutoff $b_\circ$ below, may depend on the fixed small $t_0 > 0$; this respects the limit order $\rho \downarrow 0$, then $t_0 \downarrow 0$, then $A \to \infty$, since $b_\circ / r \to 0$ at every fixed $t_0$.

To verify \eqref{eq:4_9} we take any Gaussian sequence $u \to \infty$. Under $P_x^+ \otimes P_y^+$ we have $Z_{k(u)} / u \Rightarrow \pm 1 + G$ with $G \sim N(0, 2 \sigma_*^2 t_0)$, hence strict convexity of $|z|^\alpha$ near $1$ yields $\mathbb{E}[|1 + G|^\alpha \wedge 2^\alpha] \ge 1 + c t_0$ for small $t_0$. By Lemma~\ref{lem:4_5} this bounded expectation changes by $\le C e^{-c' / t_0}$ in the limit. After we replace $k(u)$ by $\sigma(k(u))$ we add only $o(1)$ by uniform tightness \eqref{eq:3_7} and uniform continuity of the bounded test function. For the second bound in \eqref{eq:4_9}, if $|Z_h|$ shrinks from $u$ to $u/2$, then one centered marginal $Y_h^{(i)} - h \theta_u$ moves by $\ge u / 4$, which we bound via Lemma~\ref{lem:4_4} and the Brownian maximal inequality $\mathbb{P}(\sup_{s \le t_0} |B(s)| \ge 1/4) \le 2 \exp(-1 / (32 \sigma_*^2 t_0))$. By a compactness contradiction, since sending $l, \varepsilon \downarrow 0$ and $u_0 \to \infty$ produces a Gaussian sequence, we obtain \eqref{eq:4_9}. Next we shrink $\varepsilon$ so that $4 / (1 + 4 \varepsilon) \ge 2^\gamma$, and enlarge $u_0$ so that $k(u) \ge 1$ for all $u \ge u_0$.

Next we set a cutoff above exceptional radii. Given $A > 1$, along the Gaussian sequence $r$ all non-good radii in $[u_0, A r]$ are $o(r)$ by \eqref{eq:4_1}, monotonicity of $n$, and $n(Ar) \le A^2 n(r)$. Along a subsequence we see that either the non-good radii in $[u_0, A r]$ are bounded and we choose a fixed $b_\circ \ge u_0$ above them, or else we choose a non-good radius $D_* \to \infty$ within a factor $2$ of their supremum and set $b_\circ = 4 D_*$. In either case $b_\circ = o(r)$ and every $u \in [b_\circ, A r]$ is good. Any good $u$ satisfies $m(2u) \le m(u) + 4 u^2 \mathbb{P}(|S| > u) \le (1 + 4\varepsilon) m(u)$, so $n(2u) \ge 2^\gamma n(u)$. Next we iterate doublings and obtain
\begin{equation}\label{eq:4_10}
\frac{n(u)}{n(r)} \le C_A \left(\frac{u}{r}\right)^\gamma \qquad (b_\circ \le u \le A r),
\end{equation}
where $C_A$ is independent of small $t_0$.

Next we verify escape from the cutoff region via marked connectors. Uniformly over same-layer starts with $|Z_0| \le b_\circ$, under $P_{x,y}^{++}$ there is a uniformly positive probability of reaching a common marked cut at height $h \le K$ with $|Z_h| \ge 2 b_\circ$, where $K \le C n(b_\circ)$ and constants may depend on fixed $b_\circ$ when $b_\circ$ is bounded. When $b_\circ$ is bounded, elliptic paths to relative height $1$ separate our two walks past $2 b_\circ$ with fixed raw weight $c(b_\circ) > 0$. Here we append both $M$-step marked $+e_1$ scripts to height $1 + M$, which leaves the gap unchanged, and we impose both no-drop events at $1 + M$; hence we succeed with probability $\ge c(b_\circ) \xi^2 p_2 > 0$ by finite-range dependence.

Suppose instead that $b_\circ = 4 D_*$ with $D_* \to \infty$. Since $D_*$ is non-good, $n(D_*) \mathbb{P}(|S| > l D_*) > \varepsilon$. By Lemma~\ref{lem:3_8} at $H = \lfloor t_1 n(D_*) \rfloor$ for a fixed small $t_1 > 0$, there is a deterministic sign for which a single-path deviation from $b_H$ of size $\ge c_0 D_*$ has probability $\ge c_1 t_1$ under $P_0^+$, with $c_0, c_1$ independent of small $t_1$. Thus the raw quenched mass of that deviation at finite height is $> p c_1 t_1 / 2$ with $Q$-probability $\ge p c_1 t_1 / 2$. For the jump we assign that outward displacement to the walk with larger $x_2$ if the sign is positive, and to the other walk if negative. For the remaining walk, by Proposition~\ref{prop:3_7} we obtain raw mass $\ge \delta > 0$ within $c_0 D_* / 3$ of $b_H$ off an event of $Q$-probability $\le C_{c_0} t_1^2$.

Next we choose $t_1$ small enough that $C_{c_0} t_1^2 \le p c_1 t_1 / 4$. Both quenched masses then occur together on an event of uniformly positive $Q$-probability, which gives uniformly positive annealed probability for the finite-height pair prefix through $H$ on which the gap increases by $\ge c_0 D_* / 2$. Then we drop the auxiliary environment restriction and we append both $M$-step marked $+e_1$ scripts from $H$ to $H + M$, which leaves the gap fixed, and impose both fresh no-drop events at $H + M$. Since all active prefix departures lie below $H$, finite-range dependence multiplies this annealed prefix probability by a factor $\ge \xi^2 p_2 > 0$ and produces a common marked cut at $H + M$. Then we iterate a fixed finite number of such blocks and apply Lemma~\ref{lem:3_1} at every common marked cut; thus we push any initial gap in $[0, 4 D_*]$ past $8 D_* = 2 b_\circ$ with uniformly positive probability within height $K \le C(H + M) \le C' n(b_\circ)$.

Next we telescope our potential and count common cuts. At common cut $0$ we define observation stopping indices of our common marked-word chain one step at a time and stop when the gap reaches $A r$. From an observed gap $u < A r$, we take the first common marked cut at offset $\ge k(u)$ if $u > b_\circ$, and the first subsequent common marked cut with gap $\ge 2 b_\circ$ or offset $\ge K$ if $u \le b_\circ$. By Lemma~\ref{lem:3_1} every observation restarts under $P_{x',y'}^{++}$. Using the bounded potential $\Phi(u) = [(u \vee b_\circ) \wedge 2 A r]^\alpha$, our drift bound above gives expected increase $\ge c_* t_0 u^\alpha$ when $b_\circ < u < A r$, and our escape bound gives us nonnegative drift and expected increase $\ge c_\circ (2^\alpha - 1) b_\circ^\alpha$ when $u \le b_\circ$. Next we telescope to exit and apply monotone convergence, so we have
\[
\mathbb{E}^{++}\!\left[\sum_{\substack{\text{pre-exit obs.} \\ u > b_\circ}} t_0 u^\alpha\right] \le C (A r)^\alpha, \qquad \mathbb{E}^{++}\!\left[\sum_{\substack{\text{pre-exit obs.} \\ u \le b_\circ}} b_\circ^\alpha\right] \le C_\circ (A r)^\alpha,
\]
with $C$ independent of small $t_0$. To count cuts we charge every common marked cut to the last observation at or before it, so an observation with $u \le b_\circ$ carries $\le K \le C n(b_\circ)$ cuts and one with $u > b_\circ$ carries $\le k(u) \le t_0 n(u)$ cuts. For large $r$ with $b_\circ \le 2 \rho r$ we let $N_\rho^{\mathrm{pre}}$ count the pre-exit common marked cuts with $|Z_h| \le \rho r$. 

When we split observations across $u \le b_\circ$, $b_\circ < u \le 2\rho r$, and $2\rho r < u < A r$ and use \eqref{eq:4_10} and the second estimate of \eqref{eq:4_9}, where $t_0$ in $k(u)$ cancels $t_0$ in the drift budget, we deduce
\[
\frac{\mathbb{E}_{0,0}^{++}[N_\rho^{\mathrm{pre}}]}{n(r)} \le C_{A,\circ} \left(\frac{b_\circ}{r}\right)^{\gamma - \alpha} + C_A \rho^{\gamma - \alpha} + C_A e^{-c_* / t_0}.
\]
By Lemma~\ref{lem:4_4}, the probability of reaching gap $A r$ before height $(T + 1) n(r)$ vanishes as $A \to \infty$, uniformly for large $r$.

Next we transfer our estimate from common marked cuts to all deterministic layers. For $0 \le h \le T n(r)$ we let $C_h$ be the event that $h$ is a common marked cut, and let $A_h$ be the raw shared event that both walks reach height $h$ on paths that do not fall below $0$ and satisfy $|Z_h| \le \rho r$. Here we append both $M$-step marked $+e_1$ scripts from $h$ to $h + M$, which preserves $Z_{h+M} = Z_h$, and we impose both no-drop events at $h + M$; hence we multiply the raw probability of $A_h$ by a factor $\ge \xi^2 p_2 > 0$ by finite-range dependence and force $D^{(1)}(0) \cap D^{(2)}(0)$, $|Z_{h+M}| \le \rho r$, and $C_{h+M}$. Next we divide by $p_2(0, 0)$ and get
\[
P_{0,0}^{++}(|Z_h| \le \rho r) \le \frac{P_{0,0}^{\mathrm{sh}}(A_h)}{p_2(0, 0)} \le (\xi^2 p_2)^{-1}\, P_{0,0}^{++}(|Z_{h+M}| \le \rho r,\, C_{h+M}).
\]
Then we sum over $0 \le h \le T n(r)$, hence $h + M \le (T + 1) n(r)$ for large $r$. Along the chosen subsequence the $b_\circ / r$ term vanishes, so that we are left with $(\xi^2 p_2)^{-1}(C_A \rho^{\gamma - \alpha} + C_A e^{-c_* / t_0})$ plus the post-exit error that vanishes as $A \to \infty$. Since any subsequence has such a further subsequence, we send $\rho \downarrow 0$, then $t_0 \downarrow 0$, and then $A \to \infty$, which proves \eqref{eq:4_8}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:4_7}]
By Lemma~\ref{lem:4_4}, $(B_1^r, B_2^r)$ is jointly tight, and we let $(B_1, B_2)$ be any continuous subsequential joint limit with joint filtration $\mathcal{G}_s = \sigma((B_1(u), B_2(u)) : 0 \le u \le s)$. Here we test continuous approximations of $\mathbf{1}_{\{|z| \le \rho\}}$ against \eqref{eq:4_8} and get $\int_0^T \mathbf{1}_{\{B_1(s) = B_2(s)\}}\, ds = 0$ almost surely.

For fixed $s \ge 0$ and $t > 0$ we set $H_r = \lfloor s n(r) \rfloor$ and restart our prelimit pair at our stopping index $\sigma(H_r)$, the first common marked cut at or above $H_r$. By Lemma~\ref{lem:3_1} given the joint past through $\sigma(H_r)$, which determines all first-visit positions at levels $\le H_r$, the continuation has law $P_{x', y'}^{++}$ from the terminal sites $(x', y')$. By \eqref{eq:3_7} and \eqref{eq:4_3}, $\sigma(H_r) - H_r$ is uniformly tight and the linear centering shift is $o(r)$. By Lemma~\ref{lem:4_4} applied uniformly in $(x', y')$ and a monotone-class argument, we find $\mathcal{L}(B_i(s + t) - B_i(s) \mid \mathcal{G}_s) = N(0, \sigma_*^2 t)$ for $i = 1, 2$.

Next we let $g : \mathbb{R} \to [0, 1]$ be a continuous cutoff that vanishes on $[-2a, 2a]$ and equals $1$ outside $[-3a, 3a]$ for $a > 0$, and we put $\delta_i = B_i(s + t) - B_i(s)$ and take a bounded $\mathcal{G}_s$-measurable $F$, where we check first on past cylinder functions at floored grid times and then extend by a monotone-class argument. At our restart height $\sigma(H_r)$ we have that on $\{g(B_2(s) - B_1(s)) > 0\}$ the terminal gap at $\sigma(H_r)$ satisfies $|y_2' - x_2'| \ge a r$ with probability tending to $1$. For fixed $w$ we clip every normalized future increment to $[-w \sqrt{t}, w \sqrt{t}]$. By Lemma~\ref{lem:4_5} the cross-moment under $P_{x', y'}^{++}$ differs from its independent-environment value (zero by Lemma~\ref{lem:4_2}) by $\le C w^2 t \exp(-c a^2 / t)$ in limit superior. Next we pass to the limit and remove our clipping via the marginal normal laws and Cauchy--Schwarz (at cost $t o_{w \to \infty}(1)\|F\|_\infty$), and send $w \to \infty$ slowly; hence we have
\[
\big|\mathbb{E}[F\, g(B_2(s) - B_1(s))\, \delta_1 \delta_2]\big| \le \|F\|_\infty\, t\, e_a(t), \qquad e_a(t) \to 0 \text{ as } t \downarrow 0,
\]
uniformly in $s$.

For $s_0 < v$, bounded $\mathcal{G}_{s_0}$-measurable $F$, and $\xi = (\xi_1, \xi_2) \in \mathbb{R}^2$, we telescope $e^{i \xi \cdot (B(s) - B(s_0))}$ along a uniform mesh of $[s_0, v]$ and take expectations against $F$. Taylor remainders of order $\ge 3$ vanish by marginal Gaussian third moments, first-order terms vanish by the conditional marginal laws, and diagonal quadratic terms converge to $-\frac{1}{2}\sigma_*^2 |\xi|^2 \int_{s_0}^v \mathbb{E}[F e^{i\xi\cdot(B(s)-B(s_0))}]\, ds$. When we split the cross quadratic terms with $g$, we control the pieces away from the diagonal by $e_a(\Delta t)$, and the pieces near the diagonal by $\int_{s_0}^v \mathbb{E}[1 - g(B_2(s) - B_1(s))]\, ds \to 0$ as $a \downarrow 0$. Thus $f(v) = \mathbb{E}[F e^{i\xi\cdot(B(v)-B(s_0))}]$ satisfies $f(v) = \mathbb{E}[F] - \frac{1}{2}\sigma_*^2 |\xi|^2 \int_{s_0}^v f(s)\, ds$, so $(B_1, B_2)$ are two independent Brownian motions of variance parameter $\sigma_*^2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:4_8}]
For any bounded continuous functional $F$ on $C([0, T], \mathbb{R})$ we let $M_r(\omega)$ be its quenched expectation under $P_{0,\omega}(\cdot \mid D(0))$ evaluated on \eqref{eq:4_4}. To apply Proposition~\ref{prop:4_7} we introduce the reweighted measure $\widehat{Q}(d\omega) = (q(0)^2 / \mathbb{E}_Q[q(0)^2]) Q(d\omega)$, a second-moment change of measure in the spirit of~\cite{BS02}. Under $\widehat{Q}$, two conditionally independent quenched $D(0)$-conditioned walks have annealed law $P_{0,0}^{++}$. By Proposition~\ref{prop:4_7} and Lemma~\ref{lem:4_4} we therefore have $\mathbb{E}_{\widehat{Q}}[M_r] \to b = \mathbb{E}[F(B)]$ and $\mathbb{E}_{\widehat{Q}}[M_r^2] \to b^2$, hence $M_r \to b$ in probability under $\widehat{Q}$. Since $q(0) > 0$ almost surely under $Q$, we have $Q \ll \widehat{Q}$ and hence $M_r \to b$ in probability under $Q$ as well.

Now we choose a nonnegative continuous test supported in $\{\sup_{0 \le s \le 1} |f(s)| < \rho / 2\}$ whose Brownian expectation is positive. For large $r$, \eqref{eq:4_3} and $H / n(r) \le 1$ imply that this tube forces $W_H \le b^*(r) r$ and $|Y_H - b_H| \le \rho r$, so the quenched $D(0)$-conditioned probability is $\ge c_\rho$ with probability tending to $1$ under $Q$. If we replace $D(0)$-conditioning by $\{T_H < T_{-1}\}$-conditioning on prefixes, we alter total variation by $\le 1 - q(0) / a_H(0) \to 0$ almost surely under $Q$, which proves \eqref{eq:4_11}. By translation invariance we extend the result to arbitrary starts $x$.
\end{proof}

\section{Path Clipping, Kernel Constructions, and Episode Bounds}\label{app:kernels-stages}

\subsection*{Proof of Proposition~\ref{prop:5_1}}

\begin{lemma}[Truncated-moment transfer]\label{lem:5_2}
Write $Q_h := \mathbb{E}_Q[K_h(0, \cdot) / a_h(0)]$. Along any sequences $h \to \infty$ and $z \to \infty$, put $X := W_h / z$ under $Q_h$ and let $V := M_{h+1}^S / z$ have the i.i.d. sum law of Lemma~\ref{lem:3_3}. There is a fixed constant $C = C(Q) < \infty$ such that for all fixed $0 < A < L < \infty$,
\begin{equation}\label{eq:5_2}
\begin{aligned}
\limsup Q_h\big[(X \wedge L)^2\big] &\le C \limsup \mathbb{E}\big[(V \wedge L)^2\big], \\
\limsup Q_h\big[(X \wedge L)^2 \mathbf{1}_{\{X > A\}}\big] &\le C \limsup \mathbb{E}\big[(V \wedge L)^2 \mathbf{1}_{\{V > A / C\}}\big].
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:5_2}]
Along a subsequence achieving the left-hand limit superior, we extract compactified weak limits $\mu, \nu'$ on $[0, \infty]$ for the laws of $X$ and $V$. For any $u > 0$, by the portmanteau theorem and \eqref{eq:3_13}, \eqref{eq:3_11} we have
\[
\mu([u, \infty]) \le \liminf Q_h(X > u / 2) \le C_1 \limsup \mathbb{P}(V > u / (2 C_1)) \le C_1 \nu'((u / (4 C_1), \infty]).
\]
By integrating $2 u \, du$ over $[0, L]$ we obtain the first bound in \eqref{eq:5_2}. For the second bound we write $\int_{[A, \infty]} (x \wedge L)^2\, \mu(dx) = A^2 \mu([A, \infty]) + \int_A^L 2u\,\mu([u, \infty])\, du$. Since we can transfer every tail via the inequality above, we bound this by a constant multiple of $\int_{(A/(4C_1), \infty]} (v \wedge L)^2\, \nu'(dv)$. By lower semicontinuity on the open tail we return to the prelimit on the $V$ side, and by enlarging $C$ we obtain \eqref{eq:5_2}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:5_1}]
By stationarity we may set $x = 0$, and we fix an arbitrary sequence $r \to \infty$. Our ratio $a \mapsto m(ar) / m(r)$ is monotone and changes by a factor $\le \max(c^2, c^{-2})$ when we multiply $a$ by $c$, so by equicontinuity on compact log intervals we can pass to a subsequence along which our limit
\[
F(a) := \lim_{r \to \infty} \frac{m(a r)}{m(r)} \qquad (a > 0)
\]
exists, with $F(1) = 1$ and $F_0 = F(0+) \in [0, 1]$. It is enough for us to prove \eqref{eq:5_1} along every such subsequence with some $d_0 > 0$ that may depend on our subsequence, since any counterexample to \eqref{eq:5_1} would give a sequence violating every positive threshold.

Next we build our decoupled block scheme. Given a small tube width $b > 0$, we choose a block height $h \le t n(r)$, where $t > 0$ is chosen in turn for $F_0 = 0$ and $F_0 > 0$. Every macro step advances the height by $h_{\mathrm{step}} = h + M$ with $M = R + 1$. From a site $y$ on layer $u$ we put
\[
N_b := \{W_h \le b r\}, \qquad G := K_h(y, N_b), \qquad f := \frac{G}{a_h(y)}.
\]
By Proposition~\ref{prop:3_7} there is $d_b \in (0, 1)$ depending on $b, t$ such that $Q(G < d_b) \le C_b t^2$ for large $r$. On $\{G < d_b\}$ we record a block failure and move to the fixed site on layer $u + h$ whose second-coordinate shift is $b_h$ and whose other horizontal shifts are zero. On $\{G \ge d_b\}$ we sample a genuine path prefix from $K_h(y, \cdot \cap N_b) / G$, or from the stricter endpoint restriction below when $F_0 > 0$. From whichever site on layer $u + h$ we reach, we append $M = R + 1$ straight $+e_1$ steps to layer $u + h + M$.

Here the event $\{G \ge d_b\}$, the sampled prefix, and any stricter endpoint check depend only on rows in $[u, u + h - 1]$. The $M$ straight vertical steps inspect no environment rows when we determine the next base site on layer $u + h + M$, yet the second coordinate is constant along them. Every row of the next block has height $\ge u + h + M = u + h + R + 1$, which is at $\ell_\infty$ distance $\ge R + 2 > R$ from every row at height $\le u + h - 1$. By finite-range dependence our block outcomes, failure indicators, and increments $(U_h^{(1)}, U_h^{(2)}, \dots)$ in the second coordinate are therefore i.i.d., so they can be summed cleanly under environment averaging and auxiliary sampling. For the mean shift we put $\lambda_h = \mathbb{E}[U_h]$, hence both genuine and dummy increments satisfy $|U_h - b_h| \le b r$ and $|\lambda_h - b_h| \le b r$.

Suppose first that $F_0 = 0$. Here we take $h = \lfloor t n(r) \rfloor$ for a fixed small $t > 0$ and keep the broad restriction $N_b$. Since $h + 1 \sim t n(r)$ is linear in $n(r)$, by Lemma~\ref{lem:5_2} and \eqref{eq:3_10} we have
\begin{equation}\label{eq:5_3}
\limsup_{r \to \infty} Q_h\!\left[\frac{W_h^2 \wedge (b r)^2}{r^2}\right] \le C t F(b).
\end{equation}
We claim that $\mathbb{E}[(U_h - b_h)^2] \le 4 Q_h[W_h^2 \wedge (b r)^2]$. Indeed dummy jumps contribute $0$; on $\{f \ge 1/2\}$, if we condition on $N_b$ we pay a factor $\le 2$ against $K_h / a_h$; and on $\{f < 1/2\}$ we bound $(U_h - b_h)^2 \le (b r)^2$ and use $Q(f < 1/2) \le 2 Q_h(W_h > b r)$.

Suppose next that $F_0 > 0$. Here we put $z = \varepsilon r$ and $h = \lfloor n(z) \rfloor$, and we send $r \to \infty$ along the subsequence first and then $\varepsilon \downarrow 0$. Then $h / n(r) \to \varepsilon^2 / F(\varepsilon)$, and for any fixed $a > 0$ we have
\[
\begin{aligned}
\limsup_{\varepsilon \downarrow 0} \limsup_{r \to \infty} n(z) \mathbb{P}(|S| > a z)&\le C_a \limsup_{\varepsilon \downarrow 0} \limsup_{r \to \infty} \frac{m(a z) - m(a z / 2)}{m(z)} \\
&= C_a \limsup_{\varepsilon \downarrow 0} \frac{F(a \varepsilon) - F(a \varepsilon / 2)}{F(\varepsilon)} = 0.
\end{aligned}
\]
We diagonalize into a Gaussian sequence and invoke Corollary~\ref{cor:4_8} (\eqref{eq:4_11} with $b^*(z) = b / \varepsilon \to \infty$), so that for every fixed $\rho, b > 0$ we find a constant $\alpha_\rho \in (0, 1]$ such that
\begin{equation}\label{eq:5_4}
\limsup_{\varepsilon \downarrow 0} \limsup_{r \to \infty} Q\!\left(\frac{K_h(0, \{W_h \le b r,\; |Y_h - b_h| \le \rho z\})}{a_h(0)} < \alpha_\rho\right) = 0.
\end{equation}

To control the fallback to $N_b$, we apply Lemma~\ref{lem:5_2} with $L = b / \varepsilon$ and split every symmetric $S_i$ across $\{|S| \le z\}$, $\{z < |S| \le b r\}$, and $\{|S| > b r\}$. For the first piece we have $\mathbb{E}[U^4] \le C z^4$ since $(h + 1) m(z) \le 2 z^2$, where $U$ is its maximal sum. For the second piece the maximal sum $U'$ has second moment $\le C h \mathbb{E}[S^2 \mathbf{1}_{\{z < |S| \le b r\}}]$, yet the probability of any jump in the third piece times $(b r)^2$ is $\le C h (b r)^2 \mathbb{P}(|S| > b r)$.

Next we combine the last two terms into $C h (m(b r) - m(z) + z^2 \mathbb{P}(|S| > z))$ and use $(U + U')^2 \mathbf{1}_{\{U + U' > A z\}} \le C (U^2 \mathbf{1}_{\{U > A z / 2\}} + (U')^2)$. Whenever $b > A \varepsilon$ and $b > \varepsilon$, we therefore have
\begin{equation}\label{eq:5_5}
\limsup_{\varepsilon \downarrow 0} \limsup_{r \to \infty} \frac{Q_h\big[(W_h^2 \wedge (b r)^2) \mathbf{1}_{\{W_h > A z\}}\big]}{z^2} \le \frac{C}{A^2} + C \frac{F(b) - F_0}{F_0}.
\end{equation}

Now we refine the block rule and set $g = (K_h / a_h(y))\{W_h \le b r,\, |Y_h - b_h| \le \rho z\}$. On $\{G \ge d_b\}$ we sample from the normalized stricter restriction if $g \ge \alpha_\rho$, whose raw mass is $\ge \alpha_\rho a_h(y) \ge \alpha_\rho d_b$, and otherwise we fall back to $N_b$, whose raw mass is $\ge d_b \ge \alpha_\rho d_b$. Next we split our fallback across $\{W_h \le A z\}$ and $\{W_h > A z\}$ and separate $f \ge 1/2$ from $f < 1/2$ as in Case 1, hence we obtain for $A z < b r$
\begin{equation}\label{eq:5_6}
\frac{\mathbb{E}[(U_h - b_h)^2]}{z^2} \le \rho^2 + A^2 Q(g < \alpha_\rho) + 4 \frac{Q_h\big[(W_h^2 \wedge (b r)^2) \mathbf{1}_{\{W_h > A z\}}\big]}{z^2}.
\end{equation}
By \eqref{eq:5_4} and \eqref{eq:5_5}, the iterated limit superior of \eqref{eq:5_6} can be made as small as needed if we take $\rho, b$ small, then $A$ large, and then $\varepsilon$ small.

Next we concatenate our blocks and transfer the estimate to genuine quenched mass. We run $J = \lceil H_{\mathrm{tot}} / (h + M) \rceil \le \lceil H_{\mathrm{tot}} / h \rceil$ macro steps. In Case 2 we put $t = 2 \varepsilon^2 / F_0$, so $F(\varepsilon) \le 2 F_0$ gives $J = O_T(1 / t)$ in both cases, and the probability that any of the $J$ blocks fails is $\le J C_b t^2 = O_{b,T}(t)$. By Doob's $L^2$ maximal inequality for the i.i.d.\ centered sum $\sum_{u=1}^j (U_h^{(u)} - \lambda_h)$ we have
\[
\Pr\!\left(\max_{1 \le j \le J} \left|\sum_{u=1}^j (U_h^{(u)} - \lambda_h)\right| \ge \frac{\eta r}{2}\right) \le \frac{4 J \mathbb{E}[(U_h - b_h)^2]}{\eta^2 r^2}.
\]
If we choose parameters carefully this bound can be made as small as we need via \eqref{eq:5_3} in Case 1, where we take $b$ small and then $t$ small, and via \eqref{eq:5_6} in Case 2 (since $J z^2 / r^2 \le C T$).

For our linear drift we put $s_r = \lambda_h / (h + M)$, so that at every macro boundary $j (h + M)$ our line hits $j \lambda_h$. Inside a genuine macro step, for $0 \le j \le h$, by Lemma~\ref{lem:3_5} and $|\lambda_h - b_h| \le b r$ we find
\[
|Y_j - j s_r| \le |Y_j - b_j| + |b_j - j b_h / h| + \frac{j}{h}|b_h - \lambda_h| + \frac{M}{h + M}(|b_h| + b r).
\]
By Lemma~\ref{lem:3_5} at $j = 1$ we have $|b_h / h| \le |b_1| + C \sqrt{t}\, r$, so the last term is $\le M |b_1| + M C \sqrt{t}\, r + (M / h) b r$. Along the $M$ vertical steps where $h < j \le h + M$, the coordinate $Y_j = Y_h$ is constant, so $|Y_j - j s_r| \le |Y_h - h s_r| + M |s_r|$, which adds no more than the same amount.

Next we choose $b$ and $t$ small enough that $2 b + (2 M + 1) C \sqrt{t} < \eta / 4$, and we then take $r$ large enough that $2 M |b_1| + 2 (M / h) b r < \eta r / 4$. Inside every genuine macro step we therefore have $\max_{0 \le j \le h + M} |Y_j - j s_r| < \eta r / 2$.

Now we fix all parameters so that our combined failure and maximal-deviation probability is below $p_{\mathrm{err}} / 2$. By Markov's inequality, on an event of $Q$-probability above $1 - p_{\mathrm{err}}$, the quenched auxiliary law puts probability $\ge 1 / 2$ on genuine concatenations staying within $\eta r$ of $j s_r$ through height $J(h + M) \ge H_{\mathrm{tot}}$. On every nonfailure macro step the auxiliary density against $K_h$ is $\le d_*^{-1}$, where $d_* = d_b$ in Case 1 and $d_* = \alpha_\rho d_b$ in Case 2, and the $M$ straight $+e_1$ steps have quenched weight $\ge \kappa^M$.

By the quenched Markov property at first visits, since local no-drop restrictions shrink the original-floor kernel, the concatenated genuine paths form a submeasure of $K_{J(h+M)}(0, \cdot)$ whose mass inside the $\eta r$-tube is $\ge \frac{1}{2}(d_* \kappa^M)^J$. Since all parameters are fixed we have $J \le J_* < \infty$ for large $r$. With $d_0 = \frac{1}{2}(d_* \kappa^M)^{J_*} > 0$ we take prefixes up to the first visit at height $H_{\mathrm{tot}}$ and we conclude \eqref{eq:5_1}.
\end{proof}

\subsection*{Auxiliary kernel tools and proof of Proposition~\ref{prop:6_5}}

\begin{lemma}[Clipping from an initial distribution]\label{lem:6_1}
For every fixed integer $k \ge 2$ and constants $T, \eta, p' > 0$, there exists $d_1 > 0$ such that, for every sufficiently large $r$, every integer $1 \le H \le T n(r)$, and every deterministic initial probability $\pi$ on $(\mathbb{Z}^{d-1})^k$,
\begin{equation}\label{eq:6_3}
Q\!\Big( \Gamma_H^\pi\big(R_H(\eta r)\big) \ge d_1 \Big) > 1 - p'.
\end{equation}
The analogous single-walk clipping bound holds from any deterministic initial probability on $\mathbb{Z}^{d-1}$, centered about the deterministic slope $s_r$ supplied by Proposition~\ref{prop:5_1}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:6_1}]
To clip $k$-tuples, we apply Proposition~\ref{prop:5_1} with tolerance $\eta/2$ and sitewise failure probability $\epsilon > 0$ satisfying $2k\epsilon < p'$. For any fixed tuple $x = (x^{(1)}, \dots, x^{(k)})$, all $k$ of our clipped kernels succeed together with $Q$-probability $\ge 1 - k\epsilon$, so by the triangle inequality we have product mass $\ge d_0^k$ on $R_H(\eta r)$. If we integrate against $\pi$, our expected $\pi$-fraction of bad tuples is $\le k\epsilon$, and it can be made as small as we wish. By Markov's inequality, a fraction $\ge 1/2$ of the $\pi$-mass is good with $Q$-probability $\ge 1 - 2k\epsilon > 1 - p'$, on which $\Gamma_H^\pi(R_H(\eta r)) \ge d_0^k / 2 =: d_1$. For a single walk we use the same argument with $k = 1$, and whenever we shift a past-measurable $\pi$ onto layer $u + M$ by Lemma~\ref{lem:6_0}, \eqref{eq:6_3} holds conditionally given $\mathcal{F}_u$.
\end{proof}

\begin{proposition}[Separated seeds]\label{prop:6_2}
For every fixed integer $k \ge 2$ and every $p' > 0$, there exist constants $C_*, c_0, g_0 > 0$ such that, for every sufficiently large integer $H$, putting $r := r_{H/C_*}$, and for every deterministic initial probability $\pi$ on $(\mathbb{Z}^{d-1})^k$ (with no initial separation assumed),
\begin{equation}\label{eq:6_4}
Q\!\Big( \Gamma_H^\pi\big\{\operatorname{sep}(\mathrm{endpoints}) \ge c_0 r\big\} \ge g_0 \Big) > 1 - p'.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:6_2}]
To start we construct $k$ ordered endpoint groups from a single fixed starting site, where we place a shift across $M$ collar layers between consecutive blocks so that the blocks are $Q$-independent, and we fix a large integer $J_0 \ge k$ below and set $C_* = 2J_0 + 3$. For large $H$ we put $r = r_{H/C_*}$ and $h = \lfloor n(r) \rfloor$; once $H$ is large, $M \le h / 4$ and $J_0 (h + M) \le H$.

By Proposition~\ref{prop:5_1} over horizon $C_* n(r)$ we obtain a common deterministic slope $s_r$ and, with as high $Q$-probability as we wish, fixed positive mass within $\eta r$ of $s \mapsto s s_r$, where $\eta > 0$ is chosen small relative to $1/J_0$ below. By Lemma~\ref{lem:3_8} there exist a deterministic sign $\sigma \in \{+, -\}$ depending on $r$ and constants $c_1, c_2 > 0$ independent of $\eta, J_0$ such that under $P_0^+$ a deviation from $h s_r$ by $\ge c_1 r$ in direction $\sigma$ has probability $\ge c_2$. When we restrict to paths on $D$ we obtain a raw $K_h^\omega$-mass in $[0, 1]$ whose $Q$-mean is $\ge p c_2$; averaged over any deterministic starting probability on $\mathbb{Z}^{d-1}$, it therefore is $> p c_2 / 2$ with $Q$-probability $\ge p c_2 / 2$.

Inductively we proceed over $J_0$ blocks of $h$ active layers followed by a vertical shift across $M$ collar layers (Lemma~\ref{lem:6_0}), and we keep a family of disjointly supported submeasures (groups) of the single-walk mass that are normalized within every group at the start of every block. If fewer than $k$ groups exist at the start of a block and $\sigma = +$, we choose the rightmost group and let $m_*$ be its lower integer median in coordinate two. At $m_*$ we split our atom so that our lower half on $\le m_*$ and upper half on $\ge m_*$ sum to our group law and both carry mass $1/2$; we then normalize both halves to probability laws at a cost factor of $1/2$.

Over the $h$ active layers we advance the normalized lower half and all other existing groups by central clipping within $\eta r$ of $h s_r$. From the normalized upper half we check whether the finite-height mass of positive deviations $\ge h s_r + c_1 r$, whose $Q$-mean is $\ge p c_2$ via $D$, is $> p c_2 / 2$. If it is, we keep this deviation submeasure as a new rightmost group, which is disjoint from the centrally clipped lower half since $c_1 > \eta$. When $\sigma = -$ we do the mirror step on the leftmost group. As soon as $k$ groups exist, we advance all $k$ groups by central clipping alone. At the end of the $h$ active layers we normalize the endpoint marginal of every retained group, which is $\mathcal{F}_{u+h}$-measurable, and apply Lemma~\ref{lem:6_0} across $M$ layers to copy every normalized group up onto layer $u + h + M$ at mass cost $\kappa^M$. If any required central clipping fails we stop our construction.

By Lemma~\ref{lem:6_0} the upper environment that every block sees is independent of all rows we revealed in earlier blocks under $Q$. On a successful split our new rightmost group lies at or above $m_* + h s_r + c_1 r$, and our retained lower half lies at or below $m_* + h s_r + \eta r$, so their gap is $\ge (c_1 - \eta)r$. Every older gap shrinks by $\le 2\eta r$ per block, yet our $M$-layer vertical shifts leave all horizontal coordinates fixed. By Lemma~\ref{lem:6_1} if we take the failure probability of central clipping small depending on $k, J_0$, then whenever a split is still needed, central clipping and a successful split occur together with conditional $Q$-probability $\ge s_* = p c_2 / 4 > 0$, independent of $\eta$ and $J_0$. When we condition block by block we obtain
\[
Q(\text{no early stop and fewer than } k - 1 \text{ splits in } J_0 \text{ blocks}) \le \sum_{i=0}^{k-2} \binom{J_0}{i} (1 - s_*)^{J_0 - i}.
\]

Then we choose $J_0$ large enough that this sum is below $p' / (8k)$, and we choose our single-block error of central clipping so that the total chance of stopping early across all $J_0$ blocks and the final remainder block of length $H - J_0(h + M) \le C_* n(r)$ is below $p' / (8k)$, and we then choose $\eta > 0$ small enough that $(c_1 - \eta) - 2(J_0 + 1)\eta \ge c' > 0$. Next we multiply our finitely many retained mass fractions, including the $1/2$ half-splits and the collar factors $\kappa^{J_0 M}$, and we obtain a positive lower bound $g_1 > 0$ on the mass of each of the $k$ groups inside $K_H^\omega$, with pairwise gaps $\ge c' r$.

For a deterministic starting tuple $x = (x^{(1)}, \dots, x^{(k)})$, a union bound ensures that off an event of $Q$-probability $\le p'/4$, all $k$ starts yield $k$ groups with pairwise gaps $\ge c' r$ and group masses $\ge g_1$, and we fix $c_0 \in (0, c'/2)$. On this good event we reveal the endpoints $y^{(1)}, \dots, y^{(k)}$ one by one under $\bigotimes_{i=1}^k K_H^\omega(x^{(i)}, \cdot)$ as in~\cite[p. 37]{Ope26a}. Given any realized $y^{(1)}, \dots, y^{(i-1)}$, every earlier point $y^{(j)}$ ($1 \le j < i$) can be within second-coordinate distance $c_0 r$ of no more than one group of particle $i$, since distinct groups of particle $i$ are $\ge c' r > 2 c_0 r$ apart. Hence at least $k - (i - 1) \ge 1$ group of particle $i$ lies at distance $\ge c_0 r$ from $\{y^{(1)}, \dots, y^{(i-1)}\}$ and carries mass $\ge g_1$ for every admissible history. When we integrate over $y^{(1)}, \dots, y^{(k)}$ we obtain product mass $\ge g_1^k$ on $\{\operatorname{sep}(\mathrm{endpoints}) \ge c_0 r\}$. Next we average over any deterministic $\pi$ and apply Markov's inequality as in Lemma~\ref{lem:6_1}, so that we conclude \eqref{eq:6_4} with $g_0 = g_1^k / 2$.
\end{proof}

Here we fix $\lambda_0 \in (0, 1]$ from Lemma~\ref{lem:2_4}, hence $\mathbb{E}_Q[q(0)^{-\lambda_0}] < \infty$. For a probability measure $\pi$ on $(\mathbb{Z}^{d-1})^k$ at layer $0$ we define
\[
q_\pi := \int \prod_{i=1}^k q(0, x^{(i)}) \, \pi(dx).
\]

\begin{lemma}[Separated inverse-moment bound]\label{lem:6_3}
For every fixed $B_* \in (0, \infty)$ and integer $k \ge 2$, there exists a threshold $G_0(B_*, k) < \infty$ such that, whenever a deterministic initial probability $\pi$ on $(\mathbb{Z}^{d-1})^k$ is supported on $\{\operatorname{sep} \ge G_0(B_*, k)\}$,
\begin{equation}\label{eq:6_5}
Q(q_\pi < 2s) \le e^{C k} s^{\lambda_0} \qquad \text{for all } s \ge e^{-B_*},
\end{equation}
where $C < \infty$ depends only on $(Q, \lambda_0)$ and is independent of $B_*$ and $k$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:6_3}]
First we truncate every factor below by putting $\tilde{q}(z) = q(0, z) \vee e^{-B_*}$. If any factor in $\prod_{i=1}^k q(0, x^{(i)})$ falls below $e^{-B_*}$, the whole product is $\le e^{-B_*}$ since every factor lies in $[0, 1]$, hence $\prod_{i=1}^k \tilde{q}(x^{(i)}) \le \prod_{i=1}^k q(0, x^{(i)}) + e^{-B_*}$. Since $\tilde{q}(0)^{-\lambda_0} \le e^{\lambda_0 B_*}$, given $\epsilon > 0$, $\tilde{q}(0)^{-\lambda_0}$ can be approximated in $L^1(Q)$ within $\epsilon$ by a nonnegative bounded function $\psi_L(\omega)$ determined by $[-L, L]^d$ with $\|\psi_L\|_\infty \le e^{\lambda_0 B_*}$. Whenever $\operatorname{sep}(x) > 2L + R$, every shifted box $x^{(i)} + [-L, L]^d$ lies at $\ell_\infty$ distance $> R$ from $\bigcup_{j \neq i} (x^{(j)} + [-L, L]^d)$, so by induction and finite-range dependence our $k$ translates $\theta_{x^{(i)}} \psi_L$ are independent under $Q$, and their product expectation can be factored. We choose $\epsilon$ small relative to $k$ and $e^{\lambda_0 k B_*}$ and set $G_0(B_*, k) = 2L + R + 1$, so that we obtain
\[
\mathbb{E}_Q\!\Big[\prod_{i=1}^k \tilde{q}(x^{(i)})^{-\lambda_0}\Big] \le 2 \big(\mathbb{E}_Q[\tilde{q}(0)^{-\lambda_0}]\big)^k \le 2 \big(\mathbb{E}_Q[q(0)^{-\lambda_0}]\big)^k
\]
uniformly over $\operatorname{sep}(x) \ge G_0(B_*, k)$. Next we integrate against $\pi$ and apply Jensen's inequality to $u \mapsto u^{-\lambda_0}$. When $q_\pi < 2s$ and $s \ge e^{-B_*}$, we have $\int \prod_i \tilde{q}(x^{(i)})\,\pi(dx) < 3s$, so by Markov's inequality we get
\[
Q(q_\pi < 2s) \le (3s)^{\lambda_0} \mathbb{E}_Q\!\Big[\Big(\int \prod_{i=1}^k \tilde{q}(x^{(i)})\,\pi(dx)\Big)^{-\lambda_0}\Big] \le 2 (3s)^{\lambda_0} \big(\mathbb{E}_Q[q(0)^{-\lambda_0}]\big)^k \le e^{C k} s^{\lambda_0},
\]
with $C$ independent of $B_*$ and $k$.
\end{proof}

\begin{proposition}[Rapid loss is unlikely]\label{prop:6_4}
Suppose a deterministic initial probability $\pi$ on $(\mathbb{Z}^{d-1})^k$ is supported on $\{\operatorname{sep} \ge G\}$, with $0 < d' \le G / 2$ and $G - d' \ge G_0(B_*, k)$. For every positive integer $L'$, every integer $H \ge 1$, and every real $x$ satisfying $k L' (M + 1) \log(1/\kappa) \le x \le B_*$, the logarithmic loss $Z := -\log \Gamma_H^\pi(R_H(d'))$ satisfies
\begin{equation}\label{eq:6_6}
Q(Z > x) \le \Big( e^{C k - \lambda_0 x / L'} + C k e^{x / L'} \frac{H}{n(d' / (2L'))} \Big)^{L'},
\end{equation}
where $C < \infty$ depends only on $(Q, \lambda_0)$ (and is independent of $k, L', B_*, H, d', x$).
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:6_4}]
In this proof we set $s = \kappa^{-k(M+1)} e^{-x / L'}$. Since $k L' (M+1) \log(1/\kappa) \allowbreak \le x \le B_*$, we have $e^{-B_*} \le s \le 1$. Across $[0, H]$ we break our crossing into at most $L'$ pieces separated by vertical collar shifts.

Suppose a piece begins at layer $u < H$ with an $\mathcal{F}_{u_{\mathrm{prev}}}$-measurable law $\pi'$ supported on $\{\operatorname{sep} \ge G - d'\}$ that is independent of layers $\ge u$ under $Q$. For $h = 1, 2, \dots, H - u$ we track our mass $\Gamma_{u, h}^{\pi'}(R_h(d' / L'))$ of paths with bounded relative motion, and we stop our piece at the first offset $h \in \{1, \dots, H - u\}$ where it falls below $s$ (a bad offset).

To bound the conditional probability of a bad offset given the past, observe that our raw quenched mass of $k$-tuples satisfying $D$ from layer $u$ is $q_{\pi'}$. Any such tuple that violates $R_{H-u}(d'/L')$ has some particle $i \in \{1, \dots, k\}$ whose displacement from $b_s$ is $> d' / (2L')$ at some height $1 \le s \le H - u$. By Lemmas~\ref{lem:3_3} and~\ref{lem:3_4} (\eqref{eq:3_10}--\eqref{eq:3_11}) and a union bound over $i = 1, \dots, k$ (dropping the other $k - 1$ factors $\le 1$), the $Q$-mean of this violating $D$-mass is $\le C_1 k H / n(d'/(2L'))$. Whenever $q_{\pi'} \ge 2s$ and our violating $D$-mass is $\le s$, mass $\ge s$ stays in $R_h(d'/L')$ for every $1 \le h \le H - u$, hence no bad offset occurs. By Lemma~\ref{lem:6_3} and Markov's inequality we bound the conditional probability of a bad offset by
\[
e^{C_0 k} s^{\lambda_0} + \frac{C_1 k H}{s \, n(d'/(2L'))} \le e^{C k - \lambda_0 x / L'} + C k e^{x / L'} \frac{H}{n(d'/(2L'))},
\]
where we absorb $\kappa^{-k(M+1)\lambda_0}$ into $e^{C k}$ since $\kappa, R, \lambda_0$ are determined by $Q$, and $\kappa^{k(M+1)} \le 1$ helps our second denominator.

Next we check which environment rows are revealed at a first bad offset $h \ge 1$. Testing $\Gamma_{u, h}^{\pi'}$ depends only on rows below $u + h$, so it is $\mathcal{F}_{u+h}$-measurable. For any $h \ge 1$ our restricted submeasure $\nu_{h-1}$ of $\Gamma_{u, h-1}^{\pi'}$ on $R_{h-1}(d'/L')$ has mass $\ge s$ (with $\nu_0 = \pi'$ of mass $1 \ge s$ when $h = 1$) and is determined by rows below $u + h - 1$. At our first bad offset $h$ (an $\mathcal{F}_{u+h}$-stopping event), its normalized endpoint marginal $\pi_{\mathrm{pass}} = \nu_{h-1} / \|\nu_{h-1}\|$ is therefore $\mathcal{F}_{u+h}$-measurable, and we apply Lemma~\ref{lem:6_0} to it with shift height $m = \min(M + 1, H - (u + h - 1))$.
\begin{enumerate}
\item If $u + h - 1 + (M + 1) \ge H$, we append $H - (u + h - 1) \le M + 1$ straight $+e_1$ steps from layer $u + h - 1$ to layer $H$ with no horizontal motion and retained mass $\ge \kappa^{k(M+1)} s = e^{-x / L'}$, which finishes our horizon.
\item Otherwise we put $u_{\mathrm{next}} = u + h + M = (u + h - 1) + (M + 1) < H$, and by Lemma~\ref{lem:6_0} we copy our $\mathcal{F}_{u+h}$-measurable law $\pi_{\mathrm{pass}}$ straight up onto layer $u_{\mathrm{next}}$ at mass cost $\kappa^{k(M+1)}$, so that we retain mass $\ge \kappa^{k(M+1)} s = e^{-x / L'}$ with no horizontal motion. Since $u_{\mathrm{next}} = (u + h) + R + 1$, every row on layers $\ge u_{\mathrm{next}}$ lies at $\ell_\infty$ distance $> R$ from every row below $u + h$, so our translated upper environment $\theta_{u_{\mathrm{next}} e_1}\omega|_{\ge 0}$ has exact law $Q^\uparrow$ and is independent of $\mathcal{F}_{u+h}$.
\end{enumerate}

After $j < L'$ pieces our total relative-motion loss is $\le j(d'/L') < d'$, hence every restarted law retains separation $\ge G - d' \ge G_0(B_*, k)$. If we reach $H$ within $L'$ pieces (with a final piece that has no bad offset and retains mass $\ge s \ge e^{-x/L'}$), we get $\Gamma_H^\pi(R_H(d')) \ge (e^{-x/L'})^{L'} = e^{-x}$ and hence $Z \le x$. Thus $\{Z > x\}$ happens only if all $L'$ pieces meet a bad offset before $H$, and when we iterate our uniform conditional bound across those $L'$ pieces we get \eqref{eq:6_6}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:6_5}]
Below we construct a single sequence of retained pair laws, independent of $H$, separated by vertical collar shifts of length $M$ or $M + 1$ between stages before any restoration, so that our upper environment above every stage start is independent of the past under $Q$.

For our initial gap we write $z_0 = y_2 - x_2$ (which may be negative) and fix a large buffer floor $R_0 \ge 10 M$ chosen below. At layer $0$ we prescribe a deterministic path that moves particle $2$ along layer $0$ by $\lceil R_0 \rceil$ steps $+e_2$ and then moves both particles straight up by $M$ steps $+e_1$ to layer $M$, and particle $1$ takes $M$ straight $+e_1$ steps from $x$. By uniform ellipticity it has quenched probability $\ge \kappa^{\lceil R_0 \rceil + 2M}$ and ends at a deterministic pair on layer $M$ with signed gap $z_0 + \lceil R_0 \rceil \ge z_0 + R_0$, independent of all layers $\ge M$. For $1 \le H < M$ straight $+e_1$ steps already give us $p_H^\to(x, y) \ge \kappa^{2M}$.

Suppose a stage starts at layer $u$ with an $\mathcal{F}_{u_{\mathrm{rev}}}$-measurable pair law $\pi$ where $u \ge u_{\mathrm{rev}} + M$, hence $\pi$ is independent of layers $\ge u$ under $Q$ and supported on pairs of signed gap $\ge z_0 + \tilde{R}$ with $\tilde{R} \ge R_0$. For this stage we plan $h = \lfloor n(\tilde{R}) \rfloor$ active layers, fix constants $a > 0$, $\ell' \in (0, 1)$, and $g_* > 0$ below, and check for $j = 1, \dots, h$ whether
\[
\Gamma_{u, j}^\pi\big\{\text{signed endpoint gap} \ge z_0 + (1 - \ell')\tilde{R}\big\} \ge g_*.
\]
We stop at our first failing index $j$. If all $h$ traversal inequalities hold we also check at $j = h$ whether
\[
\Gamma_{u, h}^\pi\big\{\text{signed endpoint gap} \ge z_0 + (1 + a)\tilde{R}\big\} \ge g_*.
\]
Then we pass to our next stage by Lemma~\ref{lem:6_0} so that no collar information enters it:
\begin{enumerate}
\item If all inequalities hold we normalize our restricted growth mass at layer $u + h$ (which is $\mathcal{F}_{u+h}$-measurable), shift it up by $M$ layers via Lemma~\ref{lem:6_0} to layer $u + h + M$ at mass cost $\kappa^{2M}$, and set $\tilde{R} \leftarrow (1 + a)\tilde{R}$.
\item If a traversal inequality fails first at $j \ge 1$ (which is determined by rows in $\mathcal{F}_{u+j}$), we take our normalized passing law at layer $u + j - 1$, or $\pi$ itself when $j = 1$, shift it up by $M + 1$ layers via Lemma~\ref{lem:6_0} to layer $u + j + M$ at mass cost $\kappa^{2(M+1)}$, and set $\tilde{R} \leftarrow (1 - \ell')\tilde{R}$. If our final growth bound alone fails at $j = h$, we copy our normalized traversal law at $u + h$ up by $M$ layers to $u + h + M$ at mass cost $\kappa^{2M}$ and put $\tilde{R} \leftarrow (1 - \ell')\tilde{R}$.
\item Whenever our updated buffer $\tilde{R}$ falls below $R_0$, it is still $\ge (1 - \ell') R_0$, so it can be restored with no inspection of collar rows. From our copied law at layer $u'$ we prescribe $\lceil \ell' R_0 \rceil$ deterministic $+e_2$ steps for particle $2$ and then $M$ deterministic $+e_1$ steps for both particles, as particle $1$ takes $M$ straight $+e_1$ steps. This shifts our translated pair law up to layer $u' + M$ at mass cost $\ge \kappa^{\lceil \ell' R_0 \rceil + 2M}$, and we reset $\tilde{R} \leftarrow R_0$.
\end{enumerate}

By Lemma~\ref{lem:6_0} every stage starts $M = R + 1$ layers above all rows revealed in prior stages, so its translated upper environment is independent of $\mathcal{F}_{u_{\mathrm{rev}}}$ under $Q$.

Next we show that every stage succeeds with a uniform conditional probability $s_* > 0$ independent of small $\ell'$. At scale $\tilde{R}$ we clip both walks about our slope $s_{\tilde{R}}$ from Proposition~\ref{prop:5_1} with tolerance $\delta \tilde{R}$, where we keep $2\delta < \ell'$. By Lemma~\ref{lem:3_8} there is a deterministic sign depending on $\tilde{R}$ for which a single-walk deviation of size $\ge c_1 \tilde{R}$ from $h s_{\tilde{R}}$ has $P_0^+$-probability $\ge c_2 > 0$, independent of our clipping parameters. For our growth step we assign this jump to particle $2$ if the sign is positive and to particle $1$ if it is negative. In either case, whenever the other walk stays within $\delta \tilde{R}$ of $h s_{\tilde{R}}$, our signed gap grows by $\ge (c_1 - \delta)\tilde{R}$.

Our raw jump mass lies in $[0, 1]$ and has $Q$-mean $\ge p c_2$, hence it is $> j_0 = p c_2 / 2$ with $Q$-probability $\ge c_0 = p c_2 / 2$. To combine both events we choose our two sitewise clipping errors to sum below $c_0 / 2$, which gives us a common clipped mass lower bound $d > 0$. For any deterministic pair $w = (w^{(1)}, w^{(2)})$ we let $A_w$ be the event that our jump mass is $\ge j_0$ and both clipped masses are $\ge d$; by a union bound we have $Q(A_w) \ge c_0 / 2$ with no independence between particles needed. For $F = \int \mathbf{1}_{A_w}\,\pi(dw) \in [0, 1]$ we have $\mathbb{E}_Q[F] \ge c_0 / 2$, hence $Q(F \ge c_0 / 4) \ge c_0 / 4$. On $\{F \ge c_0 / 4\}$ central clipping supplies $\ge F d^2 \ge (c_0 / 4) d^2$ to every traversal inequality, and our jump paired with central clipping for the other walk supplies $\ge (c_0 / 4) j_0 d$ to our growth inequality when $\delta < c_1 / 2$ and $a < c_1 / 2$. With $g_* = (c_0 / 4) \min(d^2, j_0 d)$ we conclude that our conditional probability of stage success is $\ge s_* = c_0 / 4 > 0$, independent of $\ell'$.

To get positive drift we choose $\ell' > 0$ small enough that $(1 + a)^{s_*/2} (1 - \ell')^{1 - s_*/2} > 1$, and we enlarge $R_0$ so that all scale thresholds for $\tilde{R} \ge R_0$ hold and $\lfloor n(\tilde{R}) \rfloor \ge c' \tilde{R}$. For our count $S_m$ of successes among our first $m$ main stages we put $W = \sup_{m \ge 1} (s_* m / 2 - S_m)_+$. Since every stage sees an untouched upper environment independent of the past with conditional success probability $\ge s_*$ under $Q$, we have that $\exp(\theta(s_* m / 2 - S_m))$ is a nonnegative supermartingale for small $\theta > 0$ (since $e^{\theta s_*/2}(1 - s_* + s_* e^{-\theta}) \le 1$), hence $Q(W > u) \le e^{-\theta u}$ uniformly in $(x, y)$.

After $m$ main stages we have $\log \tilde{R} \ge c_2' m - C_2' (W + 1)$, and any total height $H'$ already traversed satisfies $\tilde{R} \le C'(H' + 1)$ since every successful stage spans $\ge \lfloor n(\tilde{R}_{\mathrm{old}}) \rfloor \ge c' \tilde{R}_{\mathrm{old}}$ layers. Up to any height $H \ge 1$, $\le C_3(\log(1 + H) + W + 1)$ main stages finish, plus no more than one partial stage or collar. Here we concatenate our retained masses up to $H$, where we take our traversal mass at $H$ inside an unfinished stage, or its last passing predecessor plus straight $+e_1$ steps inside a collar or restoration shift, and every completed stage's growth mass comes from our full kernel from its stage base without earlier trajectory restrictions; hence we have for all $H \ge 1$ at once
\[
-\log p_H^{\to}(x, y) \le C_4 \log(1 + H) + C_4 (W + 1),
\]
where $C_4$ is uniform in $(x, y)$.

Thus we set $A_\to = 2 C_4$ and
\[
Z(x, y; \omega) := \sup_{H \ge 1} \Big( -\log p_H^{\to}(x, y) - A_\to \log(1 + H) \Big)_+.
\]
Then $Z(x, y; \omega) \le C_4(W + 1)$, hence the uniform exponential moment in \eqref{eq:6_7} holds for $c < \theta / C_4$. On $\{W \le U\}$ any height $H$ with $C_4 \log(1 + H) > C_4(U + 1)$ contributes $0$ to the supremum, hence finitely many heights $1 \le H \le H_{\max}(U)$ remain, and $Q(W > U) \le e^{-\theta U}$ uniformly in $(x, y)$. On any bounded range $1 \le H \le H_{\max}$, uniform ellipticity allows a walk to exit $[0, H)$ from any site by $H$ straight $+e_1$ steps with quenched probability $\ge \kappa^H$, so the strip exit time has a uniform geometric tail independent of $\omega$ and $(x, y)$. Next we truncate both walks to a fixed step count $N_{\mathrm{step}}$ and approximate $p_H^\to(x, y)$ uniformly in $\omega$ and $(x, y)$ using fixed-radius upper-row neighborhoods of $x$ and $y$. Since $p_H^\to(x, y) \ge \kappa^{2H}$, we have that $p_H^\to(x, y) \mapsto -\log p_H^\to(x, y)$ is uniformly continuous on $1 \le H \le H_{\max}$. Next we take the maximum over $H \le H_{\max}(U)$, cap at $B'$, and send $U \to \infty$ and $N_{\mathrm{step}} \to \infty$, which establishes the uniform local approximation of $Z(x, y; \omega) \wedge B'$.
\end{proof}

\subsection*{Proof of Proposition~\ref{prop:7_1} and episode bounds}

\begin{proof}[Proof of Proposition~\ref{prop:7_1}]
Here we adapt the nested cell-certificate proof of~\cite[Proposition 7.1]{Ope26a} to our finite-range setting. Between every pair of consecutive active pieces of an attempt (before a seed, between the seed and early protection, between early and late protection, and between successive late steps), we insert a vertical shift across $M$ collar layers via Lemma~\ref{lem:6_0}. Since we enlarge $s_{\mathrm{fl}}$ only after we fix $b$ and all other parameters, every sub-interval has length above $10 M$, and every active piece starts $M = R + 1$ layers above all rows revealed in prior pieces and earlier attempts.

First we choose provisional fixed constants $A \ge 1$ and $k \ge 2$, and we put $\Lambda = \log 16$, $j_* = 1 / (8A)$, and $m = \lfloor j_* b \rfloor \ge 1$. Every appeal to Proposition~\ref{prop:6_4} uses the cap $B_* = 2kb$, and when we enlarge $s_{\mathrm{fl}}$ after $b$ we meet every separation threshold $G_0(B_*, k)$ as well as $w_m \ge 10 M$. In addition we set $H_e = \lfloor s e^{-b} \rfloor$.

Next we cover $[H_e, H]$ by integer cells $[v, v + w_m]$ with $w_0 = 16^m \lfloor H_e / (4 \cdot 16^m) \rfloor$ and $w_i = 16^{-i} w_0$ ($0 \le i \le m$), where $v$ runs over $H_e, H_e + w_m, \dots$ up to $H$. At $v = H$ we include one extra growth cell where $w_0$ is formed with $H$ in place of $H_e$. When $s_{\mathrm{fl}}$ is large, $w_0$ is between one eighth and one quarter of our horizon, and $w_m \ge 10 M$.

Below we fix one cell $[v, v + w_m]$ whose $m$ trial indices have nominal base heights $v - 2 w_i$ ($0 \le i < m$). When an attempt starts at index $i$, we form the normalized endpoint law $\tilde{\pi}_i = \Gamma_{v - 2w_i - M}^\pi / \|\Gamma_{v - 2w_i - M}^\pi\|$ of the full stream at height $v - 2w_i - M$, which is positive by uniform ellipticity and $\mathcal{F}_{v - 2w_i - M}$-measurable. Then we apply Lemma~\ref{lem:6_0} over $M$ layers to copy $\tilde{\pi}_i$ straight up to layer $v - 2w_i$ at mass cost $\kappa^{kM}$. Trial $i$ therefore begins on layer $v - 2w_i$ in an upper environment that is independent of $\mathcal{F}_{v - 2w_i - M}$ under $Q$, and hence independent of all earlier failed attempts that we detected below $v - 2w_i - M$.

From layer $v - 2w_i$ we run a seed kernel of height $w_i - M$ ending at $v - w_i - M$, set $\rho_i = r_{(w_i - M)/C_*}$, and apply Proposition~\ref{prop:6_2} with error $e^{-6k}$. Off an event of conditional $Q$-probability $\le e^{-6k}$, we obtain mass $\ge g_0$ with endpoint separation $\ge c_0 \rho_i$ ($c_0 \le 1$). If the seed fails we move to index $i + 1$ (when $i + 1 < m$). Since seed failure is determined by rows below $v - w_i - M < v - 2w_{i+1} - M$, our upper environment above $v - 2w_{i+1}$ is untouched.

If the seed succeeds we normalize the separated mass at $v - w_i - M$ and apply Lemma~\ref{lem:6_0} over $M$ layers to copy it up to $v - w_i$ at mass cost $\kappa^{kM}$. Next we protect this mass through $[v, v + w_m]$ across steps $l = 0, \dots, m - i - 1$. Step $0$ begins at $v - w_i$; every nonfinal step $l$ runs from $v - 2 w_{i+l}$, or from $v - w_i$ if $l = 0$, to $v - 2 w_{i+l+1} - M$ and is followed by a vertical shift across $M$ collar layers to $v - 2 w_{i+l+1}$ at mass cost $\kappa^{kM}$. The final step $l = m - i - 1$ goes straight to $v + w_m$ and covers the cell, yet every active step $l$ has height $\le 3 w_i 16^{-l}$.

Given an integer cutoff $l_0$ chosen below, we merge the first $\min(l_0, m - i)$ protection steps into one active kernel of height $\le 3 w_i \le 4 C_* n(\rho_i)$ ending at $v - 2 w_{i + l_0} - M$, or at $v + w_m$ if $m - i \le l_0$. Then we apply Lemma~\ref{lem:6_1} with $T = 4 C_*$, $\eta = c_0 / 4$, and $p' = e^{-6 k l_0}$, so that we retain mass $g_1 > 0$ within relative-motion budget $c_0 \rho_i / 4$ off an event of conditional $Q$-probability $\le e^{-6 k l_0}$. On success when $l_0 < m - i$, we normalize our mass and copy it up by $M$ layers onto $v - 2 w_{i + l_0}$ via Lemma~\ref{lem:6_0} at mass cost $\kappa^{kM}$. On failure we advance by $\min(l_0, m - i)$ indices: if $i + l_0 < m$, we restart at $i + l_0$, whose base $v - 2 w_{i+l_0}$ lies $M$ layers above all revealed rows below $v - 2 w_{i+l_0} - M$; if $i + l_0 \ge m$, the merged early test reaches $v + w_m$ and exhausts all remaining indices in the cell.

At every remaining late step $l \ge l_0$ we allow relative-motion budget $d_l = (c_0 / 16) \rho_i 2^{-l}$, and we let $Z_l$ be minus the logarithm of the active step's mass inside this budget, plus $D_{\mathrm{col}} k$ with $D_{\mathrm{col}} = M \log(1/\kappa)$ for the trailing $M$-layer shift on nonfinal steps; on the final step $l = m - i - 1$ there is no trailing shift, so our upper bound can still be used. Along the cell we continue as long as $\sum_{u = l_0}^l Z_u \le A k (l + 1)$ and stop the attempt otherwise. A nonfinal failure ($l < m - i - 1$) is determined by rows below $v - 2 w_{i+l+1} - M$ and restarts at index $i + l + 1$ with the required $M$-layer collar; a failure on the final step $l = m - i - 1$ inspects rows below $v + w_m$ and exhausts the cell. Since our total relative-motion budget is $\le c_0 \rho_i / 4 + c_0 \rho_i / 8 < c_0 \rho_i / 2$, every late step starts with separation $\ge c_0 \rho_i / 2$.

For the exponential moments we set $a' = 2 A k$ and $\lambda_0' = \lambda_0 / 4$. By \eqref{eq:3_9} of Lemma~\ref{lem:3_3}, for every fixed retry count $L'$ we have
\[
\frac{3 w_i 16^{-l}}{n(d_l / (2L'))} \le C_{k, L'} e^{-\theta l}, \qquad \theta := \log 4.
\]
Next we derive uniform late-step moment and tail estimates via a two-regime split of Proposition~\ref{prop:6_4} (adapting~\cite[pp. 43--44]{Ope26a}) so that $C_{\mathrm{mg}}$ is independent of $A$ and $k$. For $c_x \in (0, 1)$ with $(1 + \lambda_0) c_x < \theta$ and $x \in [0, a'(l+1)]$, we set $x_0 = x - D_{\mathrm{col}} k$; whenever $x_0$ clears Proposition~\ref{prop:6_4}'s lower threshold, \eqref{eq:6_6} at $x_0$ bounds $Q(Z_l > x \mid \mathrm{past})$.
\begin{enumerate}
\item For the moderate regime $0 \le x \le c_x l$ we apply \eqref{eq:6_6} with $L' = 1$ and the trivial bound $1$ if $x_0 < k(M + 1)\log(1/\kappa)$. Since $x - \theta l \le (c_x - \theta) l < -\lambda_0 c_x l \le -\lambda_0 x$, if we enlarge $l_0$ after $k$ we absorb $C k C_{k, 1} e^{-D_{\mathrm{col}} k}$ into the second term and get
\[
Q\big(Z_l > x \,\big|\, \mathrm{past}\big) \le \min\!\big\{1,\, e^{C' k - \lambda_0 x}\big\} \qquad (0 \le x \le c_x l),
\]
where $C' < \infty$ is determined by $(Q, \lambda_0)$, absorbs $D_{\mathrm{col}} \lambda_0$ and $(M + 1)\log(1/\kappa) \lambda_0$, and is independent of $A$ and $k$.
\item For the upper regime $c_x l \le x \le a'(l + 1)$ we choose an integer $L' = L'(A, k)$ with $\theta L' > (1 + 2\lambda_0) a'$. For $l \ge l_0$ with $l_0$ enlarged after $(A, k, L')$ so that $c_x l_0 - D_{\mathrm{col}} k \ge k L' (M + 1)\log(1/\kappa)$, by \eqref{eq:6_6} we have
\[
Q\big(Z_l > x \,\big|\, \mathrm{past}\big) \le 2^{L'} \exp\!\big(C k L' + \lambda_0 D_{\mathrm{col}} k - \lambda_0 x\big) + (2 C k C_{k, L'})^{L'} \exp\!\big(x - \theta l L'\big) \le e^{-\lambda_0 x / 2},
\]
since $\lambda_0 x \ge \lambda_0 c_x l$ and $\theta l L' - x \ge (\theta L' - a')(l + 1) - \theta L' > \lambda_0 a'(l + 1)$ for large $l_0$.
\end{enumerate}

Next we integrate $\lambda_0' e^{\lambda_0' x}$ ($\lambda_0' = \lambda_0 / 4$) over $[0, c_x l]$ and $[c_x l, a'(l+1)]$ and evaluate our upper bound at $x = a'(l+1)$; hence we have, uniformly at every active late step $l \ge l_0$ given all earlier revealed rows,
\begin{equation}\label{eq:7_4}
\mathbb{E}_Q\!\big[e^{\lambda_0'(Z_l \wedge a'(l+1))} \,\big|\, \mathrm{past}\big] \le e^{C_{\mathrm{mg}} k}, \qquad Q\big(Z_l > a'(l+1) \,\big|\, \mathrm{past}\big) \le e^{-(\lambda_0/2) a'(l+1)},
\end{equation}
where $C_{\mathrm{mg}}$ is determined by $(Q, \lambda_0)$ and is independent of $A \ge 1$ and $k \ge 2$ and $a'(l+1) \le 2 A k m \le kb / 4 < B_*$.

In order we now fix $C_{\mathrm{mg}}$ from $C'$ and $\lambda_0$ alone, $A \ge 1$ with $\lambda_0' A > C_{\mathrm{mg}} + 8$, $f = 2 + \Lambda j_*$ and $\chi = g + 1 + \Lambda j_*$, $g, K > 0$ satisfying \eqref{eq:7_2}, and $k \ge 2$ large enough that
\begin{equation}\label{eq:7_5}
\frac{\lambda_0 k}{4} > 2K + 4, \qquad (2k - \log 2) j_* > \chi + 2 + \Lambda j_* + 2K + 4.
\end{equation}
Before we choose $b$ we fix our seed constants $C_*, c_0, g_0$, our upper-regime retry count $L' = L'(A, k)$, our cutoff $l_0 = l_0(A, k, L')$ so that \eqref{eq:7_4} holds, and our early clipping mass $g_1$. After we fix those constants we choose $b$ large enough that all fixed factors $\kappa^{3kM}, g_0, g_1$ lie inside $e^{-B/8}$, and we then enlarge $s_{\mathrm{fl}}$ after $b$ so that all separation and scale thresholds, including $w_m \ge 10 M$, hold.

Next we bound the failure probability of a single attempt that uses exactly $n$ trial indices. Here seed failure ($n = 1$) has conditional probability $\le e^{-6k} \le e^{-2k}$, and early-protection failure ($n = \min(l_0, m - i)$) has conditional probability $\le e^{-6 k l_0} \le e^{-2kn}$. Suppose the first late failure happens at step $l \ge l_0$ with $n = l + 1$. Then all earlier nonnegative losses $Z_u$ ($l_0 \le u < l$) are below $a'(u + 1)$, hence either $Z_l > a'(l + 1)$, which has conditional probability $\le e^{-\lambda_0 A k(l+1)} \le \frac{1}{2} e^{-2k(l+1)}$, or else $\sum_{u = l_0}^l (Z_u \wedge a'(u + 1)) > A k (l + 1)$.

When we iterate the first bound of \eqref{eq:7_4} with inactive steps zeroed and apply Markov's inequality, we bound the second event by $\exp(C_{\mathrm{mg}} k (l - l_0 + 1) - \lambda_0' A k (l + 1)) \le \frac{1}{2} e^{-2k(l+1)}$, since $\lambda_0' A > C_{\mathrm{mg}} + 8$. Then we sum over the $2^{m-1}$ compositions of $m$ and find that any fixed cell fails to obtain a certificate with $Q$-probability $\le e^{-(2k - \log 2)m}$, where we use the full stream alone at every restart base so that neither $q_\pi$ nor other cells enter the conditioning.

Separately by Lemma~\ref{lem:6_3} and \eqref{eq:7_5} we have $Q(q_\pi < e^{-B/4}) \le e^{-(2K+2)b}$ for large $b$, and off this event $\|\Gamma_h^\pi\| \ge q_\pi \ge e^{-B/4}$ for all $h \ge 1$. For short heights $1 \le h \le H_e$ we apply Proposition~\ref{prop:6_4} at horizon $H_e$ with $d' = r_s / 2$, $x = B/2$, and a fixed retry count $L' > k/2 + 2K + 4$. Off an event of $Q$-probability $\le e^{-(2K+2)b}$, every height $1 \le h \le H_e$ retains mass $\ge e^{-B/2} \ge e^{-B}$ with separation $\ge r_s / 2 \ge r_{s_-}$.

We now intersect $\{q_\pi \ge e^{-B/4}\}$, our short-height event, and all cell certificates, of which there are $\le \exp((\chi + 2 + \Lambda j_*)b)$. Here we concatenate the full stream to $v - 2w_i - M$, the $M$-layer shift ($\kappa^{kM}$), the seed ($\kappa^{kM} g_0$), early protection ($\kappa^{kM} g_1$), and late protection ($e^{-Akm}$, which already includes all trailing shifts), and we get prefix mass at every height in the cell bounded below by
\[
e^{-B/4} \kappa^{3kM} g_0 g_1 e^{-Akm} \ge e^{-B}
\]
for large $b$, since $Akm \le B/8$, with separation $\ge c_0 \rho_i / 2$. For large $b$ this is $> r_{s_-}$ on traversal cells and $r_{s_+}$ on the growth cell. By a union bound over all cells, the full-stream event, and our short-height event, we bound our total failure probability by $e^{-2Kb}$ via \eqref{eq:7_5}, which proves \eqref{eq:7_3}.
\end{proof}

\subsection*{Detailed episode construction (Section~\ref{sec:stages})}

First we describe how an episode begins. At an episode start $t < N$ we set $\mu_t = K_t^\omega(0, \cdot) / a_t(0)$ for the normalized global endpoint law of a single walk on layer $t$, which is $\mathcal{F}_t$-measurable, and we form $\mu_t^{\otimes k}$ on $(\mathbb{Z}^{d-1})^k$. To separate the particles we choose $k$ deterministic positive integer offsets in coordinate two that are pairwise spaced by more than $2 r_{s_{\mathrm{fl}}}$. For every tuple $x = (x^{(1)}, \dots, x^{(k)})$ we assign offsets one by one so that every shifted point $y^{(i)}$ lies at second-coordinate distance $\ge r_{s_{\mathrm{fl}}}$ from $y^{(1)}, \dots, y^{(i-1)}$. At step $i$ there are $< k$ blocked offsets, hence a fixed assignment can always be chosen.

Next we move every particle $i$ along layer $t$ to $y^{(i)}$ and then straight up by $M$ steps $+e_1$ to layer $t + M$ (and we stop at $N$ if $t + M \ge N$), and we let $\pi_{\mathrm{inj}}$ be the pushforward of $\mu_t^{\otimes k}$ under $x \mapsto y$ placed on layer $t + M$. Since every path has bounded length, its quenched weight is $\ge e^{-B_0}$ pointwise for a fixed $B_0 = B_0(k, s_{\mathrm{fl}}, R, \kappa) < \infty$, and $\pi_{\mathrm{inj}}$ is $\mathcal{F}_t$-measurable with $\operatorname{sep} \ge r_{s_{\mathrm{fl}}}$. If $t + M \ge N$ we end the episode at $N$ with no stage; otherwise we start the first stage at height $u = t + M$ with $\pi = \pi_{\mathrm{inj}}$ and $s = s_{\mathrm{fl}}$, where all layers $\ge t + M$ are independent of $\mathcal{F}_t$ under $Q$.

Next we describe how we check a single stage and update the scale. Suppose a stage starts at $u < N$ with an $\mathcal{F}_{u_{\mathrm{rev}}}$-measurable law $\pi$ supported on $\{\operatorname{sep} \ge r_s\}$, where $u \ge u_{\mathrm{rev}} + M$ and $s \ge s_{\mathrm{fl}}$. Then we put $H = \lfloor s e^{\chi b} \rfloor$ and check the traversal inequality in \eqref{eq:7_3} at offsets $h = 1, \dots, \min(H, N - u)$, where we stop at the first failure. If $H \le N - u$ and every traversal check succeeds, we also check the growth inequality in \eqref{eq:7_3} at offset $H$.
\begin{enumerate}
\item If $H \le N - u$ and both traversal and growth succeed (a passing stage), we normalize our restricted separated growth mass at layer $u + H$, which is $\mathcal{F}_{u+H}$-measurable, update $s \leftarrow s_+ = s e^{gb}$, and copy this normalized law straight up by $M$ layers onto $u_{\mathrm{next}} = u + H + M$ via Lemma~\ref{lem:6_0} at mass cost $\kappa^{kM}$. If $u_{\mathrm{next}} \ge N$ we stop the $+e_1$ steps at $N$ and end the episode at $N$; otherwise we start the next stage at $u_{\mathrm{next}}$.
\item If the stage reaches $N - u < H$ with all traversal inequalities satisfied (an incomplete passing stage), we end the episode at $N$.
\item If a first traversal failure occurs at offset $h \in \{1, \dots, \min(H, N - u)\}$ (which is determined by rows below $u + h$), we take our passing law at $u + h - 1$ (or $\pi$ when $h = 1$), update $s \leftarrow s_- = s e^{-fb}$, and apply Lemma~\ref{lem:6_0} over $M + 1$ straight $+e_1$ layers onto $u_{\mathrm{next}} = u + h + M$ at mass cost $\kappa^{k(M+1)}$, stopping at $N$ if $u_{\mathrm{next}} \ge N$. If only the growth inequality at $H$ fails, we shift our normalized traversal law at $u + H$ up by $M$ layers to $u_{\mathrm{next}} = u + H + M$ at mass cost $\kappa^{kM}$ and put $s \leftarrow s_-$. In either failure case we end the episode at $N$ if $u_{\mathrm{next}} \ge N$. If $u_{\mathrm{next}} < N$ and $s < s_{\mathrm{fl}}$, we end the episode at $t_{\mathrm{end}} = u_{\mathrm{next}}$ and begin the next episode there; otherwise we continue to the next stage at $u_{\mathrm{next}}$ with the new scale $s$.
\end{enumerate}

\begin{proof}[Proof of Lemma~\ref{lem:7_2}]
Since every episode except perhaps the last contains a stage that lowers $s$ below $s_{\mathrm{fl}}$, we have $M_{\mathrm{ep}} \le J + 1$. Inside episode $i$ the unrestricted quenched $k$-survival mass through $t_i$ is $a_{t_i}(0)^k$. When we concatenate our injection, whose cost is $\le B_0$, with $J_i$ stages that retain mass $\ge e^{-kb} \kappa^{k(M+1)}$ each, we obtain
\[
a_{t_{i+1}}(0)^k \ge a_{t_i}(0)^k \exp\!\big(-B_0 - (kb + k(M+1)\log(1/\kappa)) J_i\big).
\]
Next we take logarithms and divide by $k$, so that we get the first bound in \eqref{eq:7_7} since $b \ge (M+1)\log(1/\kappa)$, and $c_i \ge 0$ holds since $t \mapsto a_t(0)$ is nonincreasing. Within episode $i$ our scale $s$ starts at $s_{\mathrm{fl}}$ and grows by a factor $\le e^{gb}$ per stage, so every stage has height $\le s_{\mathrm{fl}} e^{(g J_i + \chi) b} + M + 1$ and we get $\log(1 + h_i) \le C(1 + J_i)$ in \eqref{eq:7_7}.

Every completed passing stage from scale $s_{\mathrm{prev}}$ covers its full planned height $H = \lfloor s_{\mathrm{prev}} e^{\chi b} \rfloor \ge s_{\mathrm{prev}} e^{gb} = s_+$ since $\chi = g + 1 + \Lambda j_* > g$ and $b$ is large, so $s_+ \le H \le N$. Failed stages multiply $s$ by $e^{-fb}$, yet resets lift $s$ back to $s_{\mathrm{fl}} \le N$, where $s_{\mathrm{fl}} \ge 1$, which increases $\log s$. Our clamped scale therefore satisfies $s \le N$ throughout, even after our last completed stage. For the number $S$ of completed passing stages we have $g b S - f b F \le \log(N / s_{\mathrm{fl}}) \le \log N$. No more than one incomplete passing stage reaches $N$, so $J \le S + F + 1$, which proves \eqref{eq:7_8}.

To control failures under $Q_N$ we index stages $r = 1, \dots, N$, where $J \le N$ since every stage advances by $\ge 1$ layer, and pad unused indices with $A_r = 0$ and $I_r = 0$. Every active stage $r$ begins $\ge M = R + 1$ layers above all previously revealed rows, hence by Proposition~\ref{prop:7_1} we have $Q(I_r = 1 \mid \mathrm{past}) \le e^{-2Kb}$. Since $1 + e^{-2Kb}(e^{Kb} - 1) \le \exp(e^{-Kb})$, by conditional iteration we get
\[
\mathbb{E}_Q\!\big[\exp\big(Kb F - e^{-Kb} J\big)\big] \le 1.
\]
By the variational formula for relative entropy and \eqref{eq:7_1} we have
\[
Kb \, \mathbb{E}_{Q_N}[F] \le D_0 \log N + e^{-Kb} \mathbb{E}_{Q_N}[J].
\]
Next we substitute this bound into \eqref{eq:7_8} with $c_f = 1 + f/g$ and find
\[
\mathbb{E}_{Q_N}[J] \le \frac{\log N}{b} \Big(\frac{1}{g} + \frac{c_f D_0}{K}\Big) + \frac{c_f e^{-Kb}}{Kb} \mathbb{E}_{Q_N}[J] + 1.
\]
By \eqref{eq:7_2} the parenthetical factor is $< \beta / 32$. For large fixed $b$ and then large $N$, we absorb the $e^{-Kb}$ term and obtain $2b \, \mathbb{E}_{Q_N}[J] \le (\beta / 4) \log N$.

Under $Q_N$ we have $\sum_{i < M_{\mathrm{ep}}} c_i = -\log a_N(0) > \beta \log N$. When we sum \eqref{eq:7_7} we get
\[
\frac{B_0}{k} \mathbb{E}_{Q_N}[M_{\mathrm{ep}}] \ge \beta \log N - 2b \, \mathbb{E}_{Q_N}[J] \ge \frac{3\beta}{4} \log N,
\]
which yields the bounds on $\mathbb{E}_{Q_N}[M_{\mathrm{ep}}]$ and $\mathbb{E}_{Q_N}[J]$ in \eqref{eq:7_9} via $M_{\mathrm{ep}} \le J + 1$. For any $L_0 > 0$,
\[
\sum_{i < M_{\mathrm{ep}}} c_i \mathbf{1}_{\{J_i > L_0\}} \le \Big(\frac{B_0}{k L_0} + 2b\Big) J.
\]
After $B_0$ is fixed we can choose $L_0$ large enough that $(B_0 / (k L_0)) \mathbb{E}_{Q_N}[J] \le (\beta / 4) \log N$. Episodes with $J_i > L_0$ then have expected loss $\le (\beta / 2) \log N$, so when we subtract from $\beta \log N$ we obtain the second estimate in \eqref{eq:7_9}. Stopping-time measurability is immediate since every check is determined by rows below its stopping layer.
\end{proof}

\section{Compactification Tightness and Sampling Identities}\label{app:stationary}

\begin{proof}[Proof of Lemma~\ref{lem:8_1}]
By compactness of the countable product space we extract a subsequential weak limit $L$. By telescoping we have $|L_N[F \circ \tau] - L_N[F]| \le 2 \|F\|_\infty / \mathbb{E}_{Q_N}[M_{\mathrm{ep}}] \to 0$ by \eqref{eq:7_9}, so $L$ is shift-invariant. By \eqref{eq:7_7} and \eqref{eq:7_9}, our occupation means of $J_0$, $c_0$, and $\log(1 + h_0)$ are uniformly bounded, which gives us finiteness and integrability in \eqref{eq:8_2}.

To show $\mathbb{E}_L[c_0] > 0$, we put $C_{L_0} = B_0 / k + 2b L_0$. On the support of $L_N$ the bounded continuous function $(c_0 \wedge C_{L_0}) \mathbf{1}_{\{J_0 \le L_0\}}$ agrees with $c_0 \mathbf{1}_{\{J_0 \le L_0\}}$ by \eqref{eq:7_7}, hence \eqref{eq:7_9} passes to the limit and gives us $\mathbb{E}_L[c_0] > 0$. By \eqref{eq:7_6} every non-terminal episode $0 \le i \le M_{\mathrm{ep}} - 2$ satisfies $h_i \ge R + 1$, but the single terminal index $i = M_{\mathrm{ep}} - 1$ carries $L_N$-mass $\le (\mathbb{E}_{Q_N}[M_{\mathrm{ep}}])^{-1} \le (c \log N)^{-1} \to 0$. Thus $L(h_0 < R + 1) = 0$, and shift invariance gives $h_i \ge R + 1$ for all $i \in \mathbb{Z}$. Since uniform ellipticity is a closed coordinate condition, we conclude that it is preserved in the limit.
\end{proof}

\begin{proof}[Weak-convergence step of Lemma~\ref{lem:8_2}]
To finish Lemma~\ref{lem:8_2} we check that $L_N(dA_0) \otimes \mathcal{R}_N(A_0, d\phi) \Rightarrow L(dA_0) \otimes \mathcal{R}(A_0, d\phi)$. By compactness it suffices to test products $\Phi(A_0) \Psi(\phi)$, where $\Phi$ is continuous in $A_0$ and $\Psi(\phi)$ is continuous and is determined by finitely many anchors $a_1, \dots, a_r$ and coordinates in $[0, K] \times [-K, K]^{d-1}$ around every anchor, and we partition $\{a_1, \dots, a_r\}$ into its limiting finite-offset classes $G_1, \dots, G_q$.

On the closed consistent-offset support of $L$, a small clopen neighborhood of a given offset pattern fixes all within-class offsets $O_{0 a_u, 0 a_v} = z_{uv}$, so that one shifted union of $K$-boxes is fixed per class $G_s$ and forces $\|O_{0 a_u, 0 a_v}\|_\infty > 2K + R$ for anchors in distinct classes $G_s \neq G_{s'}$. On this clopen neighborhood the union of $K$-boxes for every class $G_s$ is at $\ell_\infty$ distance $> R$ from $\bigcup_{s' \neq s} G_{s'}$. By finite-range dependence and induction, the class box-fields are independent under $\mathcal{R}_N(A_0, \cdot)$, so $\int \Psi(\phi)\,\mathcal{R}_N(A_0, d\phi) = \int \Psi(\phi)\,\mathcal{R}(A_0, d\phi)$ there. Next we multiply by $\Phi(A_0)$ and integrate against $L_N(dA_0) \Rightarrow L(dA_0)$, hence we conclude that $L_N(dA_0) \otimes \mathcal{R}_N \Rightarrow L(dA_0) \otimes \mathcal{R}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:8_3}]
Before the limit, given $\omega$ and $U_{i,a}$, the indicators $\mathbf{1}_{\{U_{j,b} - U_{i,a} = z\}}$ for $b \ge 1$ with $(j, b) \neq (i, a)$ are independent Bernoulli variables of mean $\mu_j^*(U_{i,a} + z) = w_j^{ia}(z)$, so their mean-square error in \eqref{eq:8_5} is $O(2^{-n})$. Here we pass these summable bounds to $L$ and apply Borel--Cantelli, hence we obtain \eqref{eq:8_5}. For distinct labels and any continuous $g$ on $[0, 1]$ we have $\mathbb{E}_L[g(w_j^{ia}(z))(\mathbf{1}_{\{O_{ia,jb} = z\}} - w_j^{ia}(z))] = 0$. By approximating $\mathbf{1}_{\{0\}}$ by bounded continuous functions we deduce the second claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:8_4}]
Before the limit we fix $0 \le i < M_{\mathrm{ep}}$ with $H = t_{i+m} - t_i \ge R + 1$. Here we take any walk from $(t_i, x)$ that takes $R + 1$ straight $+e_1$ steps to $(t_i + R + 1, x)$, which has quenched weight $\ge \kappa^{R+1}$ pointwise and remains at or above $t_i$, and then crosses from $t_i + R + 1$ to $t_{i+m}$ and does not fall below $t_i + R + 1$. Every such path belongs to our global no-drop survival stream from $t_i$ to $t_{i+m}$ and is determined by departure rows below $t_{i+m}$, where $\widetilde{\omega}^{(i, m)}$ coincides with $\omega$ and the extension $\mathcal{K}_{\mathrm{ext}}$ above $t_{i+m}$ does not enter. Next we divide in every coordinate by $a_{t_{i+m}}(0) = e^{-C} a_{t_i}(0)$, hence we have \eqref{eq:8_6} before the limit on $\{H \ge R + 1\}$. When we restrict to finite starting sets and bounded path lengths, any violation of \eqref{eq:8_6} is an open event; since $L(H \ge R + 1) = 1$ by Lemma~\ref{lem:8_1}, we pass to our limit and then remove our path-length cutoff so that \eqref{eq:8_6} holds.

Before we pass to the limit on $\{H \ge R + 1\}$, the same $(R+1)$-step upward shift gives us the pointwise inequality
\[
a_H\big(0; \theta_{(t_i, U_{i, a})} \omega\big) \ge \kappa^{R+1} a_{H - R - 1}\big(0; \widetilde{\Omega}_{i, m, a}^{(R)}\big),
\]
where the right side is determined by true rows below $t_{i+m}$. Since $\int a_H(0; \theta_{(t_i, z)} \omega)\, \mu_i^*(dz) \le a_{t_{i+m}}(0) / a_{t_i}(0) = e^{-C}$, the conditional expectation of $2^{-n} \sum_{a \le 2^n} a_{H - R - 1}(0; \widetilde{\Omega}_{i, m, a}^{(R)})$ given $\omega$ is $\le \kappa^{-(R+1)} e^{-C}$. Since the anchors $(U_{i, a})$ are independent given $\omega$, by Chebyshev's inequality the probability of exceeding $\kappa^{-(R+1)} e^{-C} + \epsilon$ is $\le 2^{-n} \epsilon^{-2}$. When $H$ is finite, $a_{H - R - 1}$ is lower semicontinuous as a sum of nonnegative continuous finite-path weights, hence any strict upper violation is open on $\{H \ge R + 1\}$ and our summable tail passes to $L$. By Borel--Cantelli, as we send $\epsilon \downarrow 0$ we obtain \eqref{eq:8_7}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:8_5}]
By Lemma~\ref{lem:8_3}, every dust label forms a singleton class across all times, since any neighbor $(j, b)$ at finite offset $z$ would satisfy $w_i^{jb}(-z) = w_i^{ia}(0) = 0$ and contradict Lemma~\ref{lem:8_3}. By exchangeability of anchor indices, dust indicators at time $i$ have an asymptotic frequency $\delta_i \in [0, 1]$ that is almost surely positive whenever any dust occurs at time $i$. Here we fix $i$ and $m \ge 1$. Under the reference law of Lemma~\ref{lem:8_2} given $A_i$, singleton dust classes receive independent copies of $Q^\uparrow$, so their values $q(0; \widetilde{\Omega}_{i, m, a}^{(R)})$ are i.i.d.\ with mean $p > 0$. By Lemma~\ref{lem:8_2} the $L$-law is absolutely continuous with respect to the reference law, so our strong law along the dust subsequence can be transferred to $L$. Next we insert $a_{H_{i, m} - R - 1}(0; \Omega) \ge q(0; \Omega)$ into \eqref{eq:8_7} and obtain
\[
p \delta_i \le \kappa^{-(R+1)} e^{-C_{i, m}} \qquad \text{simultaneously for all } m \ge 1.
\]
On $E$ we have $C_{i, m} \to +\infty$ as $m \to \infty$, so $\delta_i = 0$ and no dust exists at any time $i$.

To rule out infinitely many proper classes on $E$, we fix $n \ge 1$ and $r_0 > 0$, let $B_{n, r_0}$ be the $A_i$-measurable event that at least $n$ labels in distinct proper classes at time $i$ have $w_i^{ia}(0) \ge r_0$, and choose the least $n$ such labels as a measurable function of $A_i$. On $B_{n, r_0} \cap \{C_{i, m} > \zeta m\}$, we sum \eqref{eq:8_6} over all endpoints of $w_{i+m}^{ia}$, whose total mass is $\le 1$, and we have $q(0; \widetilde{\Omega}_{i, m, a}^{(R)}) \le a_{H_{i, m} - R - 1}(0; \widetilde{\Omega}_{i, m, a}^{(R)}) \le \kappa^{-(R+1)} r_0^{-1} e^{-\zeta m}$ for each of the $n$ chosen labels. Here we multiply over those $n$ labels and get
\[
\prod_{\text{chosen}} q\big(0; \widetilde{\Omega}_{i, m, a}^{(R)}\big) \le \big(\kappa^{-(R+1)} r_0^{-1}\big)^n e^{-n \zeta m}.
\]
Under $\mathcal{R}(A_i, \cdot)$ the $n$ distinct classes receive independent copies of $Q^\uparrow$. By Markov's inequality and Lemma~\ref{lem:2_4}, our reference probability for this product event is $\le (\kappa^{-(R+1)} r_0^{-1})^{n\lambda_0} \allowbreak (\mathbb{E}_Q[q(0)^{-\lambda_0}])^n \allowbreak e^{-\lambda_0 n \zeta m}$. By our binary entropy bound and Lemma~\ref{lem:8_2} we derive
\[
\limsup_{m \to \infty} L\big(B_{n, r_0} \cap \{C_{i, m} > \zeta m\}\big) \le \limsup_{m \to \infty} \frac{C_E m + \log 2}{\lambda_0 n \zeta m + O_{n, r_0}(1)} = \frac{C_E}{\lambda_0 n \zeta}.
\]
Since $C_{i, m} > \zeta m$ holds eventually on $E$, we have $L(B_{n, r_0} \cap E) \le C_E / (\lambda_0 n \zeta)$. As we send $r_0 \downarrow 0$ and then $n \to \infty$, we see that finitely many proper classes exist on $E$.

By \eqref{eq:8_6} at $m = 1$, every proper label $(i, a)$ satisfies
\[
w_{i+1}^{ia}(0) \ge e^{C_{i,1}} \kappa^{R+1} (w_i^{ia} K_{h_i - R - 1}^\Omega)(0) > 0,
\]
where the strict inequality holds since $K_0^\Omega(0, 0) = 1$ if $h_i = R + 1$ and by uniform ellipticity if $h_i > R + 1$. By \eqref{eq:8_5} we therefore deduce that every proper class at time $i$ persists to time $i + 1$. Distinct classes cannot merge under the global finite-offset equivalence relation, hence the finite positive count $N_i$ of proper classes on $E$ is stationary and nondecreasing in $i$. It can be seen to be almost surely constant, since $\mathbb{E}_L[\min(N_{i+1}, K) - \min(N_i, K)] = 0$ for every $K$, hence no new proper classes appear and the same finite set persists as a bijection across all $i \in \mathbb{Z}$.

When we apply \eqref{eq:8_6} with $m = 2$ from $i - 2$ to $i$, we have $H_{i-2, 2} - R - 1 \ge R + 1 \ge 1$ almost surely by Lemma~\ref{lem:8_1}. By uniform ellipticity we then have $K_{H_{i-2, 2} - R - 1}^\Omega(0, z) > 0$ for all $z \in \mathbb{Z}^{d-1}$, since a walk can step along the starting layer and climb straight up. Every proper class at time $i$ is the forward image of a proper class at time $i - 2$, so it has full support on $\mathbb{Z}^{d-1}$.
\end{proof}

\begin{proof}[Finite relative entropy~\eqref{eq:8_9} and $R$-halo bias removal~\eqref{eq:8_11}]
Under $L^*$ the profile $w_m$ has the same law as $w_0$ up to a random horizontal shift. Here we set $D^* = (A_0, a_0)$, which determines $w_0$ and sees no future marks or profiles. We verify finite relative entropy at every fixed $m \ge 1$ via the chain rule. When we condition the $L$-law of $(A_0, (\widetilde{\Omega}_{0, m, a}^{(R)})_{a \ge 1})$ on $E$, we scale its density against $L(dA_0) \otimes \mathcal{R}(A_0, d\phi)$ by a factor $\le 1 / L(E)$. Next we apply the same $A_0$-measurable uniform class-selection kernel, which we extend arbitrarily off the finite-proper-class event, to both laws and project onto $(D^*, \Omega_m)$. Under $\mathcal{R}(A_0, \cdot)$ the chosen anchor's field has marginal law $Q^\uparrow$ independent of $D^*$, hence relative entropy remains finite against $L_{\mathrm{ref}}(dD^*) \otimes Q^\uparrow(d\Omega)$. When we replace the reference $D^*$-marginal by $L^*(dD^*)$, we subtract the nonnegative term $\mathrm{KL}(L^*(dD^*) \mid L_{\mathrm{ref}}(dD^*))$. Hence for every fixed $m \ge 1$ the $L^*$-law of $(D^*, \Omega_m)$ has finite relative entropy against the product reference law~\eqref{eq:8_9}.

To prove \eqref{eq:8_11} we let $f_m(D^*, \Omega)$ be our Radon--Nikodym density for $(D^*, \Omega_m)$ with respect to $P_{\mathrm{ref}} = L^*(dD^*) \otimes Q^\uparrow(d\Omega)$ from \eqref{eq:8_9}. Under $P_{\mathrm{ref}}$ we draw $(x, y) \sim \alpha_- \otimes \alpha_+$ given $D^*$ alone, so that $\mathbb{E}_{L^*}[Z_{L_{\mathrm{tail}}}] = \mathbb{E}_{P_{\mathrm{ref}}}[f_m(D^*, \Omega) \allowbreak Z((0, x), (0, y); \Omega)]$. For fixed $\eta_0 \in (0, c / 2)$ and $B_{\mathrm{cut}} \ge 1$, by Young's inequality we have $\eta_0 f_m Z \mathbf{1}_{\{f_m > B_{\mathrm{cut}}\}} \le f_m (\log f_m) \mathbf{1}_{\{f_m > B_{\mathrm{cut}}\}} + e^{\eta_0 Z} \mathbf{1}_{\{f_m > B_{\mathrm{cut}}\}}$. Here the reference expectation of the first term is independent of $L_{\mathrm{tail}}$ and vanishes as $B_{\mathrm{cut}} \to \infty$ since $f_m \log f_m \in L^1(P_{\mathrm{ref}})$.

By Cauchy--Schwarz the second term is $\le (\sup_{x,y} \mathbb{E}_Q[e^{2\eta_0 Z}])^{1/2} \allowbreak P_{\mathrm{ref}}(f_m > B_{\mathrm{cut}})^{1/2} \le C B_{\mathrm{cut}}^{-1/2} \to 0$ uniformly in $L_{\mathrm{tail}}$, since $2\eta_0 < c$ in \eqref{eq:6_7} and $P_{\mathrm{ref}}(f_m > B_{\mathrm{cut}}) \le B_{\mathrm{cut}}^{-1}$ by Markov's inequality. At fixed $B_{\mathrm{cut}}$ we also have $\mathbb{E}_{P_{\mathrm{ref}}}[(f_m \wedge B_{\mathrm{cut}}) Z \mathbf{1}_{\{Z > B'\}}] \le B_{\mathrm{cut}} \sup_{x,y} \mathbb{E}_Q[Z \mathbf{1}_{\{Z > B'\}}] \to 0$ as $B' \to \infty$ uniformly in $L_{\mathrm{tail}}$ by \eqref{eq:6_7}.

For any fixed $\epsilon > 0$ we approximate $f_m \wedge B_{\mathrm{cut}}$ in $L^1(P_{\mathrm{ref}})$ within $\epsilon$ by a nonnegative measurable $g(D^*, \Omega)$ satisfying $0 \le g \le B_{\mathrm{cut}}$, with reference integral $\le 1 + \epsilon$, that is determined by $\Omega$ inside a fixed box $[0, K_1] \times [-K_1, K_1]^{d-1}$ around the origin. By our uniform local approximation from Proposition~\ref{prop:6_5}, we approximate $Z((0, x), (0, y); \Omega) \wedge B'$ uniformly in $(x, y)$ in $L^1(Q^\uparrow)$ within $\epsilon$ by a nonnegative measurable $Z_{\mathrm{loc}}(x, y; \Omega)$ with $0 \le Z_{\mathrm{loc}} \le B'$ determined by upper-row neighborhoods of $(0, x)$ and $(0, y)$ of a fixed radius $K_2$. When we replace $(f_m \wedge B_{\mathrm{cut}})(Z \wedge B')$ by $g Z_{\mathrm{loc}}$, we incur an $L^1(P_{\mathrm{ref}})$ error $\le (B' + B_{\mathrm{cut}})\epsilon$.

Now we fix $D^*$ and let $L_{\mathrm{tail}} \to \infty$. Since $j_{L_{\mathrm{tail}}} \to -\infty$ and $j_{L_{\mathrm{tail}}} + L_{\mathrm{tail}} \to +\infty$, for all large $L_{\mathrm{tail}}$ (depending on $D^*$), every pair $(x, y)$ in the support of $\alpha_- \otimes \alpha_+$ satisfies $|x_2| > K_1 + K_2 + R$ and $|y_2| > K_1 + K_2 + R$. The union of the radius-$K_2$ neighborhoods of $(0, x)$ and $(0, y)$ is therefore at $\ell_\infty$ distance $> R$ from $[0, K_1] \times [-K_1, K_1]^{d-1}$. By finite-range dependence of $Q^\uparrow$, conditional on $(D^*, x, y)$, the bounded factors $g(D^*, \Omega)$ and $Z_{\mathrm{loc}}(x, y; \Omega)$ are independent under $Q^\uparrow$, so their conditional product mean is $\le (M_Z + \epsilon) \mathbb{E}_{Q^\uparrow}[g(D^*, \Omega)]$. Next we integrate over $D^*$ via reverse Fatou's lemma, since $g$ and $Z_{\mathrm{loc}}$ are bounded, send $\epsilon \downarrow 0$, and then let $B_{\mathrm{cut}}, B' \to \infty$, which proves \eqref{eq:8_11}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}
\raggedright

\bibitem[BC20]{BC20}
E.~Bates and S.~Chatterjee,
\emph{The endpoint distribution of directed polymers},
Ann. Probab. \textbf{48} (2020), no.~2, 817--871, arXiv:1612.03443v5,
doi:\href{https://doi.org/10.1214/19-AOP1376}{10.1214/19-AOP1376}

\bibitem[BDR14]{BDR14}
N.~Berger, A.~Drewitz, and A.~F.~Ram\'{\i}rez,
\emph{Effective polynomial ballisticity conditions for random walk in random environment},
Comm. Pure Appl. Math. \textbf{67} (2014), no.~12, 1947--1973, arXiv:1206.6377v2,
doi:\href{https://doi.org/10.1002/cpa.21500}{10.1002/cpa.21500}

\bibitem[Bil99]{Bil99}
P.~Billingsley,
\emph{Convergence of Probability Measures},
2nd ed., Wiley Series in Probability and Statistics, John Wiley \& Sons, New York, 1999.

\bibitem[BS02]{BS02}
E.~Bolthausen and A.-S.~Sznitman,
\emph{On the static and dynamic points of view for certain random walks in random environment},
Methods Appl. Anal. \textbf{9} (2002), no.~3, 345--376,
doi:\href{https://doi.org/10.4310/maa.2002.v9.n3.a4}{10.4310/maa.2002.v9.n3.a4}

\bibitem[BZZ06]{BZZ06}
M.~Bramson, O.~Zeitouni, and M.~P.~W.~Zerner,
\emph{Shortest spanning trees and a counterexample for random walks in random environments},
Ann. Probab. \textbf{34} (2006), no.~3, 821--856, arXiv:math/0501533v2,
doi:\href{https://doi.org/10.1214/009117905000000783}{10.1214/009117905000000783}

\bibitem[CZ04]{CZ04}
F.~Comets and O.~Zeitouni,
\emph{A law of large numbers for random walks in random mixing environments},
Ann. Probab. \textbf{32} (2004), no.~1B, 880--914, arXiv:math/0205296v1,
doi:\href{https://doi.org/10.1214/aop/1079021467}{10.1214/aop/1079021467}

\bibitem[Dur19]{Dur19}
R.~Durrett,
\emph{Probability: Theory and Examples},
5th ed., Cambridge Series in Statistical and Probabilistic Mathematics, Cambridge University Press, Cambridge, 2019.

\bibitem[FK16]{FK16}
A.~Fribergh and D.~Kious,
\emph{Local trapping for elliptic random walks in random environments in $\mathbb{Z}^d$},
Probab. Theory Relat. Fields \textbf{165} (2016), no.~3--4, 795--834, arXiv:1404.2060v2,
doi:\href{https://doi.org/10.1007/s00440-015-0646-4}{10.1007/s00440-015-0646-4}

\bibitem[Gar65]{Gar65}
A.~M.~Garsia,
\emph{A simple proof of E.~Hopf's maximal ergodic theorem},
J. Math. Mech. \textbf{14} (1965), no.~3, 381--382.

\bibitem[Gue20]{Gue20}
E.~Guerra Aguilar,
\emph{On the connection between transient and ballistic behaviours for RWRE},
arXiv:2006.00570v3 (2020).

\bibitem[GR20]{GR20}
E.~Guerra and A.~F.~Ram\'{\i}rez,
\emph{A proof of Sznitman's conjecture about ballistic RWRE},
Comm. Pure Appl. Math. \textbf{73} (2020), no.~10, 2087--2103, arXiv:1809.02011v3,
doi:\href{https://doi.org/10.1002/cpa.21877}{10.1002/cpa.21877}

\bibitem[GVV22]{GVV22}
E.~Guerra, G.~Valle, and M.~E.~Vares,
\emph{Polynomial ballisticity conditions and invariance principle for random walks in strong mixing environments},
Probab. Theory Relat. Fields \textbf{182} (2022), no.~3--4, 685--750, arXiv:1911.01401v4,
doi:\href{https://doi.org/10.1007/s00440-021-01106-9}{10.1007/s00440-021-01106-9}

\bibitem[KL51]{KL51}
S.~Kullback and R.~A.~Leibler,
\emph{On information and sufficiency},
Ann. Math. Statist. \textbf{22} (1951), no.~1, 79--86,
doi:\href{https://doi.org/10.1214/aoms/1177729694}{10.1214/aoms/1177729694}

\bibitem[MZ01]{MZ01}
F.~Merkl and M.~P.~W.~Zerner,
\emph{A zero-one law for planar random walks in random environment},
Ann. Probab. \textbf{29} (2001), no.~4, 1716--1732,
doi:\href{https://doi.org/10.1214/aop/1015345769}{10.1214/aop/1015345769}

\bibitem[MV16]{MV16}
C.~Mukherjee and S.~R.~S.~Varadhan,
\emph{Brownian occupation measures, compactness and large deviations},
Ann. Probab. \textbf{44} (2016), no.~6, 3934--3964, arXiv:1404.5259v3,
doi:\href{https://doi.org/10.1214/15-AOP1065}{10.1214/15-AOP1065}

\bibitem[Ope26a]{Ope26a}
OpenAI,
\emph{Directional transience implies ballisticity},
September 23, 2026,
\url{https://github.com/openai/math/blob/0a7d702b/preprints/Directional-transience-implies-ballisticity-September-23-2026/paper.pdf}

\bibitem[Ope26b]{Ope26b}
OpenAI,
\emph{A directional zero--one law for finite-range-dependent random environments},
October 5, 2026,
\url{https://github.com/openai/math/blob/0a7d702b/preprints/A-directional-zero-one-law-for-finite-range-dependent-random-environments-October-5-2026/directional-zero-one-finite-range.pdf}

\bibitem[RAS09]{RAS09}
F.~Rassoul-Agha and T.~Sepp\"al\"ainen,
\emph{Almost sure functional central limit theorem for ballistic random walk in random environment},
Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{45} (2009), no.~2, 373--420, arXiv:0705.4116v3,
doi:\href{https://doi.org/10.1214/08-AIHP167}{10.1214/08-AIHP167}

\bibitem[SV16]{SV16}
I.~Sason and S.~Verd\'u,
\emph{$f$-divergence inequalities},
IEEE Trans. Inform. Theory \textbf{62} (2016), no.~11, 5973--6006, arXiv:1508.00335v7,
doi:\href{https://doi.org/10.1109/TIT.2016.2603151}{10.1109/TIT.2016.2603151}

\bibitem[Sim07]{Sim07}
F.~Simenhaus,
\emph{Asymptotic direction for random walks in random environments},
Ann. Inst. Henri Poincar\'e Probab. Stat. \textbf{43} (2007), no.~6, 751--761, arXiv:math/0512388v2,
doi:\href{https://doi.org/10.1016/j.anihpb.2006.10.003}{10.1016/j.anihpb.2006.10.003}

\bibitem[Slo25]{Slo25}
D.~J.~Slonim,
\emph{Random walks in random environments with rare anomalies},
arXiv:2311.00062v2 (2025).

\bibitem[Sol75]{Sol75}
F.~Solomon,
\emph{Random walks in a random environment},
Ann. Probab. \textbf{3} (1975), no.~1, 1--31,
doi:\href{https://doi.org/10.1214/aop/1176996444}{10.1214/aop/1176996444}

\bibitem[Szn00]{Szn00}
A.-S.~Sznitman,
\emph{Slowdown estimates and central limit theorem for random walks in random environment},
J. Eur. Math. Soc. (JEMS) \textbf{2} (2000), no.~2, 93--143,
doi:\href{https://doi.org/10.1007/s100970050001}{10.1007/s100970050001}

\bibitem[Szn02]{Szn02}
A.-S.~Sznitman,
\emph{An effective criterion for ballistic behavior of random walks in random environment},
Probab. Theory Relat. Fields \textbf{122} (2002), no.~4, 509--544,
doi:\href{https://doi.org/10.1007/s004400100177}{10.1007/s004400100177}

\bibitem[Zei06]{Zei06}
O.~Zeitouni,
\emph{Random walks in random environments},
J. Phys. A \textbf{39} (2006), no.~40, R433--R464,
doi:\href{https://doi.org/10.1088/0305-4470/39/40/R01}{10.1088/0305-4470/39/40/R01} (numbering as in the July~2006 preprint),
\url{https://cims.nyu.edu/~zeitouni/pdf/rwrereview.pdf}

\end{thebibliography}
\end{document}